\documentclass[11pt,a4paper,twoside]{article}
\usepackage[textwidth=159mm,textheight=237mm,headheight=15pt,headsep=7mm,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{fancyhdr}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The sharp codimension-two bound for nonhomeomorphic tangent cones in Ricci limits},
  pdfauthor={Wei Ji and Jiang Yang},bookmarksnumbered=true}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\freq}{\mathfrak f}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\Ric}{Ric}
\DeclareMathOperator{\Rm}{Rm}
\DeclareMathOperator{\Hess}{Hess}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\Id}{Id}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\CP}{\mathbb{CP}}
\newcommand{\HH}{\mathcal H}
\newcommand{\dH}{\dim_{\mathrm H}}
\newcommand{\II}{\mathrm{II}}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\bb}{\overline B}
\newcommand{\TS}{\mathbb T}

\newcommand{\pGH}{\mathrm{pGH}}
\newcommand{\Tan}{\operatorname{Tan}}
\newcommand{\smin}{s_x^{\mathsf{P}_{\min}}}
\title{\LARGE\bfseries The sharp codimension-two bound for\\[3pt]
nonhomeomorphic tangent cones in Ricci limits}
\author{Wei Ji\qquad Jiang Yang}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For every $n\ge5$ we construct a compact $n$-dimensional noncollapsed Ricci limit
in which the set of points admitting two nonhomeomorphic tangent cones
has Hausdorff dimension $n-2$ and zero $(n-2)$-dimensional measure.
This attains the dimension bound for the entire singular set.
The limit is homeomorphic to $S^5\times\TS^{n-5}$. At each exceptional point the
unique tangent of non-Euclidean topology is a pointed limit of tangents
homeomorphic to $\R^n$. In a second example the exceptional set is
precisely the nonmanifold locus. It has dimension $n-4$, and at each of its points
the local homology in degree $n-2$ has rank $2^{\aleph_0}$.
Both examples arise from metrics of nonnegative Ricci curvature on
fixed closed manifolds. We also give sharp dimension bounds for
prescribed limiting frequencies of tangent topologies at two
splitting ranks and determine critical Hausdorff and packing gauges.
\end{abstract}

\noindent{\small\textit{2020 Mathematics Subject Classification.}
Primary 53C21, 53C23. Secondary 28A78, 28A80.}\par
\noindent{\small\textit{Keywords.} Ricci curvature, tangent cones,
Gromov--Hausdorff limits, local homology, Hausdorff and packing measures.}\par

\section{Introduction}\label{sec:intro}

Blowing up a noncollapsed Ricci limit at a single point can
produce cones of different topological types. How large can
the set of such points be? In every dimension $n\ge5$ we obtain
the full dimension bound for the singular set, even when the
limit is homeomorphic to a closed manifold. The key is to
let a sequence of metrics on a sphere degenerate within the family
of tangents at each point of a Cantor set.

Let $(X,d,x_0)$ be a pointed Gromov--Hausdorff limit of complete
boundaryless Riemannian $n$-manifolds $(M_i,g_i,x_i)$ with
\[
  \Ric_{g_i}\ge -(n-1)g_i,\qquad \vol_{g_i} B_1(x_i)\ge v_0>0 .
\]
Denote the class of all such limits by $\mathcal X_n$.
For $x\in X$ let $\Tan(X,x)$ consist of the
pointed limits of $(X,r^{-1}d,x)$ as $r\downarrow0$, up to pointed
isometry. Write
\[
 E(X)=\{x\in X:\text{two elements of }\Tan(X,x)
             \text{ are not homeomorphic as spaces}\}.
\]
The base point need not be preserved by a homeomorphism.
The metric cone and stratification theorems of Cheeger and Colding
\cite{CCwarp,CCI} give that all tangents are metric cones based at
their vertices and that the singular set has Hausdorff dimension at
most $n-2$. We use these results in the form recalled in
\cite[p.~3, (1.3) and the subsequent paragraph]{BPS}.
In particular $\dH E(X)\le n-2$.

Colding and Naber \cite[Theorem 1.3 and Conjecture 1.2]{CN}
constructed a five-dimensional example with two tangent topologies
at one point and proposed the bound $\dH E(X)\le n-5$.
See also \cite[Conjecture 2.9]{Naber} and Reiser's construction with
prescribed links at a point \cite[Theorem A]{Reiser}.
An earlier online manuscript contributed by A.~Reed
\cite[Theorem 1.A and Section 1.7]{Reed} reports a negative
answer. It describes a five-dimensional example with a Cantor set
of Hausdorff dimension one and zero length on which every point
has two nonhomeomorphic tangents. Products with $\R^{n-5}$ give
the lower bound $n-4$. This leaves a gap of two dimensions
to the general upper bound.

\paragraph{The sharp bound.}
The next theorem closes this gap. In dimension five the set of
exceptional points has Hausdorff dimension three.

\begin{theorem}\label{main}
For each $n\ge5$ there are metrics of nonnegative Ricci curvature on
$S^5\times\TS^{n-5}$ with compact noncollapsed limit $X$ such that
\[
 \dH E(X)=n-2,\qquad \HH^{n-2}(E(X))=0.
\]
Here $\TS^0$ is a point. In dimension five the metrics can be taken
with positive Ricci curvature. The space $X$ is homeomorphic to
$S^5\times\TS^{n-5}$ and is smooth Riemannian locally off $E(X)$.
The set $E(X)$ is homeomorphic to the product of a Cantor set with
$\TS^{n-5}$.
At every $x\in E(X)$ there is a tangent homeomorphic to $\R^n$
and another tangent $(Y,o)$ with
\[
 H_{n-2}(Y,Y\setminus\{o\};\Z)=(\Z/2\Z)^2 .
\]
\end{theorem}

The zero measure assertion holds for every $X\in\mathcal X_n$ with
$n\ge5$. We recall the stratification argument, also given in
\cite[Section 1.7]{Reed}. Bru\`e, Pigati and Semola
\cite[Theorems 1.1 and 1.4(ii)]{BPS} proved topological uniqueness
in dimension four and, in higher dimensions, at points where
every tangent splits off $\R^{n-4}$.
Put $q=n-4$.
Let $\mathcal S^a$ consist of the points where no tangent splits
off $\R^{a+1}$, and let $M_q$ consist of those where some but
not all tangents split off $\R^q$. Thus
$E(X)\subseteq\mathcal S^{q-1}\cup M_q$.
For each integer $q\le a\le n-2$, at $\HH^a$-almost every point
of $\mathcal S^a$ every tangent splits off $\R^a$
by \cite[Theorem 1.12]{CJN}, and hence splits off $\R^q$.
It follows that $\HH^a(E(X)\cap\mathcal S^a)=0$.
Taking $a=n-2$ gives $\HH^{n-2}(E(X))=0$ since
$E(X)\subseteq\mathcal S^{n-2}$ by \cite[Theorem 6.1]{CCI}.

\begin{theorem}\label{closure}
For the examples of Theorem~\ref{main}, at every $x\in E(X)$
there is exactly one pointed isometry class in $\Tan(X,x)$
whose underlying space is not homeomorphic to $\R^n$.
It belongs to the pointed Gromov--Hausdorff closure of the
remaining classes at $x$. One of the latter splits $\R^{n-2}$.
\end{theorem}

Once uniqueness of the class not homeomorphic to $\R^n$ is
known, the closure assertion also follows from connectedness
of the full tangent family, as in the proof of
\cite[Theorem 1.B]{Reed}. An isolated class would disconnect it.

Let $K_x^{\rm eucl}$ be the pointed closed unit balls in the
tangents at $x$ homeomorphic to $\R^n$. Then
\begin{equation}\label{blind}
 \lim_{r\downarrow0}\operatorname{dist}_{\pGH}
       ((\bb_r(x),r^{-1}d,x),K_x^{\rm eucl})=0 .
\end{equation}
Indeed, every sequence of radii tending to zero has a subsequence
converging after rescaling to a tangent. Closed balls converge
by the length space property. The same conclusion holds for every
larger family, in particular for any selection of tangents saturated
under unmarked homeomorphism and containing all tangents that split
$\R^{n-4}$. At any fixed positive threshold only finitely many
dyadic shells can detect the change by this distance.

\paragraph{How the codimension-two example is built.}
Hu, Huang and Liu \cite[Theorem A]{HHL} attained dimension $n-2$
for mixed splitting ranks, following their three-dimensional
construction \cite{HHL3}. Both cones displayed in
\cite[(1.4)]{HHL} are homeomorphic to Euclidean space.
Thus the splitting question in \cite[Conjecture 2.16]{Naber}
leaves a further topological issue. We use the five-dimensional
grids and curvature corrections of \cite{HHL}. To change the
topology of a tangent we deform the round four-sphere along
a path with a uniform positive Ricci lower bound whose limiting
link is a suspension of $S^3/Q_8$. Its cone is homeomorphic to
$\R\times C(S^3/Q_8)$ by the topological suspension formula.
This topology already occurs at orbifold singularities in Zhou's
examples \cite[remark after Theorem 1.1]{ZhouTori}. Here the same
point also admits tangents with links homeomorphic to spheres.

There are two constraints on the construction. All cones at a
given point must have the same volume density. The degenerating
links require a small density, so in Section~\ref{grids} we extend
the grid estimates to arbitrary compact subintervals of $(0,1)$.
In addition, the time required to traverse the path can diverge
near its singular end. In each round collar we follow the path
only partway and return to a round metric. A diagonal choice
of the turning points keeps the loss of scale negligible relative
to the logarithm of the number of sites. Two sequences of scales
suffice for Theorem~\ref{main}. Theorem~\ref{closure} requires
control of every sequence of scales.

\paragraph{A comparison in codimension four.}
In Theorem~\ref{main} the limit is a manifold even at points
where the topology of the tangent changes. We next realize the
opposite behaviour using a different fixed closed manifold.
The exceptional set coincides with the nonmanifold locus, and
the local homology of the limit there has much larger rank than
that of either of the two tangents exhibited below.

Let $\mathcal L\to\CP^1=S^2$ be the tautological complex line
bundle. Write $\mathcal L_{\R}$ for its underlying real plane
bundle and set
\[
 P_\star=S(\mathcal L_{\R}\oplus\underline{\R}^{\,2}),
\]
the unit sphere bundle after adding a trivial real plane.

\begin{theorem}\label{thm:main}
For each $n\ge5$ there are smooth metrics $g_i$ on the fixed
closed connected manifold $P_\star\times\TS^{n-5}$ with
$\Ric_{g_i}\ge0$. At a fixed base point they converge to a
compact noncollapsed limit $X$ as above satisfying
\[
 \dH E(X)=n-4,\qquad \HH^{n-4}(E(X))=0.
\]
The complement of $E(X)$ is a smooth Riemannian manifold locally
with its Riemannian distance. At each point of $E(X)$ one tangent
cone is homeomorphic to $\R^n$ and another has local integral
homology $\Z^2$ in degree $n-2$ at its vertex.
Moreover $E(X)$ is homeomorphic to the product of a Cantor set
with $\TS^{n-5}$. It is exactly the nonmanifold locus. For each
$x\in E(X)$ the singular homology group
$H_{n-2}(X,X\setminus\{x\};\Z)$ has rank $2^{\aleph_0}$,
where rank means dimension after tensoring with $\mathbb Q$.
In dimension five the metrics can be taken with $\Ric_{g_i}>0$.
\end{theorem}

The rank of a tangent is the largest dimension of a Euclidean
factor it splits isometrically. Write $\ell(x)$ for the maximum
of these ranks at $x$. In Theorem~\ref{main} this maximum is
$n-2$ at every exceptional point. In Theorem~\ref{thm:main}
it is $n-4$. In both cases some tangent has rank $n-5$.
Thus the hypothesis on \emph{every} tangent in
\cite[Theorem 1.4(ii)]{BPS} is essential.

\paragraph{The topology of the limit and of its tangents.}
Menguy's four-dimensional example \cite[Theorem 0.6]{Menguy}
has a nonmanifold point even though all its tangents are
topologically Euclidean \cite[Section 1.2]{BPS}. Nifa
\cite[Theorem 3.2 and Corollary 3.4]{NifaTop} constructed an
isolated nonmanifold point with a unique tangent of the form
$\R^{n-2}\times C(S^1_{2\pi a})$, where $S^1_{2\pi a}$ is a
circle of length $2\pi a$. A neighbourhood of the point is a
topological cone on a double $Q\#(-Q)$. For $Q=\CP^2$ the link
of this topological cone is the double of the four-dimensional
cap used below, up to homeomorphism. For a related degeneration
of metrics with fixed volume form on a double see
\cite[Theorem 8.1]{NifaTop}.

Nifa \cite[Theorem 1.1 and Corollary 1.2]{NifaHom} also obtained
noncollapsed examples in which the nonmanifold locus has positive
finite $\HH^{n-2}$-measure and the image of neighbourhood homology
in degree two has infinite rank at the designated points.
See also the construction following Nifa in
\cite[Theorem 14.A]{Reed}, where the tangent is unique on the
designated set. The nonmanifold locus and $E(X)$ measure different
phenomena. The shrinking domains in the five-dimensional construction
of \cite{NifaHom} also give local rank continuum in degree three
by the argument of Remark~\ref{rem:nifa} below.
In the collapsed setting Hupp, Naber and
Wang \cite{HNW} obtained infinitely generated second homology on
every nonempty open set, and Zhou \cite[Theorem 1.2(iv)]{Zhou}
obtained infinite generation of the image of third homology
from every such set.

\paragraph{What the row construction adds.}
The five-dimensional construction in \cite[Chapter 1]{Reed}
describes both tangent topologies in Theorem~\ref{thm:main},
including the double of a Hopf disc bundle as one link.
We use a tube of variable radius with attached caps on a fixed
closed manifold $P_\star$. Every neighbourhood of an exceptional
point carries third homology whose image in the full space surjects
onto $\prod_{j=1}^\infty\Z$ in dimension five. We localize these
classes to disjoint subtrees to compute the rank of the relative
group. The point of the construction is the simultaneous realization
of this local homology, the equality of the two exceptional loci
and the change of tangent topology with the same closed manifold at every
finite stage. Controlling the intermediate scales also allows us to
compare two ways of measuring the change of topology.

\paragraph{Distance and mass.}
Put $p=n-2$, $q=n-4$ and $k=n-5$. Let $K_x$ be the compact
set of pointed closed unit balls of all tangents at $x$.
Let $A_x\subset K_x$ consist of the balls of tangents homeomorphic
to some tangent at $x$ splitting $\R^q$. The homeomorphisms here
are between whole cones. A vertex-centred unit ball determines
its cone by dilation. For $x\in E(X)$ put
$\mathcal N_x=K_x\setminus A_x$, so that $\mathcal N_x=K_x$
if no tangent splits $\R^q$. For $x\notin E(X)$ put
$\mathcal N_x=\varnothing$.

Let $\mathcal M_x$ be the weak subsequential limits as $J\to\infty$
of the probabilities
\[
 \frac1J\sum_{j=1}^J\delta_{\mathcal B_j(x)},\qquad
 \mathcal B_j(x)=(\bb_{2^{-j}}(x),2^j d,x).
\]
They live on the compact closure of the normalized balls at radii in $(0,1]$
in pointed Gromov--Hausdorff distance and are supported on
the tangent balls, by pointed compactness at small scales.
We use inner mass to avoid any measurability assumption on
homeomorphism classes. Define
\begin{equation}\label{massdef}
 \omega(x)=\sup_{\mu\in\mathcal M_x}
       \sup_{\substack{K\subseteq\mathcal N_x\\K\ {\rm compact}}}
               \mu(K),\qquad
 E_v=\{x\in E(X):\omega(x)\ge v\}.
\end{equation}
All measures of exceptional sets below are outer measures.

For $A_x\ne\varnothing$ let $\smin$ denote the limit as
$b\downarrow0$ of the upper frequency of dyadic shells containing
a radius at which the normalized ball has pointed GH distance
at least $b$ from $A_x$. For $A_x=\varnothing$ set $\smin=0$.
The precise convention is given in Section~\ref{sub:reference}.
Thus $\omega(x)$ measures the largest limiting mass outside
$A_x$, while the distance test counts mass outside its closure
when $A_x$ is nonempty.

\begin{samepage}
\begin{theorem}\label{thm:bridge}
Let $n\ge5$, $0<v\le1$ and let $h$ be an integer with $q\le h\le p$.
For $X\in\mathcal X_n$,
\[
 0\le \smin\le\omega(x),\qquad
 \dH\big(E_v\cap\{\ell\le h\}\big)\le (1-v)h+v(q-1).
\]
For $h=p$ and $h=q$ the bound is attained, with the following
values throughout the nonempty exceptional set in each example.
\[
\begin{array}{c|ccc}
 \ell(x)&\omega(x)&\smin&\dH E(X)\\ \hline
 p&v&0&p-3v\\
 q&v&v&q-v
\end{array}
\]
In particular the sharp upper bound for the Hausdorff dimension
of $\{x\in E(X):\ell(x)\ge q,\ \omega(x)-\smin\ge v\}$ is $p-3v$.
\end{theorem}

\end{samepage}

The role of the closure of $A_x$ is particularly transparent at
$v=1$. Both examples then have $\dH E(X)=n-5$ and $\omega(x)=1$
throughout $E(X)$. In the grid a subsequence of the empirical
probabilities converges to a point mass on a ball in
$\overline{A_x}\setminus A_x$, which has distance zero from $A_x$.
In the row the reference family is a closed singleton and the
distance test gives one. Section~\ref{sub:reference} expresses
this distinction for each limiting distribution separately.

\paragraph{Plan of the paper.}
Section~\ref{sec:prelim} records the comparison and homology
arguments common to the two constructions. The proof of the
sharp bound occupies Sections~\ref{sphere}--\ref{limit}.
The link path of Proposition~\ref{path} and the grid of
Proposition~\ref{grid} are combined in Section~\ref{match}.
The two sequences of radii in Section~\ref{sub:two-sequences-of-scales}
give the change of topology. Section~\ref{allscales} treats
arbitrary radii and proves Theorem~\ref{closure}. Only the strict
positivity assertion uses the later Lemma~\ref{lem:repair}.

The upper bounds of Theorem~\ref{thm:bridge} are independent
of either construction. Section~\ref{sec:common} proves them
and supplies the covering estimate for general gauges.
Section~\ref{sec:distribution} determines the sharp bounds for
upper and lower masses at maximum rank $p$.

For the second construction one can pass directly from
Section~\ref{sec:prelim} to Sections~\ref{sec:rows}--\ref{sec:limit},
using the slow variation estimate of
Section~\ref{sub:volume-and-return-paths}. The geometry of a
single row, the connection between rows and the passage to the
limit are treated in that order. Section~\ref{sec:rowfreq} gives
the frequency profiles and critical gauges at maximum rank $q$.
In particular, Corollary~\ref{cor:criterion} characterizes the
restrictions on the small-threshold splitting frequency profile
that recover the proposed $n-5$ bound when imposed at every
exceptional point.

\section{Preliminaries}\label{sec:prelim}

\subsection{Pointed convergence, tangent cones and volume}\label{sub:metric}

Write $B_r(x)$ and $\bb_r(x)$ for open and closed balls.
Unless a length metric is specified, subsets carry the ambient
distance. A space is proper if closed bounded sets are compact.
All products carry the square-sum distance. We use the
correspondence description of Gromov--Hausdorff distance
\cite[Chapter 7]{BBI}. For compact pointed spaces $(U,u),(V,v)$,
a pointed correspondence $\mathcal R\subset U\times V$ projects
onto both factors and contains $(u,v)$. Our normalization is
\[
 d_{\mathrm{pGH}}((U,u),(V,v))
 =\tfrac12\inf_{\mathcal R}
 \sup_{(a,b),(a',b')\in\mathcal R}
 |d_U(a,a')-d_V(b,b')|.
\]
The supremum is the distortion of $\mathcal R$. Dropping the
marked-pair requirement gives $d_{\mathrm{GH}}$. For open balls
we compute this distance on their completions, which are the
corresponding closed balls in our proper geodesic spaces.
On proper length
spaces we use pointed convergence on bounded closed balls.
Convergence also holds for radii tending to any positive radius.
Indeed these spaces are geodesic, so moving points inward along
minimizing segments costs at most the change in radius.
Uniform covering numbers on each bounded ball give pointed
precompactness by the compactness criterion in \cite[Chapter 7]{BBI}
and a diagonal argument.

\begin{definition}[Cones and tangents]\label{def:tangent}
For a compact metric space $Z$, identify $\{0\}\times Z$ to a
single vertex $o$ in $[0,\infty)\times Z$. The metric cone $C(Z)$
has distance given by
\begin{equation}\label{eq:chord}
 d^2((s,z),(t,w))=(s-t)^2+2st\big(1-\cos(\min\{\pi,d_Z(z,w)\})\big).
\end{equation}
We call $Z$ the link, and also allow the one-point cone.
For a Riemannian link with metric $H$ we write $C(H)$.
Its metric off the vertex is $dr^2+r^2H$. A tangent cone at $x$
is a pointed limit of $X_{x,r}=(X,r^{-1}d,x)$ as $r\downarrow0$
along a sequence. We write $\operatorname{Tan}(X,x)$ for all such
limits up to pointed isometry. Thus $x\in E(X)$ if two of these
limits have nonhomeomorphic underlying spaces.
\end{definition}

Recall the lower Ricci bound and the unit-ball volume bound
defining $\mathcal X_n$ in Section~\ref{sec:intro}.
Let $V_{-1}^n(r)$ be the volume of the radius-$r$ ball in the
simply connected space form of curvature $-1$. Bishop--Gromov
comparison \cite[Chapter 7]{Petersen} gives, on each approximant,
\[
 \frac{\vol B_r(z_i)}{V_{-1}^n(r)}
 \ge\frac{\vol B_R(z_i)}{V_{-1}^n(R)}
 \quad(0<r\le R).
\]
In particular if $d(z_i,x_i)\le D+1$ then $\vol B_r(z_i)\ge
c(n,D)v_0 r^n$ for $0<r\le1$, by taking $R=D+2$. Thus recentering
in a bounded set and rescaling by a small radius preserve a
uniform noncollapse bound. Comparing disjoint $t/2$-balls
with a fixed larger ball gives a bound $C_n t^{-n}$ on the
number of $t$-separated points in a rescaled unit ball for
$0<t<1$. It passes to pointed limits and bounds the Euclidean
splitting rank by $n$.

\begin{theorem}[Cheeger--Colding {\cite[Theorems 5.2 and 5.9]{CCI}}]
\label{thm:cc}
Let $(M_i,g_i,x_i)$ converge to $(X,d,x_0)$ as in the definition
of $\mathcal X_n$. Every tangent cone at every $x\in X$ is a
metric cone with vertex the marked point. If $z_i\to z$ under
the convergence and $r>0$, then
$\vol_{g_i} B_r(z_i)\to\vol_X B_r(z)$, where $\vol_X$ is
$n$-dimensional Hausdorff measure normalized to agree with
Lebesgue measure on $\R^n$.
\end{theorem}

The proof of the cone theorem uses an annular comparison
\cite[Theorem 4.91]{CCwarp} allowing paths in slightly larger
annuli. We record the comparison needed for both constructions
below. Colding and Naber \cite[Theorem 1.3]{CNholder}
compare tangent balls along the interior of a limit minimizing
geodesic at common scales. Here the point is fixed and the
sequence of scales varies.

\paragraph{Comparing a separating annulus with a cone.}
Work in a proper geodesic space, in rescaled units, and fix $L\ge1$.
Suppose a closed annulus separates an inner region containing the
base point from the exterior. In coordinates $[\alpha,\beta]\times Z$,
where $0<\alpha<1$ and $\beta>10(L+1)$, suppose lengths of paths
in the annulus agree within a factor $1+\zeta$, $0\le\zeta\le1$,
with those for $dt^2+t^2H$ on the cone of a compact Riemannian
link $(Z,H)$. If the inner region including its boundary has
diameter at most $C\alpha$, the pointed GH distance between the
closed $L$-balls about the base point and the cone vertex is at
most $C_L(\alpha+\zeta)$, with $C$ fixed.

Collapse the inner region and the model tip ball of radius
$\alpha$ to points. The respective distance errors are at most
$C\alpha$ and $2\alpha$, since a path needs at most one jump
in a collapsed set. In the truncated quotients, paths in the
annuli and paths through the collapsed points correspond with
the same length factor. This comparison also controls ambient
distances between points coming from either $L$-ball. Indeed,
after collapse such points and their partners have
$t\le\alpha+2L$ by radial travel, with $t=\alpha$ at the
collapsed point. Reaching the outer boundary and returning to
the other endpoint costs at least
$2(\beta-\alpha-2L)/(1+\zeta)>8L$ by the two radial crossings.
Travel via the collapsed point costs at most $8L$. Thus the exterior
cannot shorten the quotient distances. They are bounded by
$8L$, so the multiplicative error costs at most $8L\zeta$.
Lift the correspondence, pairing the base points. Shorten
paths from the base points to partners just outside either
$L$-ball by the excess radius. This adds at most a constant
times the same error. We also use continuity of cones under
GH convergence of compact length links, by \eqref{eq:chord}
with unchanged radii in link correspondences.

\subsection{Splitting rank, frequency and strata}\label{sub:strata}

\begin{definition}[Rank and frequency]\label{def:rank}
A pointed space splits $\R^j$ if it is pointed isometric to
$(\R^j\times W,(0,w))$ for a proper pointed length space $(W,w)$.
The largest such $j$, when finite, is its rank. Let $\ell(x)$
be the maximum rank of a tangent at $x\in X$. Set
\[
 \mathcal S^k=\{x:\ell(x)\le k\},\qquad
 M_q=\{x:\text{some tangent splits }\R^q
              \text{ and some tangent does not}\}.
\]
Following \cite[(2.1) and Theorem C]{HHL}, write
$P_q(W,w)=\bb_1^{\R^q\times W}((0,w))$ with the indicated centre.
Define
\begin{align*}
 d_q(x,r)&=\inf_{(W,w)}
 d_{\mathrm{pGH}}\big((\bb_r(x),r^{-1}d,x),P_q(W,w)\big),\\
 \freq_x(b)&=\limsup_{J\to\infty}\frac1J
 \#\left\{1\le j\le J:
   \max_{2^{-j-1}\le r\le2^{-j}}d_q(x,r)\ge b\right\}
 \qquad (b>0).
\end{align*}
The infimum ranges over all proper pointed length spaces.
The maximum on each dyadic shell exists by continuity in the radius and the
$1$-Lipschitz property of distance to a fixed family.
Call a shell bad at $b$ when it is counted in this formula.
We write $B_{q,b}(u)=\{x:\freq_x(b)\ge u\}$.
\end{definition}

A $k$-symmetric cone has the form $\R^k\times C(Z)$ with the
transverse vertex marked. If a metric cone splits $\R^k$, the
transverse factor is itself a cone. Indeed, the Euclidean
projection of a radial segment is affine. A ray through a point
of the zero slice therefore stays in that slice, where the
cone distance formula restricts to the same formula.
Thus the definition of $\mathcal S^k$ agrees with the classical
stratification.

For other indices $j$ use the same definitions of $M_j(X)$
and $d_j$ with $j$ in place of $q$.
\begin{theorem}[Cheeger--Jiang--Naber
{\cite[Theorem 1.12]{CJN}}]\label{thm:cjn}
For $X\in\mathcal X_n$ and $0\le k\le n-2$ one has
$\dH\mathcal S^k\le k$. At $\HH^k$-almost every point of
$\mathcal S^k$, every tangent splits $\R^k$.
\end{theorem}
For the covering estimates we use \cite[Theorem 1.7 and
Remark 1.10]{CJN}. Section~\ref{sub:local} separates the
equal-radius estimate at a finite cutoff from the packing bound
on an all-scale stratum. This avoids needing the full
variable-radius formulation $(U_j)$ in \cite[Appendix A]{HHL}.
The earlier quantitative stratification
bound of Cheeger and Naber \cite{CheegerNaber} has an exponent
loss $\eta>0$. In the covering argument of
Section~\ref{sub:word} this would leave an extra factor
$(R/t)^\eta$ when a ball of radius $R$ is refined at scale $t$.
The favorable scales of a gauge can be arbitrarily far apart.

\begin{theorem}[Bru\`e--Pigati--Semola {\cite[Theorem 1.4(ii)]{BPS}}]
\label{thm:bps}
Let $X\in\mathcal X_n$, $n\ge4$, and $x\in X$. If every tangent at $x$ is
$\R^{n-4}\times C(Z)$, with $Z$ allowed to depend on the
tangent, then all these transverse links are homeomorphic.
\end{theorem}

Consequently all tangents at such a point are homeomorphic.
For $q=n-4$ and $x\in E(X)$, some tangent must therefore fail to
split $\R^q$. If also $\ell(x)=q$, a tangent attaining this rank
does split $\R^q$. For $n\ge5$, Theorem~\ref{thm:cjn} now gives
\begin{equation*}
 E(X)\cap\{\ell=q\}\ \subset\ M_q\cap\mathcal S^q
       =M_q\cap\{\ell=q\},\qquad
 \HH^q(M_q\cap\mathcal S^q)=0 .
\end{equation*}
The two rank-$q$ gauge criteria start from this null set.

\subsection{Reference families and empirical distributions}\label{sub:reference}
A splitting test alone can count changes between homeomorphic
cones. We can instead compare a ball with the tangents at the
same point satisfying a topological condition. A rule $\mathsf{P}$
selects at each $x$ a union of unmarked homeomorphism classes
within $\operatorname{Tan}(X,x)$. Require that it select every
tangent at $x$ splitting $\R^q$. The smallest such choice
selects precisely the tangents homeomorphic to some tangent
at $x$ splitting $\R^q$. Two other rules select the tangents
homeomorphic to a product $\R^q\times Z$ for some topological
space $Z$, or those having zero local rational homology in
degree $n-2$ at every point.

Let $K_x^{\mathsf{P}}$ consist of the pointed closed unit balls
of the selected tangents at $x$. If this family
is nonempty, set
\[
 D_x^{\mathsf{P}}(r)=
 \operatorname{dist}_{\mathrm{pGH}}
 \big((\bb_r(x),r^{-1}d,x),K_x^{\mathsf{P}}\big).
\]
Set $D_x^{\mathsf{P}}=0$ for an empty family. Define
$\freq_x^{\mathsf{P}}$ using this distance in place of $d_q$
in Definition~\ref{def:rank}. Put
$s_x=\freq_x(0+)$ and $s_x^{\mathsf{P}}=\freq_x^{\mathsf{P}}(0+)$.
Denote the smallest rule by $\mathsf{P}_{\min}$, so
$K_x^{\mathsf{P}_{\min}}=A_x$.
Throughout, $\mu_*(D)$ is the supremum of $\mu(L)$ over
compact $L\subseteq D$.

\paragraph{A common formula for both frequencies.}
Write $\omega_+=\omega$ and put
\[
 \omega_-(x)=\inf_{\mu\in\mathcal M_x}\mu_*(\mathcal N_x),
 \qquad F_v=\{x\in E(X):\omega_-(x)\ge v\}.
\]
For a nonnegative continuous function $D$ on the compact closure
of the normalized balls at $x$, let $f_D^+(b)$ and $f_D^-(b)$
be the limsup and liminf of the proportions of dyadic shells
on which the maximum of $D$ is at least $b$. Then
\begin{equation}\label{eq:law}
 f_D^+(0+)=\sup_{\mu\in\mathcal M_x}\mu\{D>0\},\qquad
 f_D^-(0+)=\inf_{\mu\in\mathcal M_x}\mu\{D>0\}.
\end{equation}
Indeed the oscillation of $D$ on $[cR,R]$ tends to zero as
$R\downarrow0$ for each fixed $0<c<1$. Otherwise pass to a
tangent at the outer radii and take limits of the radius ratios.
Cone dilations identify the limiting normalized balls.
Consequently, along any subsequence with empirical limit $\mu$,
the empirical laws of the shell maxima converge to $D_\#\mu$.
Every limit of the proportions along this subsequence lies
between $\mu\{D>b\}$ and $\mu\{D\ge b\}$ by weak convergence.
Taking a subsequence realizing each extremum and then a further
weak limit gives
\[
 \sup_\mu\mu\{D>b\}\le f_D^+(b)\le\sup_\mu\mu\{D\ge b\},\qquad
 \inf_\mu\mu\{D>b\}\le f_D^-(b)\le\inf_\mu\mu\{D\ge b\}.
\]
For the upper frequency the suprema commute. For the lower
one, if $w<\inf_\mu\mu\{D>0\}$, the increasing open sets
$\{\mu:\mu\{D>1/m\}>w\}$ cover $\mathcal M_x$. This cluster
set is compact, so one of them covers it. This proves
\eqref{eq:law} without assuming continuity at any threshold.

For a pointed compact ball $B$, let $d_j(B)$ be its pointed GH
distance to the product balls of Definition~\ref{def:rank}
with $j$ in place of $q$. For a proper geodesic cone $(Y,o)$,
\begin{equation}\label{eq:conetest}
 d_j(\bb_1^Y(o))=0 \quad\Longleftrightarrow\quad
 Y\ \text{splits }\R^j .
\end{equation}
Indeed, as in \cite[proof of Lemma 2.1]{HHL}, dilate product
approximations of error less than $i^{-2}$ by $i$. The cone
ball becomes $\bb_i^Y(o)$ and the error is at most $1/i$.
Radial shortening gives convergence on every fixed ball.
The transverse factors inherit uniform covering numbers on
bounded balls as zero slices. A subsequence therefore converges
to a proper pointed length space, whose product with $\R^j$
is $Y$. The converse follows by restriction.

Put $T_x=K_x\cap\{d_q=0\}$. Then
$T_x\subseteq A_x\subseteq K_x^{\mathsf P}$.
Write $s_x^\pm=f_{d_q}^\pm(0+)$ and use the same signs
for the reference tests, so $s_x^+=s_x$. We obtain
\begin{equation}\label{eq:masschain}
 s_x^{\mathsf P,\pm}\le\omega_\pm(x)\le s_x^\pm .
\end{equation}
Indeed for $x\in E(X)$ and nonempty $K_x^{\mathsf P}$,
\[
 K_x\setminus\overline{K_x^{\mathsf P}}
 \subseteq \mathcal N_x\subseteq K_x\setminus T_x .
\]
The outer two sets are relatively open in $K_x$, so their
inner masses equal their measures. Apply \eqref{eq:law},
using that every $\mu\in\mathcal M_x$ is supported on $K_x$.
If the reference family is empty, its frequency is zero by
convention, while $T_x=\varnothing$ and $s_x^\pm=1$ by
\eqref{eq:law}.
Off $E(X)$ any nonempty reference family equals $K_x$.
In particular both inequalities are equalities at exceptional
points where $K_x^{\mathsf P}=A_x=T_x\ne\varnothing$.

For $x\in E(X)$ and any $\mu\in\mathcal M_x$ we have
\begin{equation}\label{eq:excessmass}
 \mu_*(K_x\setminus A_x)=
 \mu(K_x\setminus\overline{A_x})+
 \mu_*(\overline{A_x}\setminus A_x).
\end{equation}
Indeed, intersect any compact subset on the left with
$\overline{A_x}$. Its remaining part has measure at most the
first term on the right. Conversely approximate the open
complement from within by compact sets and take disjoint
unions with the compact sets used in the second term.
For the mass in \eqref{massdef} we take the supremum of
the entire right side of \eqref{eq:excessmass} over distributions.
By \eqref{eq:law}
the first term alone gives the distance test after taking its
supremum, provided $A_x$ is nonempty.

\subsection{Hausdorff and packing measures}\label{sub:measures}

\begin{definition}[Gauges and measures]\label{def:measures}
A gauge $g$ is a nonnegative nondecreasing function on some
$[0,r_0]$ with $g(0)=0$ and $\lim_{t\downarrow0}g(t)=0$.
We impose neither continuity away from zero nor a doubling
condition. For $A\subset X$, the diameter construction of
Hausdorff measure \cite[Chapter 2]{Rogers} takes the form
\[
 \HH^g(A)=\lim_{\delta\downarrow0}\inf
 \left\{\sum_j g(\diam U_j):
   A\subset\bigcup_j U_j,\ \diam U_j\le\delta\right\}.
\]
The packing premeasure and the associated packing measure are
\begin{align*}
 \mathcal P^g_0(A)&=\lim_{\delta\downarrow0}
 \sup\left\{\sum_j g(2r_j):
 \begin{array}{l}
 x_j\in A,\quad 0<2r_j\le\delta,\\
 B_{r_j}(x_j)\text{ pairwise disjoint}
 \end{array}\right\},\\
 \mathcal P^g(A)&=\inf\left\{\sum_j\mathcal P^g_0(A_j):
                            A\subset\bigcup_j A_j\right\}.
\end{align*}
All covers are countable and the packing balls are open.
For $g(t)=t^s$, $s>0$, we use the superscript $s$.
We take $\HH^0$ to be counting measure. The dimensions
$\dH A$ and $\dim_{\mathrm P} A$ are the infima of $s>0$ for
which $\HH^s(A)=0$ and $\mathcal P^s(A)=0$, respectively.
\end{definition}

The two steps in packing go back to Taylor and Tricot
\cite{TaylorTricot}. In Edgar's terminology
\cite[Definitions 1.4--1.6]{Edgar} we use type (b) packings
with radius cost $\varphi(r)=g(2r)$, allowing also the
discontinuous gauges above. Even when the diameter of an open
ball is smaller than $2r$, the cost is $g(2r)$. This choice
matters in Section~\ref{sub:pack}. In both constructions a
gauge vanishing near zero gives the zero measure.
The power convention for $\HH^n$ differs from $\vol_X$ by a
dimensional constant.

We use the mass distribution principle in its elementary metric
form (compare \cite[Mass distribution principle 4.2]{Falconer}).
If a probability $\mu$ supported on a compact set $F$ satisfies
$\mu(\bb_r(x))\le Cg(r)$ for all $x\in F$ and $0<r<r_*$
with $C,r_*>0$ independent of $x$, then $\HH^g(F)\ge1/C$. Indeed a set $U$ meeting
$F$ is covered on $F$ by a closed ball of radius $\diam U$
centred in $U\cap F$. Singletons have zero mass by passage to
the limit. Summing the bounds for $\mu^*(U)$ over a cover
proves the claim without changing the argument of the gauge.

For this probability and a positive gauge $g$, put
$M_g(r)=\sup_{x\in F}\mu(\bb_r(x))/g(r)$.
If $M_g(r)\to0$, every set of positive outer probability has
infinite $\HH^g$ measure by the same covering argument.
If $\liminf_{r\downarrow0}M_g(r)=0$, every such set $A$
has infinite $\mathcal P^g$ measure. Indeed a maximal
$r$-separated subset of $A\cap F$ gives a closed $r$-ball cover
of $A\cap F$ and an open $r/2$-ball packing of cost at least
$\mu^*(A)/M_g(r)$. This proves infinite packing premeasure
along a sequence. Every countable cover has a member meeting
$A$ in positive outer probability, giving infinite packing
measure. In either case $F$ is not $\sigma$-finite for the
corresponding measure.

In particular $\dH A\le\dim_{\rm P}A$. Indeed on a bounded set a maximal
$r$-separated family gives a cover by closed $r$-balls and
a packing by open $r/2$-balls. Thus $\HH^a(A)\le 2^a
\mathcal P^a_0(A)$ for $a>0$, and one can then take
countable covers and exhaust the space by bounded regions.

The normalization of the Ricci bound is harmless even for the
dyadic and gauge statements below. For a general bound $-\Lambda g$
multiply distances by $2^m$ with an integer $m\ge0$ such that
$2^{-2m}\Lambda\le n-1$. This shifts the dyadic scales by $m$,
preserving all asymptotic frequencies and empirical limits.
The gauge in the new metric is $r\mapsto g(2^{-m}r)$, so both
covering and packing costs agree at small scales. The power-ratio
tests and logarithmic orders below are invariant under this
change. In $G_{g,d}$ of Section~\ref{sub:word}, substitution
rescales the argument by $2^{-m}$ and the value by
$2^{-m(n-5)}$, with the upper endpoint of the infimum changed
to $2^{-m}$. That endpoint has no effect on $\lambda_{g,d}$.

\subsection{Curvature and gluing conventions}\label{sub:curv}

We use $\Delta=\tr\Hess$ and the outward second fundamental form
$\II(U,V)=\langle\nabla_U\nu,V\rangle$. In particular the
boundary of a Euclidean ball has positive second form.
For a warped product $ds^2+R(s)^2 h$ with fibre dimension $a$
and $h$-unit vector $e$, the curvature formulas of Bishop and
O'Neill \cite[Lemma 7.4]{BO} give
\begin{align*}
 \Ric(\partial_s,\partial_s)&=-aR''/R,\qquad
 \Ric(\partial_s,e)=0,\\
 \Ric(e/R,e/R)&=R^{-2}
 \big(\Ric_h(e,e)-RR''-(a-1)(R')^2\big).
\end{align*}
Thus the cone over a smooth $a$-dimensional link has nonnegative
Ricci curvature away from its vertex precisely when
$\Ric_h\ge(a-1)h$. In a metric
$ds^2+A(s)^2h_1+D(s)^2h_2$, a plane with one direction in
each fibre has curvature $-A'D'/(AD)$
\cite[Propositions 2.4--2.5]{DU}. We apply this identity only
where both coefficients depend on the base variable alone.

For a metric $dx^2+g_x$ let $S=g_x^{-1}\partial_x g_x/2$.
In tangential endomorphism notation the slice formulas are
\begin{align}
 \Ric_{xx}&=-\tr(S'+S^2),\qquad
 \Ric_{x\cdot}=\Div S-d_{\rm slice}\tr S,\notag\\
 \Ric^\top&=\Ric_{g_x}^\sharp-S'-(\tr S)S .\label{eq:slice}
\end{align}

Under $\widehat g=e^{2u}g$ in dimension $m$ one has
\begin{align*}
 \Ric_{\widehat g}-\Ric_g
   &=-(m-2)(\Hess u-du\otimes du)
     -\big(\Delta u+(m-2)|du|^2\big)g,\\
 \widehat\II&=e^u\big(\II+\partial_\nu u\,g_{\partial}\big).
\end{align*}
These follow from the conformal change of connection and Ricci
tensor \cite[Theorem 1.159(a),(d)]{Besse}, written with our
Laplacian. We use $u=-v$ in Section~\ref{sub:restore} and a
conformal product chart in Section~\ref{sec:smoothing}.

When two smooth pieces meet isometrically, we compare their
outward forms on the common tangent space. Perelman's smoothing
argument \cite[Section 4]{Perelman} treats positive Ricci
curvature and a positive definite sum of the two forms.
For a semidefinite sum, Schlichting
\cite[Theorem 7.1]{Schlichting} gives smooth approximation with
an arbitrarily small loss in the Ricci lower bound.
Ketterer \cite[Theorem 1.2]{Ketterer} proves a weighted
approximation theorem. With constant densities the additional
boundary inequality follows from the trace of the semidefinite
sum. For complete unweighted $m$-manifolds with $\Ric\ge K g$
glued along their entire isometric compact boundaries, his
Corollary~1.5 characterizes $\mathrm{CD}(K,m)$ by this sum
being nonnegative. Reiser and Tripaldi \cite[Theorem A]{RT}
also preserve positive Bakry--\'Emery Ricci curvature under
semidefinite gluing and a weighted mean curvature condition,
leaving the data fixed outside an arbitrarily small neighbourhood.

Reiser and Wraith \cite[Theorem A(i)]{RW} treat intermediate
Ricci curvature under a semidefinite boundary inequality.
For smoothly parametrized pieces with a strict Ricci margin
and positive definite sum of the two forms, Nifa
\cite[Proposition 7.2]{NifaTop} gives a smooth family of
smoothings supported in prescribed collars.
Our interfaces run into conical collars. We need a specific
smoothing there, with a link depending on the angular width
alone. Lemma~\ref{lem:smooth} preserves the exact cone in a
smaller collar, Lemma~\ref{lem:width} estimates the derivatives
under a change of width, and Proposition~\ref{prop:connection}
fixes the ratio of true radii before the final widths are chosen.

\subsection{Bundles and local homology}\label{sub:topology}

For a Euclidean vector bundle $\xi$, write $D(\xi)$ and $S(\xi)$
for its closed unit disc and unit sphere bundles. The fibre of
the tautological bundle $\mathcal L$ at a line $L\in\CP^1$ is
$L$ itself. Its unit circle bundle is the Hopf fibration
$S^3\to S^2$. Put $W=D(\mathcal L)$ and write $DW$ for the
double along its boundary by the identity. The description of
projective tangent spaces in \cite[Section 14]{MS} identifies
the normal line of $\CP^1\subset\CP^2$ at $L$ with
$\operatorname{Hom}(L,\mathbb C^3/\mathbb C^2)$.
Indeed the points $[z_0:z_1:z_2]$ with
$|z_2|\le\|(z_0,z_1)\|$ are graphs of maps on the line
$[z_0:z_1]$ of norm at most one. They form $D(\mathcal L^*)$,
and the complementary affine chart region is an open ball.
A Hermitian metric identifies $\mathcal L^*$ and $\mathcal L$
as real bundles, reversing fibre orientation. Thus $W$ is a
punctured projective plane up to orientation.

Two facts about smooth identifications will be used.
For a smooth family $\omega_t$ of positive volume forms on a
closed connected oriented manifold with constant total volume,
Moser's theorem \cite[Theorem 2]{Moser} gives an isotopy
$\psi_t$ with $\psi_0=\Id$ and $\psi_t^*\omega_t=\omega_0$.
In Proposition~\ref{prop:connection} we choose such an isotopy
to preserve the Hopf coordinates. In dimension five, Barden's
classification \cite[Theorem 2.3 and Corollary 2.3.1]{Barden}
implies that homeomorphic closed simply connected smooth
five-manifolds are diffeomorphic. This will identify the
approximating manifolds before we take the torus product.

Local homology at $y\in Y$ means $H_j(Y,Y\setminus\{y\};\Z)$.
Excision makes this a neighbourhood invariant. At a cone vertex
the exact sequence of the pair gives, for $j\ge1$ and nonempty
link $Z$,
\[
 H_j(C(Z),C(Z)\setminus\{o\};\Z)
      \cong\widetilde H_{j-1}(Z;\Z).
\]
Products with $\R$ shift local homology up by one, with no
local contractibility assumption. Write
$G_j=H_j(Y,Y\setminus\{y\};\Z)$,
$V=Y\times\R$, $A=(Y\setminus\{y\})\times\R$,
$B=Y\times(\R\setminus\{0\})$ and $U=A\cup B$.
Excision for this open cover gives
$H_j(U,A)\cong H_j(B,A\cap B)\cong G_j\oplus G_j$.
Under projection to $Y$, the map to $H_j(V,A)\cong G_j$
is addition. It is onto in every degree. The exact sequence
of the triple $A\subset U\subset V$ identifies $H_j(V,U)$,
for $j\ge1$, with the kernel of addition in degree $j-1$,
namely $G_{j-1}$. Iterate and use excision in a torus chart.
The same argument applies with rational coefficients.
We also use $\widetilde H_j(\Sigma Z;\Z)\cong
\widetilde H_{j-1}(Z;\Z)$ for $j\ge1$, by reduced
Mayer--Vietoris on the complements of the suspension poles
\cite[Section 2.2, Exercise 32]{Hatcher}.

\begin{lemma}[Cycles on shrinking sets]\label{lem:shrinking}
Let $Y$ be a separable geodesic metric space, $x\in Y$ and $d\ge2$.
Suppose that there are continuous maps
\[
 S^d\xrightarrow{a_j}Y\xrightarrow{p_i}(Z_i,*_i),\qquad
 \lambda_i:H_d(Z_i;\Z)\longrightarrow\Z
\]
where the $\lambda_i$ are homomorphisms and
$\lambda_i\big((p_i\circ a_j)_*[S^d]\big)=\delta_{ij}$.
Suppose that $a_j(S^d)$ and the closed supports
$\overline{\{p_j\ne *_j\}}$ lie in $B_{r_j}(x)$ with $r_j\to0$,
and that each $p_j$ is constant equal to $*_j$ near $x$.
For every neighbourhood $U$ of $x$, after discarding finitely many
indices the map
\[
 H_d(U;\Z)\longrightarrow H_d(Y;\Z)
 \xrightarrow{(\lambda_i(p_i)_*)_i}\prod_i\Z
\]
is onto. Moreover $H_d(Y,Y\setminus\{x\};\Z)$ has rank $2^{\aleph_0}$.
\end{lemma}
\begin{proof}
Discard enough initial terms that the balls lie in $U$.
Choose disjoint closed balls in $S^d$ with diameters tending to
zero and with a single accumulation point outside them.
Given integers $m_j$, map a smaller concentric ball, modulo its
boundary, to $S^d$ with degree $m_j$ and follow it by $a_j$.
On the surrounding shell follow a minimizing path from the
boundary value to $x$, constant on each concentric sphere.
Send the complement to $x$. Each image lies in $B_{r_j}(x)$,
so the resulting map is continuous even at the accumulation point.

After composition with a fixed $p_i$ only finitely many balls
contribute. Collapse the complement of the union of the interiors
of these finitely many closed balls. This gives a finite wedge of
spheres, and the quotient map sends the fundamental class to the
sum of their classes with the induced orientations, as one sees
by projecting to each summand. On each quotient sphere write the shell
map as $\gamma(t)$, from the inner sphere at $t=0$ to the
collapsed outer sphere at $t=1$. The homotopy $\gamma((1-s)t)$
fixes its inner value. It is a free homotopy on that sphere,
so it preserves the induced homology class. By finite additivity
on the wedge the resulting class has $i$th coordinate $\sum_j m_j\delta_{ij}=m_i$. This realizes
the whole sequence by one fundamental class in ordinary singular
homology.

The support of a singular cycle avoiding $x$ is compact and
disjoint from $x$. Its image sequence is therefore finitely
supported. Write $D$ for the displayed map out of $H_d(Y;\Z)$
and $j$ for the canonical map to $H_d(Y,Y\setminus\{x\};\Z)$.
By exactness $D(\ker j)\subseteq\bigoplus_i\Z$, so
\[
 \operatorname{im}j\longrightarrow
     \left(\prod_i\Z\right)\big/\left(\bigoplus_i\Z\right),
 \qquad j(z)\longmapsto[D(z)]
\]
is a well-defined surjection. Tensoring the inclusion of
$\operatorname{im}j$ into the relative group with $\mathbb Q$
preserves injectivity. Encode finite binary
words by integers. The sets of prefixes of distinct infinite binary
strings have finite pairwise intersections, so their indicator
sequences are linearly independent modulo finite support.
This gives the lower rank bound. For the reverse bound, every
singular simplex is determined by its values on a countable
dense set and $Y$ has cardinality at most $2^{\aleph_0}$.
\end{proof}

\begin{remark}[A consequence of Nifa's construction]\label{rem:nifa}
The five-dimensional example in the proof of
\cite[Theorem 1.1]{NifaHom} illustrates the lemma. We give the
deduction to distinguish the local homology assertion from the
simultaneous occurrence of two tangent topologies.
Fix $x$ in the marked set $\iota(F)$ of that construction. By
\cite[Lemma 2.1, Propositions 2.3 and 2.4, and the proof of
Theorem 1.1 on page 39]{NifaHom}, after taking a subsequence
there are domains $W_i$ diffeomorphic to
$(S^3\times S^2)\setminus\operatorname{int}D^5$ and maps
\[
 f_i:W_i\to Y,\qquad \pi_i:Y\to W_i/\partial W_i .
\]
Here $Y$ denotes the limit. The sets $f_i(W_i)$ lie in balls
about $x$ of radii tending to zero by (2.4) of that paper.
The map $\pi_i f_i$ is the quotient, while $\pi_i f_j$ is the
base point for $j\ne i$. In particular $\pi_i(x)=*$ by continuity.
Also $\{\pi_i\ne *\}\subset f_i(W_i)$. Indeed, in the graph
convergence used in the proof of \cite[Proposition 2.3]{NifaHom},
a nonbase value is approximated by nonbase values on the copies
of $W_i$. Compactness of $W_i$ and uniform convergence of its
inclusions give the asserted containment. On the quotient collapse
a smaller boundary collar to the base point, reparametrizing a
larger collar relative to its outer edge. This self-map is
homotopic to the identity and makes the composite $p_i$ constant
on a neighbourhood of $x$.

The inclusion into $S^3\times S^2$ and the quotient by
$\partial W_i=S^4$ both induce isomorphisms on $H_3$, by
excision and the exact sequences of the pairs. A generator
in $W_i$ is spherical. Choose $S^3\times\{z\}$ missing an
interior centre of the deleted disc and retract the punctured
disc to its boundary. Compose the resulting sphere with $f_i$
to obtain $a_i$. Lemma~\ref{lem:shrinking} now gives local
rank continuum in degree three. This conclusion uses the
specific maps of the construction and does not follow from
the infinite rank assertion in degree two alone.

There is also a distinction at finite stages. For every $m$,
all sufficiently late manifolds in that sequence contain the
first $m$ of the selected domains, disjointly, by
\cite[p.~34, (9.3) and the following paragraph]{NifaHom}.
Collapse the complement of the interior of each to a point
in its own coordinate. Evaluating on the $m$ spheres above
gives the identity matrix. Thus the third Betti numbers of
that particular sequence tend to infinity. This says nothing
about other possible realizations of its limit. In
Theorem~\ref{thm:main} the approximating manifold is fixed.
\end{remark}

\section{A degeneration of four-spheres}\label{sphere}
Write $P=S^3/Q_8$ for the quotient of the unit quaternions by the
quaternion group of order eight, with its curvature-one metric.
Put $L=\pi/3$ and $x(t)=\sin(3t)/3$.

\begin{proposition}\label{path}
There is a path starting at the unit round metric on $S^4$,
smooth on compact parameter intervals after reparametrization,
with $\Ric\ge\kappa g$ for a fixed $\kappa>0$, bounded diameter
and volume bounded above and away from zero. At its open end
it converges in Gromov--Hausdorff distance to the completion
\[
 Z=\overline{((0,L)\times P,\ dt^2+\alpha^2 x(t)^2g_P)}
\]
for some fixed $\alpha>0$. The volumes tend to the volume of
the regular part of $Z$.
\end{proposition}

\begin{proof}
Use the action by conjugation of $\mathrm{SO}(3)$ on the unit
sphere in the traceless real symmetric $3$ by $3$ matrices and
lift it to $\mathrm{SU}(2)$. A matrix with distinct eigenvalues
has stabilizer $Q_8$ in the lifted action. In the unit quaternion
basis $[e_1,e_2]=2e_3$ cyclically, let $\sigma_i$ be the dual
left invariant forms. Their squares descend to $P$.
On the regular part write
\[
 dt^2+\sum_{i=1}^3 f_i(t)^2\sigma_i^2,\qquad 0<t<L.
\]
The round functions are $4\sin u_i$ for
\[
 (u_1,u_2,u_3)=(t,L+t,L-t).
\]
We use the round formula and smoothness criterion of
Bettiol and Krishnan \cite[Section 3, Proposition 3.1]{BK}.
Our generators project to twice their rotation generators.
At the left end it suffices that $f_1$ be odd with derivative $4$
and $f_2(t)=f_3(-t)$ under smooth extension, with positive
common value at zero. At the other end reverse $t$ and
interchange indices $1,3$.

The sign changes in the isotropy representation make Ricci
diagonal. In the orthonormal frame, with $i,j,k$ cyclic, its
entries are
\begin{align}
 R_0&=-\sum_i f_i''/f_i,\label{r0}\\
 R_i&=\frac{2(f_i^4-(f_j^2-f_k^2)^2)}{f_i^2 f_j^2 f_k^2}
       -\frac{f_i''}{f_i}
       -\frac{f_i'}{f_i}\left(\frac{f_j'}{f_j}+
                              \frac{f_k'}{f_k}\right).\label{ri}
\end{align}
In fact, on an orbit the bracket coefficients are
$\lambda_i=2f_i/(f_j f_k)$. The Koszul formula gives
$2\langle\nabla_i e_j^*,e_k^*\rangle=\lambda_k-\lambda_i+\lambda_j$
in its unit frame $e_i^*$, where $\nabla_i=\nabla_{e_i^*}$.
Summing the two sectional curvatures gives
$(\lambda_i^2-(\lambda_j-\lambda_k)^2)/2$ (see also \cite[Theorem 4.3]{Milnor}).
The other terms follow from the principal curvatures $f_i'/f_i$
and the radial curvatures $-f_i''/f_i$.

\paragraph{The path.}
First apply the Cheeger deformation to the round sphere, using
the bi-invariant group metric $(4\delta)^2\sum_i\sigma_i^2$.
Minimizing squared length over vertical translates in the
product gives the new functions
\[
 H_\delta(u_i),\qquad H_\delta(u)=
       \frac{4\delta\sin u}{\sqrt{\delta^2+\sin^2 u}} .
\]
The parameter $(4\delta)^{-2}$ starts at zero. Every horizontal
two-plane projects injectively to the sphere factor, since a
horizontal vector with zero sphere component is orthogonal in
the group factor to every group direction. The submersion
curvature formula thus gives positive sectional curvature,
including at the two singular orbits. Stop at $\delta=\delta_0$
small, to be fixed below.

On the left half let $X_1=x$ and
\[
 X_2=X_3=\delta(1-\chi(t/\delta))+\chi(t/\delta)x,
\]
where $\chi$ is smooth and increases from zero to one between
$1/3$ and $2/3$. Reflect and interchange $1,3$ on the right.
Put
\begin{equation}\label{fi}
 f_i=(1-a/4)H_\delta(u_i)+aX_i .
\end{equation}
First increase $a$ from zero to $\alpha$ at $\delta_0$, then
let $\delta\downarrow0$ at $a=\alpha$. Near $t=0$, $f_1$ is odd
with $f_1'(0)=4(1-a/4)+a=4$. Since $X_2=X_3=\delta$ there,
$f_2(t)=f_3(-t)$ with positive common value at zero.
The other end follows by reflection using $H_\delta(\pi-u)=H_\delta(u)$.

\paragraph{Uniform curvature bounds.}
Take $K>2$ large and then $\delta_0$ so small that $K\delta_0<L/2$. On
$K\delta\le t\le L-K\delta$, all $X_i=x$ and
$\sin u_i\ge 2K\delta/\pi$. Since
$H_\delta'(u)=4\delta^3\cos u/(\delta^2+\sin^2 u)^{3/2}$
and $H_\delta''<0$ on $(0,\pi)$, setting
$D=4\delta(1-a/4)+ax$ gives
$1-C/K^2\le f_i/D\le1$,
$|f_i'|\le C/K^3+\alpha$ and $f_i''<0$.
In $D^2 R_i$, omitting the nonnegative second derivative
term leaves a continuous expression in $f_j/D,f_j'$ with
value $2$ at equal unit ratios and zero derivatives.
It is at least one for $K$ large and $\alpha$ small.
The radial term is positive by strict concavity of at least
one function. On the noncompact part of the path,
\[
 R_0\ge 27\alpha x/D\ge c(\alpha,K)>0
\]
since $x\ge 2K\delta/\pi$.

On $0\le t\le K\delta$ put $y=t/\delta$ and scale the metric
by $\delta^{-2}$. As $(a,\delta)\to(0,0)$, the functions $f_i(\delta y)/\delta$
converge smoothly on $[0,K]$ to
\[
 F(y)=4y/\sqrt{1+y^2},\qquad G(y)=H(y)=4.
\]
Indeed, $\sin(\delta y)/\delta\to y$ smoothly,
$H_\delta(L\pm\delta y)/\delta\to4$ smoothly, and the scaled
$X_i$ have bounded derivatives of every fixed order.

The Ricci entries of the scaled metrics converge uniformly up
to $y=0$. To see the cancellation, multiply each entry by $y^2$.
The resulting expressions are smooth in the scaled functions,
their first two derivatives, the first function divided by $y$,
and $y$, with denominators bounded away from zero. These products
converge in $C^2$. Each vanishes to second order at zero by
smoothness of the corresponding metric. Taylor's integral
formula therefore permits uniform division by $y^2$.
The limiting entries $R_0,R_1,R_2=R_3$ are
\[
 \frac{3}{(1+y^2)^2},\qquad
 \frac{3}{(1+y^2)^2}+\frac{2F^2}{4^4},\qquad
 \frac4{4^2}-\frac{2F^2}{4^4}.
\]
All have a positive minimum on $[0,K]$. With $K$ fixed,
joint convergence gives a common positive lower bound on
$0\le a\le\alpha$, $0<\delta\le\delta_0$ for sufficiently
small $\alpha,\delta_0$, including the entire tail at
$a=\alpha$. Both end regions now have Ricci curvature
at least $c_K/\delta^2$ in the original scale. Compactness of
the initial parts completes the uniform bound.

Finally the functions tend uniformly to $\alpha x$ and converge
smoothly on compact interior intervals. The region $t\le r$
has intrinsic diameter at most $2r+C(\delta+r)$ by joining
points through the orbit at $r$. The other end satisfies the
same estimate. Collapsing the two regions separately costs at
most the sum of their diameters, since a shortest chain need
visit each collapsed point only once. Taking first $\delta\to0$
and then $r\to0$ proves the metric convergence. Integration of
$f_1 f_2 f_3$ gives volume convergence with
\[
 \vol(Z)=\frac{2\pi^2}{8}\alpha^3\int_0^L x(t)^3\,dt
 =\frac{\pi^2\alpha^3}{243}=\frac{\alpha^3}{648}\vol(S^4).
\]
\end{proof}

\subsection{Volume and return paths}\label{sub:volume-and-return-paths}
Normalize the metrics of Proposition~\ref{path} to the volume
of the unit round sphere. This gives a uniform lower bound
$\Ric_h\ge\kappa_1 h$, since multiplication of lengths by
$(\vol(S^4)/\vol_g(S^4))^{1/4}$ is uniformly bounded above
and below. Let $Z_0$ denote the correspondingly normalized limit.
Choose a nondegenerate closed interval
$[\rho_-,\rho_+]\subset(0,1)$ so small that
\begin{equation}\label{margin}
 2\rho_+<1,\qquad 3(2\rho_+)^2<\kappa_1/2 .
\end{equation}
Require in addition that $\rho_+\diam Z_0<\pi$.
This interval stays fixed throughout the construction.

Choose $\delta_j\downarrow0$ in the final part of the path.
For each $j$ follow the normalized path up to $\delta_j$.
Make the volume form constant by Moser's argument.
Indeed for the forms $\omega_v$ along the path choose
$V_v$ with $\operatorname{div}_{\omega_v}V_v=-\dot\omega_v/\omega_v$
by solving the scalar Poisson equation with mean-zero solution
for the current metric. The right hand side has mean zero and
the solutions depend smoothly on the parameter. The flow
starting at the identity pulls $\omega_v$ back to $\omega_0$.
On stationary intervals the field vanishes.
Now retrace the pulled-back path exactly. The resulting loop
$h_j(v)$, $0\le v\le1$, starts and ends at the same round
metric in the same coordinates. By smooth reparametrization
flat at the joins, arrange that its motion is supported in
two fixed compact subintervals of $(0,2/5)$ and $(3/5,1)$,
respectively, with the terminal metric on $[2/5,3/5]$.
Choose a smooth nonnegative function $\psi$ of integral one,
supported in the same two open intervals and bounded below
by a positive constant on both compact subintervals.

\paragraph{Slow variation with fixed volume form.}
The annulus argument below also occurs in
\cite[Lemma 1.4]{Reed}. We record how its logarithmic
length depends on the slope drop for use on the return path.
Let $G(v)$, $0\le v\le1$, be a smooth path on a closed
four-manifold with fixed volume form. Let $\psi$ be a smooth
nonnegative probability density supported in $(0,1)$, positive
on $\operatorname{supp}\partial_vG$. Suppose
$0<p_-\le p_+\le P$ with $p_-$ bounded away from zero,
$\Delta=p_+-p_->0$ and
$\Ric_G\ge(3p_+^2+\delta)G$ for some $\delta>0$.
Put $v=W^{-1}\log(r/r_0)$,
$A(r_0)=p_+r_0$ and $A'=p_+-\Delta\int_0^v\psi(u)\,du$.
Then $dr^2+A^2G(v)$ has nonnegative Ricci curvature for
$W\ge C/\Delta$, with $C$ depending only on the path, the
density, $\delta$ and the slope bounds.

Indeed, $p_-\le A',A/r\le p_+$. Write a dot for
$\partial_{\log r}$, $u=r/A$ and $U=G^{-1}\dot G/2$.
Since $\tr U=0$, substitution of
$S=(A'/A)\Id+U/r$ into \eqref{eq:slice} gives, in unit frames,
as in \cite[(5.8)--(5.10)]{HHL},
\begin{align}
 r^2\Ric_{rr}&=-4u\dot A'-\tr(U^2),\qquad
 r^2\Ric_{r\cdot}=u\Div_G U,\label{mix}\\
 r^2\Ric^\top
 &=u^2(\Ric_G^\sharp-3(A')^2\Id)
  -u\dot A'\Id-\dot U+(1-4uA')U .\label{tan}
\end{align}
We have $|U|+|\Div_G U|\le C_0/W$ and $|\dot U|\le C_0/W^2$.
For large $W$ the tangential block dominates a fixed positive
multiple of the identity. On the support of the motion the Schur
complement is at least $4u\Delta\psi/W-C_1/W^2$. Elsewhere the
link is stationary and $-\dot A'\ge0$. This proves the assertion.
On an affine constant-link interval the true radius is $A/A'$.

\begin{lemma}\label{loop}
There are finite constants $C_j\ge1$ such that if
$\rho_-\le\sigma\le3\rho_+/2$, $0<b<\rho_+/2$ and
$W\ge C_j/b$, then for any $r_0>0$ the metric
\begin{align*}
 &dr^2+A(r)^2h_j(v),\qquad
   v=W^{-1}\log(r/r_0),\quad r_0\le r\le r_0 e^W,\\
 &A(r_0)=(\sigma+b)r_0,\qquad
   A'(r)=\sigma+b-b\int_0^v\psi(u)\,du
\end{align*}
has nonnegative Ricci curvature. Both end collars are round
cones with sphere slopes $\sigma+b$ and $\sigma$, respectively.
The central interval is an exact cone over a scaled copy of
the terminal link. Moreover
$\|h_j^{-1}\partial_{\log r}h_j\|\le b$.
\end{lemma}

\begin{proof}
Apply the preceding estimate to $G=h_j$, $p_+=\sigma+b$ and
$p_-=\sigma$. The uniform margin follows from \eqref{margin}.
Increasing $C_j$ to dominate
$\sup_v\|h_j^{-1}\partial_v h_j\|$ gives the speed bound.
The prescribed stationary intervals of the path and the support
of $\psi$ give the three affine conical pieces.
\end{proof}
In these pieces $A/A'$ is comparable to $r$ uniformly in $j$.

\section{Grids at small densities}\label{grids}
We give the precise input from Hu, Huang and Liu
\cite[Section 5, pages 31--49]{HHL} and prove the extension in
density needed here. We use their graph profiles, transport,
normal-coordinate interpolation and curvature corrections.
Their stated construction takes the normalized link volume
close to one. The following two estimates remove this
restriction. All constants in this section may depend on a
fixed compact interval $I\subset(0,1)$ of normalized link volumes.
For the gauge results it is important to control the two neck
lengths separately. We work with $p=3$, although the two estimates hold for $p\ge2$.

\subsection{The volume equation}\label{sub:the-volume-equation}
Use coordinates $(z,w)\in\R^p\times\R^2$, $\varrho=|w|$,
and $|z|=\cos\phi$, $\varrho=\sin\phi$ on the unit sphere.
For $0<\eps<1/4$ let $H_s=(|w|^2+s^2|z|^2)^{1/2}$,
$J=1+\log(1/\eps)$, and use the path of norms in
\cite[(5.1)]{HHL},
\[
 H_*=\tfrac13\left(H_1+H_\eps+
             (J-1)^{-1}\int_\eps^1 H_s\,\frac{ds}{s}\right),
 \qquad H=(1-\beta)H_j+\beta H_*,
 \quad j\in\{1,\eps\},\quad 0\le\beta\le1 .
\]
The graph cone of $cH$ has link parametrized by
$\xi\mapsto B(\xi)(\xi,cH(\xi))$, where
$B=(1+c^2H^2)^{-1/2}$. Its volume divided by the unit sphere
volume is
\[
 V(c)=\frac{1}{\vol(S^{p+1})}\int_{S^{p+1}} B^{p+1}
             \sqrt{1+c^2 B^2(\partial_\phi H)^2}.
\]
\begin{lemma}\label{volume}
For each $a\in I$ the equation $V(c)=a$ has a unique
positive solution. All solutions lie in a compact subinterval
of $(0,\infty)$ independent of $\eps,\beta,j$, with uniformly
bounded first and second $\beta$ derivatives.
\end{lemma}
\begin{proof}
We have $V(0)=1$, uniformly bounded small-$c$ derivatives,
and, using $H\ge\sin\phi$ and $|\partial_\phi H|\le1$,
\[
 V(c)\le C(1+c)\int_0^1 t(1+c^2t^2)^{-(p+1)/2}\,dt
         =O(1/c)\quad(c\to\infty).
\]
For the first variation use the unit normal
$(-cDH,1)/\sqrt{1+c^2|DH|^2}$, where $D$ acts on the
homogeneous extension. The normal speed is
$BH/\sqrt{1+c^2|DH|^2}$. With the convention of taking the
normal component of the second derivative, the second form
on a base tangent vector $\zeta$ is
$cB D^2H[\zeta,\zeta]/\sqrt{1+c^2|DH|^2}$. The form is
nonnegative by convexity. On $\pi/6\le\phi\le\pi/3$ the speed
and trace have uniform positive lower bounds on each compact
positive $c$-interval. For the trace use the circle direction,
where the Euclidean Hessian of $H_s$ on a unit vector is
$1/H_s\ge1$. The link metric is uniformly equivalent there to
the round one. Thus $-V'(c)$, the normalized integral of speed
times trace, has a positive lower bound on that interval.
The first two partial derivatives of the displayed volume integral
in $(c,\beta)$ are uniformly bounded there. Implicit
differentiation finishes the proof.
\end{proof}

\subsection{The transverse correction}\label{sub:the-transverse-correction}
Write $g$ for the metric induced by a graph
$h=cF$, $F=(\varrho^2+\eps^2\beta(z)^2)^{1/2}$.
Here $\beta$ is the spatial profile of \cite[(5.11)]{HHL},
unrelated to the path parameter above. It satisfies
$|D\beta|+|\beta D^2\beta|\le C$ off its zeros and has
smooth square. These bounds are invariant under simultaneous
rescaling of the lengths and profile. Put
$\mathcal D_g P_0=p\Hess_g P_0+(\Delta_g P_0)g$.

\begin{lemma}\label{trans}
If $c$ stays in the interval of Lemma~\ref{volume}, then
$\mathcal D_g\varrho^2\ge c_0 g$ for some $c_0>0$ and all
sufficiently small $\eps$, uniformly wherever the graph
is regular. The same holds on the height cutoff of
\cite[pages 38--39]{HHL}.
\end{lemma}
\begin{proof}
The graph connection gives
\[
 \Hess_g\varrho^2=2|dw|^2-
          \frac{2\varrho h_{\varrho}}{1+|Dh|^2}D^2h .
\]
Here $|D^2_{zz}h|\le C\eps^2/F$,
$|D^2_{zw}h|\le C\eps/F$, and
$0\le D^2_{ww}h\le(c/F)\mathrm{Id}$. The prefactor is
bounded by $2cF$. Keeping the transverse contribution gives
\begin{align*}
 \Hess_g\varrho^2
 &\ge 2\left(1-\frac{c^2\varrho^2}
                  {F^2(1+|Dh|^2)}\right)|dw|^2-C\eps g\\
 &\ge \frac{2}{1+c^2}|dw|^2-C\eps g .
\end{align*}
Since $\tr_g |dw|^2\ge1$, taking the trace and using the same lower bound for the Hessian proves the claim.
On the cutoff annulus in cell units the height differs from
$c\varrho$ by $O(\eps^2)$ in $C^2$. The Hessian bound is
scale invariant.
\end{proof}

\subsection{The grid used below}\label{sub:the-grid-used-below}
We spell out the dependence on the small parameters, referring
to the indicated parts of \cite{HHL} for the unchanged estimates.
Write $\asymp$ for bounds in both directions by fixed positive
multiples. All lengths in the next proposition are in units of
one block.

\begin{proposition}[Grid construction of Hu, Huang and Liu with extended densities]\label{grid}
Let $I\subset(0,1)$ be a compact interval. Write
\begin{align*}
 l&=(32\sqrt3\,m)^{-1},&
 0<\eps&\le\widehat\eps,&
 \tau&=\eps(1+\log(1/l))\le\widehat\eps,\\
 T&=C_T\big(J^2+J(1+|\log b|)/b\big),&
 \widehat T&=C_T(1+\log(1/\widehat\eps))^2/b .
\end{align*}
Here $m$ is a large integer, $J=1+\log(1/\eps)$ and
$\eps^2<b<1$. Write $V_s(c)$ for the normalized
link volume of the graph of $cH_s$. Given $\widehat\rho^4\in I$,
determine $c$ and $\rho$ by
\[
 V_{\widehat\eps}(c)=\widehat\rho^4,\qquad
 V_\eps(c)=\rho^4 .
\]
Then $|\rho-\widehat\rho|\le C_I\widehat\eps$.
For $C_T$ sufficiently large and $b,\widehat\eps$ sufficiently
small and positive the following smooth five-dimensional block
exists with $\Ric\ge0$. The constants are independent of $m$
and of $\eps/\widehat\eps$.
\begin{enumerate}
\item Its $m^3$ sites form a cubic grid of spacing $l$ in
$|z|<1/32$. Before adding the outer reverse neck its diameter
is bounded. The reverse neck runs from a graph cone of slope
$1-\gamma$, $\gamma=C_3\widehat\eps$, to a round collar of sphere
radius $F^{\rm end}\asymp e^{\widehat T}$ and sphere slope
$\widehat\rho(1-\gamma-2b)$.
\item At each site the inner round collar has sphere slope
$\rho(1+2b)$ and may be extended towards its virtual vertex.
A forward neck runs from virtual radius $le^{-2T}$ to the
exact graph near the site. Beyond the outer end
choose a section of the unchanged graph cone at its true
radius $U=C_f le^{-T}$, with fixed $C_f>2$. We retain the
original cone through radius $2U$. All end germs are
exact cones in translated arc length. The forward neck
may start with a round interval of logarithmic length $T/4$.
With inner round caps the block is a disk with its outer boundary
identified in round coordinates.
\item On both necks the metrics are $dr^2+A^2h$, with $A/r$
bounded above and away from zero, $|A'-1|\le C(b+\gamma)$
and $\|h^{-1}\partial_{\log r}h\|\le Cb$. The links have
normalized volume $\rho^4$ on the forward neck and
$\widehat\rho^4$ on the reverse neck. They are uniformly
bi-Lipschitz to the
round sphere after changing angular coordinates.
\end{enumerate}
\end{proposition}

\begin{proof}
First, uniformly for $c$ in the compact range given by
Lemma~\ref{volume},
\[
 V_s(c)=(1+c^2)^{-1/2}+O_I(s).
\]
Indeed the graph for $s=0$ is the product of $\R^3$ and a flat
cone of angle $2\pi(1+c^2)^{-1/2}$, so slicing its unit ball
gives the leading term. In the integral for $V$, the part
$\sin\phi\le\sqrt{s}$ has measure $O(s)$ and bounded integrand.
On the complement $H_s^2-\sin^2\phi=O(s^2)$ and
\[
 (\partial_\phi H_s)^2=
 \frac{(1-s^2)^2\sin^2\phi\cos^2\phi}{H_s^2}
 =\cos^2\phi+O(s).
\]
This proves the radius estimate. Use a fixed slightly larger
compact subinterval of $(0,1)$ for both volumes in what follows.
Each neck uses just its own volume, constant along its path.
The two graph endpoints have the same coefficient $c$.

The proof has two parts. Steps 1 and 2 control the two
changes of link, with separate estimates for their logarithmic
lengths. Steps 3--6 join the graph pieces. In this second
part we first fix the interpolation parameter $e$, then make
it depend on the axial variable $z$. Differentiation at fixed
normal distance is needed to control the resulting mixed
Ricci terms.

\par\medskip\noindent\textit{Step 1. Curvature and volume transport on the links.}
We verify the estimates of \cite[(5.2)--(5.7)]{HHL} with the
dependence on $I$ made explicit. The coefficient now varies
along each path as in Lemma~\ref{volume}. Temporarily put
$K=cH$, $B=(1+K^2)^{-1/2}$, $D=B^2K_\phi^2$ and
$R=\eps+\sin\phi$. The link metric and its volume density are
\[
 G\,d\phi^2+Z^2g_{S^2}+F^2d\vartheta^2,\qquad
 w=\sqrt G\, Z^2 F,\qquad
 G=B^2(1+D),\quad Z=B\cos\phi,\quad F=B\sin\phi.
\]
Both $B$ and $G$ are bounded above and away from zero. This
gives the asserted bi-Lipschitz comparison before pullback.
With $D_0=\sqrt{1+D}$, the spherical principal curvatures
are the weighted averages of $s^2/H_s^3,1/H_s,s^2/H_s$
multiplied respectively by $c/D_0^3,c/D_0,c/D_0$.
Indeed the Hessians of the homogeneous norms annihilate the
radial direction, and the graph normal has normalization
factor $D_0/B$. With the same weights as in $H$, use
\[
 \int_\eps^1 \frac{s^2}{H_s^3}\frac{ds}{s}
   =\frac{1-\eps^2}{H_\eps(1+H_\eps)},\qquad H_\eps\asymp R.
\]
On the round segment the weight of $H_1$ is at least $1/3$.
On the graph segment the weight of $H_\eps$ is at least $1/3$.
Consequently the lower bounds in \cite[(5.4)--(5.5)]{HHL}
hold with constants depending only on $I$. In particular, on
the graph segment,
\[
 \kappa_z\ge c_I(\eps^2+\beta),\qquad
 \kappa_\vartheta\ge c_I/R,\qquad
 \kappa_\phi\ge c_I(\eps^2/R^3+\beta/(JR)+\beta).
\]

For the transport, use the meridian field
$X=-w^{-1}\int_0^\phi\partial_\beta w(t)\,dt$.
The opposite cap formula follows from constancy of the total
volume. At either pole the field coefficient is the polar
distance times a smooth even function. Indeed $w$ vanishes to
order one at the circle collapse and to order two at the
two-sphere collapse, with a positive even factor in each case.
Its flow pulls the volume forms back to a fixed form by
$\partial_\beta w+\partial_\phi(wX)=0$. Start the round
segment at the identity and take its terminal diffeomorphism
as initial data at $\beta=1$ on the graph segment, which is
traversed towards $\beta=0$. The two pullbacks then agree at
the common link.
Write $h$ for the transported link and $V=h^{-1}\partial_\beta h/2$.
We claim
\begin{equation}\label{eq:transport}
 \tr V=0,\qquad |V|+|\partial_\beta V|\le C_I,\qquad
 |\Div_h V|\le C_I(1+\alpha/R),
\end{equation}
where $\alpha=\beta$ for $j=1$ and $\alpha=1$ for $j=\eps$.
The right side is evaluated at the image latitude under the flow.

Here is a proof using the trace constraint. Near $\phi=0$,
$H_s^2=s^2+(1-s^2)\sin^2\phi$ gives
$|\partial_\phi H_s|\le C\phi/R$ and
$|\partial_\phi^2 H_s|\le C/R$ for $\eps\le s\le1$.
Since $H_1$ is constant on the sphere, Lemma~\ref{volume}
and averaging give
\[
 |K_\phi|\le C_I\alpha\phi/R,\quad
 |K_{\phi\phi}|\le C_I\alpha/R,\quad
 |K_{\beta\phi}|\le C_I\phi/R,\quad
 |K_{\beta\phi\phi}|\le C_I/R .
\]
Also $K,K_\phi$ have two bounded parameter derivatives.
Writing $w=\phi e^S$ gives
\[
 S=4\log B+\tfrac12\log(1+D)+2\log\cos\phi+\log(\sin\phi/\phi).
\]
Thus $S,S_\beta,S_{\beta\beta}$ are bounded and
$|S_\phi|+|S_{\beta\phi}|\le C_I(1+\alpha/R)$.
Writing $X=-\phi B_0$, we obtain
\[
 B_0=\int_0^1 t e^{S(t\phi)-S(\phi)}S_\beta(t\phi)\,dt,\qquad
 |B_0|+|\partial_\beta B_0|\le C_I,\quad
 |\partial_\phi B_0|\le C_I(1+\alpha/R),
\]
using $t/(\eps+t\phi)\le1/(\eps+\phi)$.

In instantaneous coordinates the material derivative is
$\mathcal T=\partial_\beta+X\partial_\phi$.
The angular eigenvalues are $v_z=\mathcal T\log B-X\tan\phi$
and $v_\vartheta=\mathcal T\log B+X\cot\phi$.
Their material derivatives are bounded and their spatial
derivatives are $O_I(1+\alpha/R)$, since $\phi\cot\phi$
is smooth at zero and $|X|\le C_I\phi$.
The same estimates hold for $v_\phi=-2v_z-v_\vartheta$.
These eigenvalues suffice for the parameter derivative of the
endomorphism, since the meridian flow preserves the three
coordinate distributions. To estimate the polar term use also
$v_\phi=\mathcal T\log\sqrt G+\partial_\phi X$. Hence
\[
 v_\phi-v_\vartheta
  =\tfrac12\mathcal T\log(1+D)-\phi\partial_\phi B_0
      -B_0(1-\phi\cot\phi).
\]
The previous bounds give $|D_\beta|\le C_I\alpha\phi/R$ and
$|D_\phi|\le C_I\alpha^2/R$. In particular
$|v_\phi-v_\vartheta|/\phi\le C_I(1+\alpha/R)$.
Near $y=\pi/2-\phi=0$ all $H_s$ are uniformly positive.
The opposite cap integral with $w=y^2e^{S_+}$ gives $X=yB_+$,
where the even smooth functions $S_+,B_+$ have uniformly bounded
derivatives through the orders used here. Since $D=O_I(y^2)$
also after a parameter derivative and
$\partial_\phi X+X\tan\phi=O_I(y^2)$, we get
$v_\phi-v_z=O_I(y^2)$. Away from both ends all the estimates
follow by differentiation on a fixed compact interval.
The only possible divergence component in the unit frame is
\[
 G^{-1/2}\left(\partial_\phi v_\phi
    +2\frac{Z_\phi}{Z}(v_\phi-v_z)
    +\frac{F_\phi}{F}(v_\phi-v_\vartheta)\right).
\]
This proves \eqref{eq:transport}. On the reverse path use
$(\widehat\eps,\widehat\rho)$ and the same flow in reverse order,
precomposed with the inverse of its terminal map. This fixed
coordinate change leaves the tensor estimates unchanged.

\par\medskip\noindent\textit{Step 2. The two necks.}
Use $t=\log r$, a dot for $d/dt$, a prime for $d/dr$,
$u=r/A$ and $\nu=-\dot A'$. In \eqref{mix}--\eqref{tan}
we now have $U=\dot\beta V$. In particular
$\dot U=\ddot\beta V+\dot\beta^2\partial_\beta V$.
For a principal direction $a$ set $M_a=\Ric_h(e_a,e_a)-3$.
By the Gauss equation $M_a=\kappa_a\sum_{j\ne a}\kappa_j$.
The meridional entry $M_\phi$ dominates
$\Pi=\kappa_\phi\kappa_\vartheta$. On the round segment all
$M_a$ are bounded below by $c_I>0$ and
$\Pi\ge c_I(1+\beta/R)(1+\beta/(JR))$ by
\cite[(5.4)]{HHL}. Hence $|\Div_h V|^2/\Pi\le C_I J$.

Let $\zeta$ increase smoothly from zero to one on $[0,1]$ and
be constant near the endpoints. Take a smooth probability
density $\kappa$ supported in $(0,1)$, positive on the support
of $\zeta'$. On the round part of the forward neck use
$L=C_1J/b$, $\beta=\zeta(x)$ and $\nu=b\kappa(x)/L$,
where $x$ is elapsed time divided by $L$. This takes $A'$
from $1+2b$ to $1+b$. By \eqref{eq:transport} the tangential
block dominates half the diagonal matrix with entries $u^2M_a$
for small $b$. The radial trace and Schur complement losses
are together at most $C_I J\dot\beta^2\le C_I\nu/C_1$.
They are absorbed by $4u\nu$ for large $C_1$.
On the forward graph part we shorten the
travel time when $J$ is large compared with $1/b$. This matters
in Proposition~\ref{zerotest} and Theorem~\ref{zero}.

On the remaining segment, from the averaged link to the graph,
write $A'=1+f(\beta)$ and $\nu=-\dot A'$. Choose a fixed
small $\theta>0$, then $b<\theta/2$. Put
\[
 f(\beta)=
 \begin{cases}
  \theta\beta,&0\le\beta\le b,\\
  \theta b+\dfrac{(1-\theta)b}{1-b}(\beta-b),&b\le\beta\le1 .
 \end{cases}
\]
Thus $0\le f\le\min(b,\theta\beta)$. With the same cutoff
$\zeta$ and fractional time $x$, take the following three intervals.
\[
\begin{array}{c|c|c}
 \text{length in }t&\beta&\nu\\ \hline
 C_1J|\log b|/b& b^{\zeta(x)}&
       (1-\theta)b|\dot\beta|/(1-b)\\
 C_1J^2& b(\eps^2/b)^{\zeta(x)}&\theta|\dot\beta|\\
 C_1&\eps^2(1-\zeta(x))&\theta|\dot\beta|
\end{array}
\]
All joins are smooth, including at the corner of $f$,
because $\beta$ is constant on both sides near each join.
On the first two intervals the bounds on $|\dot\beta|$ are
$Cb\beta/(C_1J)$ and $C\beta/(C_1J)$, respectively.
The bounds on $|\ddot\beta|$ are
$Cb^2\beta/(C_1^2J^2)$ and $C\beta/(C_1^2J^2)$ by
$|\log b|\ge1$ and $|\log(\eps^2/b)|\le2J$. On the last interval
the respective bounds are $C\eps^2/C_1,C\eps^2/C_1^2$.
In particular $|\dot\beta|\le Cb$.

On this segment $M_a\ge c_I(\eps^2+\beta)$ and
$1\le A/r\le1+2b$. By \eqref{eq:transport} and
\eqref{tan} each diagonal tangential entry of
$r^2\Ric$ is at least
\[
 u^2M_a-C\big(f+|\dot\beta|+|\ddot\beta|+\dot\beta^2\big)
 \ge \tfrac12 u^2 M_a .
\]
Indeed first choose $\theta$ small, then $C_1$ large. The
only mixed entry is meridional. Its square divided by the
meridional entry, together with the radial trace cost, is
bounded as on page 36 of \cite{HHL} by
\[
 C\min\{J/\beta,\eps^{-2}\}\dot\beta^2 ,
\]
with the minimum interpreted as $\eps^{-2}$ at zero.
Indeed, square the divergence bound $C_I/(\eps+\sin\phi)$
in \eqref{eq:transport} and divide by a constant times $\Pi$.
By the graph curvature bounds above,
writing $z_*=\eps+\sin\phi$, we have
$z_*^2\Pi\ge c(\eps^2/z_*^2+\beta/J+\beta z_*)$.
The trace term is $O(\dot\beta^2)$.
On the first two intervals use $J/\beta$ and on the last
use $\eps^{-2}$. This gives at most $Cb|\dot\beta|/C_1$
on the first and $C|\dot\beta|/C_1$ on the other two.
Increasing $C_1$ absorbs these costs in $4u\nu$, including
at zero velocity, where they vanish. Thus the full Ricci
tensor is nonnegative. By \eqref{eq:transport} the link speed is $O_I(b)$.
Take $C_T$ sufficiently large after $C_1$ so that the moving
intervals use at most half of $T$. Split the remaining time
equally between the affine collars. In particular the initial
round collar has logarithmic length at least $T/4$.
The forward initial
sphere slope is less than one after decreasing $b$.
On the forward neck, $A=(1+2b)r$ initially and $1\le A'\le1+2b$.
Thus at $r=le^{-T}$ its true end radius on the slope-one
graph cone is $A(r)\le(1+2b)le^{-T}<U$. Identify there
by a translation of arc length.

For completeness, let $\widehat J=1+\log(1/\widehat\eps)$.
On the reverse graph part take $A'=1-\gamma-b\beta$ as in
\cite[Lemma 5.1]{HHL}. Increase $\beta$ first from $0$ to
$\widehat\eps^2$ in time $C_1/b$, then to $1$ in time
$C_1\widehat J^2/b$, using $\widehat\eps^2\zeta(x)$ and
$\exp(-2(\widehat J-1)(1-\zeta(x)))$, respectively.
On both intervals
\[
 |\dot\beta|+|\ddot\beta|\le Cb(\widehat\eps^2+\beta),\qquad
 \min\{\widehat J/\beta,\widehat\eps^{-2}\}|\dot\beta|
       \le Cb/C_1 .
\]
Use the second entry of the minimum on the first interval and
the first entry on the second. Now $A'\le1$ and
$\nu=b|\dot\beta|$, so the preceding estimates again give a
nonnegative Schur complement. For the reversed round part take
\[
 \widehat L=C_1\widehat J/b,\qquad
 \beta=\zeta(1-x),\qquad \nu=b\kappa(1-x)/\widehat L,
\]
where $x$ is elapsed time on this part divided by $\widehat L$.
The same round estimate with $\widehat J$ gives the last drop
from $1-\gamma-b$ to $1-\gamma-2b$. The total moving time is
$C_1(1+\widehat J^2+\widehat J)/b\le\widehat T/2$
after increasing $C_T$. Thus neither a comparison of $b$ with
$\widehat\eps^2$ nor a bound on $J/\widehat J$ is required.
Split the unused time equally between the affine collars.

\par\medskip\noindent\textit{Step 3. The cells and the empty strip.}
For the spatial part take the profiles in \cite[pages 37--39]{HHL}.
In cell units $\beta$ equals distance to the site up to
$1/4$ and is one beyond $1/3$. On the interpolation annulus
the negative part of the shape operator is
$O(\eps^2/(\varrho+\eps))$ and the circular entry is bounded
below by $c_1/(\varrho+\eps)$, with $c_1>0$ by compactness
of the coefficient interval. This is \cite[(5.12)]{HHL}. Choose the
height potential $K\eps\Phi(h)$ with $\Phi(t)=\eps\Phi_1(t/\eps)$,
where $\Phi_1$ is smooth, convex and nondecreasing, zero
below a small positive threshold and of derivative one above
twice that threshold. Take the threshold small enough that
$\Phi'(h)=1$ on the interpolation annuli and wherever
$\beta=1$ in cell units.
In \cite[(5.13)--(5.14)]{HHL} the ratios of the three losses to the positive
Laplacian term there are $O(1/K),O(\eps^2),O(K\eps)$.
Where $0<\Phi'<1$ the height is convex and the gain
$c_I K\eps\Phi'/(\varrho+\eps)$ dominates the gradient
loss $O((K\eps\Phi')^2)$ uniformly as $\Phi'\downarrow0$.

Return to block units. Denote the scalar normal coordinate
$w$ of \cite[pages 39--43]{HHL} by $s$ and put $a_g=(1+c^2)^{-1/2}$.
In the empty strip, for fixed $e\in[0,1]$, take a smooth
cutoff $\chi_c$ increasing from zero to one on $[1,2]$ and set
\begin{align*}
 h_0&=c\sqrt{\varrho^2+\eps^2 l^2},&
 h_e&=h_0+e\chi_c(\varrho/l)(c\varrho-h_0),\\
 V_e&=eK\eps\Phi(h_e/l),&
 w_e(\varrho)&=\int_0^\varrho
    \exp(-V_e)\sqrt{1+(\partial_\varrho h_e)^2}\,d\varrho .
\end{align*}
The cell estimates above are used for $0\le t=\varrho/l\le3$.
Over each cell, as in \cite[pages 38--39]{HHL}, replace the height
$h$ in cell units by $h+\chi_c(t)(ct-h)$ and evaluate the
potential at this height. On $1\le t\le2$ the change is
$O_I(\eps^2)$ in $C^2$ and is absorbed by the gain of order
$K\eps$. On $2\le t\le3$ the height and potential are independent
of $z$. Use the same radial coordinate $s=w_1(\varrho)$ from
the empty strip over every cell on this overlap. In particular
the origins of the collar coordinates agree exactly.

In the empty strip, in the relation $s=w_e(\varrho)$ the subscript of the map
$w_e$ denotes the parameter. The unmodified inverse radius
is $D_0(s)=w_{e=0}^{-1}(s)$. Up to $\varrho=3l$ the metric is
\[
 ds^2+A^2|dz|^2+D^2d\theta^2,\qquad
 A=\exp(-V_e),\quad D=\varrho A.
\]
In cell units the height perturbation on $1\le\varrho/l\le2$
is $O(e\eps^2)$ in $C^2$, absorbed by the gain of order
$eK\eps$ for $e>0$. At $e=0$ the graph is convex.
Use primes on $A,D$ for $s$ derivatives. We give the collar
equations of \cite[pages 39--40]{HHL} because the uniform
lower bound on $a_g$ enters here. Continue the incoming formulas
slightly past $s=w_e(3l)$ and denote their second derivatives
by $a_{\rm in},d_{\rm in}$. On this continuation $V_e$ is affine
in $h_e$ with nonnegative slope $\lambda_e$, and
$\partial^2_{\varrho}h_e=(1-e)\partial^2_{\varrho}h_0\ge0$.
Writing $M=(1+(\partial_\varrho h_e)^2)^{1/2}$, the incoming
derivatives are
\[
 A'=-\lambda_e\partial_\varrho h_e/M,\qquad
 D'=(1-\lambda_e\varrho\partial_\varrho h_e)/M .
\]
Both are nonincreasing since $\lambda_e\varrho=O_I(\eps)$
and $\partial_\varrho h_e$ is bounded and nondecreasing.
In particular $a_{\rm in},d_{\rm in}\le0$.

Choose a smooth cutoff $\xi$ increasing from zero to one on
a short interval of fixed length in $y=(s-w_e(3l))/l$, constant
near its ends. With incoming values and first derivatives solve
\begin{equation}\label{eq:shortcollar}
\begin{aligned}
 A''&=(1-\xi)a_{\rm in}
       +\xi\big(-(p-1)(A')^2/A-A'D'/D\big),\\
 D''&=(1-\xi)d_{\rm in}
       +\xi\big(pA'D'/A+(1-e)D_0''\big).
\end{aligned}
\end{equation}
For $(A,D/l)$ the reference solution at $\eps=0$ is
$(1,3+a_g y)$. The initial data differ by $O_I(\eps)$,
and the scaled forcing terms $l^2 a_{\rm in},l d_{\rm in},lD_0''$
are $O_I(\eps)$ there. Continuous dependence on this fixed interval
gives $D/l\asymp_I1$, $lA'=O_I(\eps)$ and $D'=a_g+O_I(\eps)$.
The first equation preserves $A'\le0$ by the scalar barrier at
zero. Thus $D'>(p-1)|A'|D/A$. The Ricci entries are affine in
the two second derivatives. For the incoming prescription they
are nonnegative by these signs and the last inequality, using
\cite[(5.16)]{HHL}. For the second prescription the radial,
horizontal and circle entries are respectively
\[
 p(p-1)(A'/A)^2-(1-e)D_0''/D,\qquad
 0,\qquad -2pA'D'/(AD)-(1-e)D_0''/D .
\]
They are nonnegative since $D_0''\le0$. At $e=0$ uniqueness
recovers $A=1$ and $D=D_0$ exactly.
Extend the tail to a fixed $W_*>3+2\sup_I a_g^{-1}$ to
include the upper overlap $\varrho\le1$. There \cite[(5.17)]{HHL} gives
\[
 (A^p)'=-pk_e/D,\qquad (D'/A^p)'=(1-e)D_0''/A^p ,
\]
where $k_e=-A^{p-1}A'D$ is constant in $s$ and $O_I(\eps)$.
Since $|D_0''|\le C_I\eps^2l^2/s^3$ there, $D'/A^p$ changes
by $O_I(\eps^2)$ under the bounds $A\asymp1$, $D\asymp s$.
The first integral costs at most
$C_I\eps(1+\log(W_*/l))\le C'_I\tau$. Thus
\[
 |A-1|+|D'-a_g|+|D/s-a_g|\le C_I\tau,
\]
improving both bounds for small $\tau$ since $\inf_I a_g>0$.

\par\medskip\noindent\textit{Step 4. Derivatives at fixed normal distance.}
We detail the parameter estimates at fixed $s$.
Put $a_1=A'/A$, $a_2=D'/D$ and $B_D=\log(D/s)$.
Choose a constant $C_*$ independent of $l$ so that
$s_b=C_*l$ lies beyond all the short collars. For $j=1,2$,
\[
 |\partial_e^j a_1|+|\partial_e^j a_2|+s^{-1}|\partial_e^j B_D|
 \le C_I
 \begin{cases}
 s/l^2 & 0<s\le\eps l,\\
 \eps/l &\eps l\le s\le s_b,\\
 \tau/s &s_b\le s\le W_* .
 \end{cases}
\]
Indeed, scaling by $\eps l$ near the axis leaves $e$ only in
the factor $e\eps^2$ in the exponent. The inverse radial map
extends smoothly and oddly with uniform bounds. Evenness of
$A,D',D/s$ and $D'(0)=1$ for all $e$ give
\[
 |\partial_e^j D'|+|\partial_e^j(D/s)|+s|\partial_e^j A'|
 \le C_I s^2/l^2,\qquad |\partial_e^j A|\le C_I\eps^2 .
\]
Before the collar write $t=\varrho/l$,
$W(t,e)=w_e(lt)/l$ and $J_c=W_t$. Differentiate $W(t,e)=s/l$
with $s$ fixed, using partial derivatives of $W,J_c$ at fixed
$t$ for their parameter dependence. Then
\[
 t_e=-W_e/J_c,\qquad
 t_{ee}=-(W_{ee}+2(\partial_e J_c)t_e+(\partial_t J_c)t_e^2)/J_c .
\]
The speed formula gives $J_c\asymp1$, $|t\partial_t J_c|\le C_I$
and $|\partial_e^j J_c|\le C_I\eps(t+\eps)$, since the
height slope varies with $e$ only for $t\ge1$, by $O_I(\eps^2)$.
The integral below $t=\eps$ costs $O_I(\eps^3)$.
Hence $|\partial_e^j t|\le C_I\eps t^2$ for $t\ge c_I\eps$.
To check the second differentiation, set $E=t\partial_t$ and
$\mathcal Y=(A,EA/J_c,(A+EA)/J_c)$ before the collar, viewing
$A$ as a function of $(t,e)$. For $c_I\eps\le t\le3$,
\[
 |E^k\mathcal Y|\le C_I\quad(0\le k\le2),\qquad
 |E^k\partial_e^j\mathcal Y|\le C_I\eps t
 \quad(1\le j,\ j+k\le2).
\]
Indeed the height potential is affine in the height on the
empty strip before multiplication by $eK\eps$, and the uncut height slope
$ct/\sqrt{t^2+\eps^2}$ has bounded Euler derivatives.
The height cutoff changes the slope only for $t\ge1$, by
$O_I(\eps^2)$ with the same derivative bounds.
At fixed $s$, both derivatives of $\log t$ are $O_I(\eps t)$.
The two chain rules therefore preserve the $O_I(\eps t)$
bound for parameter derivatives of $\mathcal Y$.
Since $D'=\mathcal Y_3$, $sA'=(s/(lt))\mathcal Y_2$
and $D/s=(lt/s)\mathcal Y_1$, this gives
\[
 |\partial_e^j A|+s|\partial_e^j A'|
   +|\partial_e^j D'|+|\partial_e^j(D/s)|\le C_I\eps s/l
\]
on the middle range. Here the equations \eqref{eq:shortcollar} in
$(s-w_e(3l))/l$ for $(A,D/l)$ have smooth bounded coefficients
near the solution $(1,3+a_g(s-w_e(3l))/l)$ at $\eps=0$.
The first two derivatives of $w_e(3l)/l$ are $O_I(\eps)$.
Smooth dependence and the chain rule therefore preserve the
bounds through $s_b$, also giving $|\partial_e^j k_e|\le C_I\eps$.

On the common tail $[s_b,W_*]$ write
$U_0=A^p$, $V_0=D'/U_0$ and $H=D/s$. All three are bounded
above and away from zero. Let $X_j,Z_j,Y_j$ be the suprema on
$[s_b,W_*]\times[0,1]$ of the absolute values of the respective
$j$th $e$-derivatives, taken at fixed $s$.
Write $f_b=f(s_b)$ for initial data. We have
\begin{align*}
 U_0(s)&=(U_0)_b-pk_e\int_{s_b}^s\frac{du}{uH(u)},\\
 V_0(s)&=(V_0)_b+(1-e)\int_{s_b}^s\frac{D_0''(u)}{U_0(u)}\,du,\\
 H(s)&=\frac{s_b}{s}H_b+\frac1s\int_{s_b}^s U_0(u)V_0(u)\,du .
\end{align*}
Both derivatives of the initial data and of $k_e$ are
$O_I(\eps)$. The lower endpoint is independent of $e$,
$\eps\log(W_*/s_b)\le C_I\tau$ and
$\int_{s_b}^{W_*}|D_0''(u)|\,du\le C_I\eps^2$.
Differentiating once gives
\[
 X_1\le C_I\tau(1+Y_1),\quad
 Z_1\le C_I(\eps+\eps^2 X_1),\quad
 Y_1\le C_I(\eps+X_1+Z_1).
\]
Hence $X_1+Y_1=O_I(\tau)$ and $Z_1=O_I(\eps)$ by absorption.
At order two the product rule gives
\begin{align*}
 X_2&\le C_I\tau(1+Y_1+Y_1^2+Y_2),\\
 Z_2&\le C_I\big(\eps+\eps^2(X_1+X_1^2+X_2)\big),\\
 Y_2&\le C_I(\eps+X_2+Z_2+X_1Z_1).
\end{align*}
In particular $X_2\le C'_I\tau(1+X_2)$, so $X_2+Y_2=O_I(\tau)$
and $Z_2=O_I(\eps)$. Recovering $A=U_0^{1/p}$ costs
$O_I(X_2+X_1^2)=O_I(\tau)$ at order two. This argument needs
no bound of $\tau^2$ by a constant times $\eps$. Finally use
$s a_1=-k_e/(U_0H)$, $s a_2=U_0V_0/H$ and $B_D=\log H$
to obtain the claimed tail bounds.

Insert a smooth $e=e(z)$ equal to one for $|z|\le1/8$ and
zero for $|z|\ge1/4$ at fixed $s$. The additional intrinsic
Ricci terms of the slices are $O_I(\tau)$, whereas \cite[(5.19)]{HHL} gives
\[
 \Ric_{sj}=-(p-1)\partial_j a_1-\partial_j a_2
             +(a_1-a_2)\partial_j B_D=O_I(\tau/(s+l)).
\]
On the whole chart $s a_2\ge c_I>0$ and $s|a_1|\le C_I\tau$.
For $s\le s_b$ these follow from the incoming and short collar
bounds, and beyond $s_b$ from the two identities above. Put
$F_l=\sqrt{s^2+l^2}-l$. Since $F_l'=s/\sqrt{s^2+l^2}$,
the eigenvalues of its Hessian are
\[
 F_l''\ge0,\qquad F_l'a_1=O_I(\tau/(s+l))\quad
 \text{with multiplicity }p,\qquad F_l'a_2\ge c_I/(s+l).
\]
The trace therefore gives
$\mathcal D_g F_l\ge c'_I g/(s+l)$ for small $\tau$.
Use the potential $K'\tau\zeta(z)F_l$ of
\cite[pages 41--42]{HHL}, with $\zeta=1$ on the support of $de$
and supported in $1/12<|z|<1/3$. For fixed large $K'$ this
gain absorbs the mixed term wherever $de\ne0$. Elsewhere the
cutoff costs $O_I(\tau)$ since $F_l\le s$, $|F_l'|\le1$ and
$|\Hess_g\zeta|\le C_I(1+|a_1|)$ where $\zeta$ varies.
The quadratic conformal loss is $O_I(\tau^2)$, leaving a lower
bound $-C_I\tau g$.

\par\medskip\noindent\textit{Step 5. Change of graph parameter.}
We now change the parameter on the outer transition
of \cite[page 42]{HHL}. On the unmodified part of the empty strip
the graph height is $c\sqrt{\varrho^2+\eps^2l^2}$.
Let $\chi$ be zero up to $1/2$ and one from $3/4$ onwards,
smooth and nondecreasing. Use
\[
 \beta_o=(1-\chi(|z|))\,l\eps/\widehat\eps+\chi(|z|)|z|,
 \qquad h=c\sqrt{\varrho^2+\widehat\eps^2\beta_o^2}.
\]
The heights agree identically on the inner overlap. On the
transition $0<\beta_o\le1$ and the first three derivatives
are uniformly bounded. With $H_o=\varrho+\widehat\eps\beta_o$,
the Hessian of the height is the pullback of the nonnegative
Hessian of $c\sqrt{|w|^2+\widehat\eps^2 t^2}$ plus
$c^2\widehat\eps^2\beta_o D^2\beta_o/h$. The latter is
$O(\widehat\eps^2\beta_o/H_o)$. The full norm is $O(1/H_o)$
and the circular entry is bounded below by $c_2/H_o$.
By the graph connection and Gauss equation,
\[
 \Ric_g\ge -\frac{C\widehat\eps^2\beta_o}{H_o^2}g,\qquad
 \Hess_g h\ge -\frac{C\widehat\eps^2\beta_o}{H_o}g,\qquad
 \Delta_g h\ge c_3/H_o .
\]
Use $K\widehat\eps\zeta_0(z)h$ with $\zeta_0=1$ throughout
the transition and supported in $3/8<|z|<7/8$.
Here $\widehat\eps\beta_o/H_o\le1$ gives the three loss
ratios $O(1/K),O(\widehat\eps^2),O(K\widehat\eps)$ where
$\zeta_0=1$. Derivatives of $\zeta_0$ occur on convex parts
and cost $O(\widehat\eps)$ since $|dh|+h|\Hess_g z_j|\le C$.
No positive uniform lower bound for $\beta_o$ was used.

On $1/2\le\varrho\le1$, $|z|\le1$, both this height and the
target exterior height $cH_{\widehat\eps}$ differ from
$c\varrho$ by $O(\widehat\eps^2)$ through three derivatives.
Identify the normal chart there by $\varrho=D_0(s)$. It
has the $C^2$ estimate of \cite[page 42]{HHL} with error $O(\tau)$, using the extended
interval above. Here $s\asymp_I1$, so the mixed derivatives follow from
$A'=a_1A$, $D'=a_2D$ and the first parameter bounds.
For the pure radial derivatives use
$A''=-(p-1)(A')^2/A-A'D'/D$ and
$D''=pA'D'/A+(1-e)D_0''$.
The second parameter bounds control the remaining derivatives
after inserting $e=e(z)$.
Since $c$ is common, interpolating the metrics
in this strip costs $O(\widehat\eps)$ in Ricci curvature.
They already agree for $|z|\ge1$. Thus the combined error is
bounded below by $-C_I\widehat\eps\,g$.

\par\medskip\noindent\textit{Step 6. A common potential and the two end radii.}
Finally use Lemma~\ref{trans} in place of the small-coefficient
estimate following \cite[(5.20)]{HHL}. For a potential $V$ the
connection terms in the conformal change of $\mathcal D_g P$
are bounded by $C|dV|_g|dP|_g$, by \cite[page 42]{HHL}.
On each cell $|dV|_g=O_I(\eps/l)$ but
$|d\varrho^2|_g=O_I(l)$, so their product is $O_I(\eps)$,
uniformly in $m$. On the outer transition the corresponding
bounds are $O_I(\widehat\eps)$ and $O_I(1)$.
In the normal chart put $P_0=D_0(s)^2$ and $H_0=(1+c^2)D_0^2+\eps^2l^2$.
Direct inversion gives
\[
 P_0''=2a_g^2(1+c^2\eps^4l^4/H_0^2),\qquad 0\le P_0'\le2s.
\]
Before the macroscopic conformal correction, the mixed entries
of $\Hess_g P_0$ vanish even for variable $e$, since $g_{ss}=1$
and $g_{sj}=0$. The horizontal and circular entries are
$P_0'a_1=O_I(\tau)$ and $P_0'a_2\ge0$.
For $\widetilde g=e^{-2V}g$ with $V=K'\tau\zeta(z)F_l(s)$,
the conformal change of connection gives
$(\Hess_{\widetilde g}P_0)_{sj}=P_0'\partial_j V=O_I(\tau)$.
Since $|dV|_g=O_I(\tau)$ and $|dP_0|_g=O_I(1)$, we also have
$\mathcal D_{\widetilde g}P_0-\mathcal D_g P_0=O_I(\tau)$.

On the $e=1$ side let $G_1=D_0\circ w_1$ and use
\[
 P_0=G_1(\varrho)^2+\zeta_1(z)\chi_1(\varrho/l)
              \big(\varrho^2-G_1(\varrho)^2\big).
\]
Here $\zeta_1$ decreases from one to zero for
$1/16\le|z|\le1/12$ and $\chi_1$ does so on $[2,5/2]$.
Over the cells this just means $P_0=\varrho^2$ up to $2l$.
Where $\zeta_1$ varies the strip is empty down to the axis.
For $\sigma_j=\partial_\varrho w_j$, $j=0,1$, the speed
formula gives on $0<\varrho\le3l$
\[
 |\sigma_1-\sigma_0|+\varrho|\sigma_1'-\sigma_0'|\le C_I\eps,
 \qquad \varrho|\sigma_0'|+\varrho^2|\sigma_0''|\le C_I .
\]
Indeed the exponential changes the speed by $O_I(\eps)$
and the height slopes differ by $O_I(\eps^2)$, also after
$\varrho\partial_\varrho$. Integrating and differentiating
$w_{e=0}(G_1)=w_1(\varrho)$ twice yields
\[
 |\partial_\varrho^j(G_1^2-\varrho^2)|
 \le C_I\eps\varrho^{2-j},\qquad 0\le j\le2 .
\]
Thus the angular Hessian, which divides the first derivative
by $\varrho$, costs $O_I(\eps)$. Derivatives of $\chi_1$
occur only for $\varrho\asymp l$ and cost the same.
In Cartesian coordinates on this empty overlap the graph
connection has size $O_I((\varrho+\eps l)^{-1})$.
The conformal change adds $O_I(\eps/l)$, also $O_I(1/\varrho)$
for $0<\varrho\le3l$. Multiplying by the gradient error
$O_I(\eps\varrho)$ bounds the connection term in the Hessian
by $O_I(\eps)$, including at the axis by continuity.

On the upper overlap $1/2\le\varrho\le1$ the identification
$\varrho=D_0(s)$ gives $P_0=\varrho^2$. For the reference metric
$|dz|^2+a_g^{-2}d\varrho^2+\varrho^2d\theta^2$ its Hessian has
eigenvalues $0,0,0,2a_g^2,2a_g^2$. The $C^2$ comparison above
therefore gives $\mathcal D_gP_0\ge(4a_g^2-C_I\widehat\eps)g$
throughout this interpolation.
Together these estimates give a uniform positive lower bound
for $\mathcal D_gP_0$ outside the replaced regions.

For the final potential use the true cone radius $u$ at each
site. Put $Q=0$ through $2U$ and $Q'=2u\eta(u/U)$ up to $4U$,
where $\eta$ increases smoothly from zero to one on $[2,4]$.
Here the metric is still a convex cone, $\Hess Q\ge0$ and
$|dQ|^2\le(2u^2/5)\Delta Q$ since $\Delta Q=10\eta+2(u/U)\eta'$.
Thus \cite[(5.14)]{HHL} preserves nonnegative Ricci for a sufficiently
small multiple of $Q$, even where $\Delta Q=0$.
At $4U$ the primitive agrees with $u^2-C_{\rm sub}$ for a
common $C_{\rm sub}=O(U^2)$. Interpolate to $P_0-C_{\rm sub}$
in $\log u$ up to $c_4\eps l$, with $c_4>0$ fixed small
so the graph is homogeneous and the cell potential vanishes.
The width is $T-\log(1/\eps)+O_I(1)$. On the exterior exact
cone reverse the interpolation on a fixed annulus ending at
$U_b$. Each cutoff costs the reciprocal of its logarithmic
width in $\mathcal D_g$, since the difference is $O(u^2)$
with gradient $O(u)$ and $|\Hess\log u|\le C/u^2$.

After fixing $I$, the cutoff profiles and $K,K'$, choose
a lower bound on the inner width and the outer annulus so
that $\mathcal D_g Q\ge\delta_I g$ from the ends of the inner
cutoffs at $4U$ to $U_b$. Write $|dQ|\le M_Q$ and
$\Ric_g\ge-C_{\rm err}\widehat\eps g$ there.
Choose $C_Q\delta_I>2C_{\rm err}$, then decrease $\widehat\eps$
so that $3C_Q^2\widehat\eps M_Q^2<C_Q\delta_I/2$.
For $\lambda=C_Q\widehat\eps$ this absorbs the quadratic
loss in $\Ric_{\exp(-2\lambda Q)g}$. Continue $V=\lambda Q$
past $U_b$ by $(uV')'=4\lambda u\chi_{\rm out}(u)$, with
a fixed cutoff decreasing from one to zero on $[U_b,2U_b]$.
In arc length the derivative of $u\exp(-V)$ is $1-uV'$,
decreasing to $1-\gamma$ with
\[
 \gamma=\lambda\left(2U_b^2+4\int_{U_b}^{2U_b}
                  u\chi_{\rm out}(u)\,du\right)=C_3\widehat\eps<1/2
\]
after a final decrease of $\widehat\eps$. The link has
sectional curvature at least one by convexity, so the radial
and tangential sectional curvatures remain nonnegative.
Neither $C_3$ nor the thresholds depend on $m$ or
$\eps/\widehat\eps$.

Smoothness, the disk coordinates and the bounded block diameter
now follow from the construction in \cite[pages 44--46]{HHL}. At the axis in
the empty strip, $A$ is smooth in $(z,s^2)$ and $D=s+s^3B(z,s^2)$
with $B$ smooth, by the parity of the speed and $D'(0)=1$.
Thus $(D^2-s^2)/s^4=2B+s^2B^2$ is smooth in these variables,
as required in Cartesian normal coordinates. The conformal
potentials there are smooth and even in $s$. The angular
reparametrizations extend over a disk by the latitude isotopy
of \cite[pages 44--46]{HHL}.

To specify the start of the reverse neck, take $u=3U_b$ on the
restored exterior cone. Set $A_0=u\exp(-V(u))$ and
$r_0=A_0/(1-\gamma)$, so that the initial affine germ is
$A=(1-\gamma)r$. Here $V(u)=O_I(\widehat\eps)$ independently of
the additive correction $C_{\rm sub}=O(U^2)$ in the potential.
In particular $r_0\asymp_I1$. On the whole reverse neck
$1-\gamma-2b\le A'\le1-\gamma$. Therefore
$F^{\rm end}=\widehat\rho A(r_0 e^{\widehat T})
\asymp_I e^{\widehat T}$. This is a uniform comparison. The
exact value may depend on the number of sites.

In summary, fix $I$ and the profiles first. The constants $\theta,C_1$
and the lower bound for $C_T$ can be chosen using
the link estimates alone. Fix $K,K'$ and the tail endpoint,
then the annuli for $Q$ and the coefficient $C_Q$. Increase the
lower bound on $C_T$ to accommodate the inner cutoff. Finally
decrease the upper bounds for $b,\widehat\eps$ and fix a lower
bound for $m$. All the comparisons above are then uniform for
$\eps(1+\log(1/l))\le\widehat\eps$ and $\eps^2<b$, including
sequences with $\eps/\widehat\eps\to0$.
\end{proof}

\section{Assembly and limiting geometry}\label{limit}

At each stage we place a smaller copy of a grid inside every
site of its parent. In decreasing order of radius, the metric
passes from the parent grid through a forward neck to a round
collar, traverses a loop of four-spheres and returns through
the reverse neck of the child to its grid. The loop changes
the topology of a limiting link without changing the topology
of any finite stage. We keep track of two costs. The logarithm
of the inverse spacing accounts for the branching. The two
necks and the loop contribute a further loss of scale, which
must tend to infinity for zero measure and be of lower order
for full dimension.

\subsection{Matching the round collars}\label{match}
Work first in dimension five and take
$I=[\rho_-^4,\rho_+^4]$ from \eqref{margin}. For $i\ge i_0$ use
the following variant of \cite[(5.21)]{HHL}. Choose integers
$m_i$ with $M_i=\log m_i\ge i^{16}$, with no upper bound, and set
\begin{align*}
 b_i&=i^{-2},&\widehat\eps_i&=i^{-128},&
 l_i&=(32\sqrt3\,m_i)^{-1},\\
 \eps_i&=\widehat\eps_i/(1+\log(1/l_i)),&
 \tau_i&=\widehat\eps_i,&
 \gamma_i&=C_3\widehat\eps_i .
\end{align*}
Use $T_i,\widehat T_i$ from Proposition~\ref{grid} and $W_i=i^3$.
Then
\begin{equation}\label{losses}
 \widehat T_i=O(i^2\log^2 i),\qquad
 T_i+|\log\eps_i|\le C i^2(\log i+\log(1+M_i))^2=o(M_i)
\end{equation}
uniformly, since the ratio of the middle expression to $M_i$
decreases for $M_i\ge i^{16}$ and large $i$.
For the constants of Lemma~\ref{loop} set
\[
 j(i)=\max\{j\le i:\max_{1\le k\le j}C_k\le i\}.
\]
The set is nonempty for large $i$, $j(i)\to\infty$, and
$W_i\ge C_{j(i)}/b_i$. This choice requires no bound on
the rate of degeneration of the paths.

Start with a fixed interior $\widehat\rho_{i_0}$ of
$[\rho_-,\rho_+]$. At each step compute $\rho_i$ from
$\widehat\rho_i,m_i$ by Proposition~\ref{grid} and put
\begin{equation}\label{recur}
 \sigma_i=\rho_i(1+2b_i),\qquad
 \widehat\rho_{i+1}(1-\gamma_{i+1}-2b_{i+1})=\sigma_i+b_i .
\end{equation}
The extra $b_i$ over \cite[(5.22)]{HHL} pays for the return path.
As long as $\widehat\rho_i$ stays in the interval, the two
successive changes, first to $\rho_i$ and then to
$\widehat\rho_{i+1}$, have total absolute value at most
$C(b_i+\widehat\eps_i)$. Take $i_0$ so large that their
sum is less than the initial distance to the boundary and
that all preceding estimates apply. Both sequences then stay
inside and converge to a common $\rho_\infty$. In particular
the common graph coefficients $c_i$ satisfy
$(1+c_i^2)^{-1/2}\to\rho_\infty^4$.
No choice of $m_{i+1}$ is required to determine
$\widehat\rho_{i+1}$ or $\widehat T_{i+1}$.

Start at block scale $S_{i_0}=1$. At scale $S_i$ put
\[
 d_i=l_i S_i,\qquad h_i=d_i e^{-2T_i},\qquad
 t_i=\eps_i h_i,\qquad U_i=C_f d_i e^{-T_i}.
\]
Here $d_i$ is the spacing, $h_i$ the virtual radius at the
start of the forward neck, $t_i$ the excision radius, and
$U_i$ the graph collar radius. At a terminal site close the
round collar inside virtual radius $\eps_i t_i$ by a smooth
concave cap of diameter $O(\eps_i t_i)$. Indeed, integrate a
smooth decreasing slope constant at one and then at $\sigma_i$
near the two ends of a unit interval. Rescale both variables to
give terminal sphere radius $\sigma_i\eps_i t_i$.
The outer round boundary of the initial block is closed once
and for all by a concave cap whose slope decreases to $-1$
and is constant near both ends. Choose the transition early
enough that the slope has negative integral on the unit interval,
then rescale the interval so that this integral cancels the
initial sphere radius. These caps have nonnegative
sectional curvature by the radial and tangential formulas
$-f''/f$ and $(1-(f')^2)/f^2$.

To continue past generation $i$ remove the region inside $t_i$
at every terminal site. In Lemma~\ref{loop} take
$(j,\sigma,b,W)=(j(i),\sigma_i,b_i,W_i)$.
Let $a_i$ denote $e^{-W_i}A(e^{W_i})$ when the starting
coordinate is one. Then $\sigma_i\le a_i\le\sigma_i+b_i$.
Use the actual starting coordinate $r_i^0$ and child scale
\begin{equation}\label{scales}
 r_i^0=\sigma_i t_i e^{-W_i}/a_i,\qquad
 S_{i+1}=\frac{(\sigma_i+b_i)r_i^0}{F_{i+1}^{\rm end}}
       \asymp t_i e^{-W_i-\widehat T_{i+1}} .
\end{equation}
Here $F_{i+1}^{\rm end}$ is the sphere radius of the child's
outer collar in its own units. At the outer end of the loop
the sphere radius is $\sigma_i t_i$ and the outward slope
is $\sigma_i$. At the inner end the radius is
$(\sigma_i+b_i)r_i^0$ and the slope is $\sigma_i+b_i$,
as required by \eqref{recur}. Thus both affine germs match
to every order after translating arc length. We use the
isometries to round coordinates from Proposition~\ref{grid}
and the identity on the round ends of the loop.
Each replacement is a disk, with the given boundary
identification extending over it. This proves that the
closed finite stages $X_i$ are smooth spheres with $\Ric\ge0$.

\subsection{Ambient distances and topology}\label{sub:ambient-distances-and-topology}
We give the distance argument since later we take limits at
scales far below $t_i$. In replacing $X_i$ by $X_{i+1}$ each
changed region on either side has intrinsic diameter $\le Ct_i$.
Indeed the loop has length and slice diameters $O(t_i)$,
and the child block including its reverse neck has diameter
$O(S_{i+1}e^{\widehat T_{i+1}})=O(r_i^0)$.

Collapse each changed closed disk separately to a point in
the length metric. The quotient is the same on both sides.
Distinct collapsed points have distance $\ge c d_i$.
For sites in one grid this follows from the unchanged disjoint
annuli of radii $c' d_i,2c'd_i$ about the sites in the graph
projection, where the metric dominates a fixed multiple of
the projected metric. For different grids one must also leave
the corresponding parent regions. These annuli persist as
in \cite[page 46]{HHL}. A chain of length arbitrarily close to
a quotient distance $D$ needs at most $C(1+D/d_i)$ visits
to collapsed points, since repeated visits to a point can be
deleted. Each visit, including at an endpoint, lifts at cost
$\le Ct_i$. Thus for distances $\mathfrak d_{i},\mathfrak d_{i+1}$ between paired
points one has
\[
 \mathfrak d_{i+1}\le (1+Ct_i/d_i)\mathfrak d_{i}+Ct_i
\]
and the converse estimate with the distances interchanged.
The ratios $t_i/d_i=\eps_i e^{-2T_i}$ are summable and
$t_{i+1}/t_i\to0$. Iteration as in \cite[(5.24)]{HHL}
gives a uniform diameter bound and, with
$B_i=\sum_{k\ge i} t_k/d_k$,
\begin{equation}\label{dist}
 |\mathfrak d_{N}-\mathfrak d_{i}|\le C(t_i+B_i\min(\mathfrak d_{i},\mathfrak d_{N})),\qquad N>i .
\end{equation}

Identify all stages topologically on a fixed sphere. In each
changed disk extend the boundary identification so that the
next generation of changed disks has diameters at most $2^{-i}$
in a fixed background distance. Indeed the finitely many new
disks lie in a compact interior ball in disk coordinates.
A radial homeomorphism fixing the boundary can send that ball
into an arbitrarily small neighborhood of the center.
These identifications respect the common quotient.
By \eqref{dist} the continuous distance functions converge
uniformly to a pseudometric. The nested disks define single
points indexed by addresses
\[
 \omega\in\prod_{i\ge i_0}\{1,\ldots,m_i\}^3 .
\]
Distinct addresses are separated by a preserved annulus at
their first difference. Every other point has an open
neighborhood in a fixed smooth piece, passing one more stage
if the point is on a seam. A smaller ball in this neighborhood
is protected against shortcuts by the positive cost of leaving
the larger ball. This separates the point from any other point.
The limiting distance is therefore a metric, and compactness
gives the original sphere topology. Call the result $X$ and the
compact set of addresses $F$. The address map is a homeomorphism
onto $F$ by nesting and separation. To pass \eqref{dist} to
$N=\infty$, let $z_N$ be the terminal centre selected by a
fixed address at stage $N$. At each step $z_N,z_{N+1}$ project
to the same point of the common quotient. They need not agree
in the background sphere. The nested discs have background
diameters tending to zero, so $z_N$ converges there to the
address $z$. Uniform convergence of the distances and continuity
of the limiting metric give
$\mathfrak d_N(z_N,w_N)\to d_X(z,w)$ for any two such choices,
also allowing a representative that is eventually fixed. Applying
the finite estimate to these paired representatives gives
\eqref{dist} with $N=\infty$. In particular one obtains a
pointed correspondence by taking the diagonal of the background
sphere and adjoining the pair $(z_i,z)$. The same estimate
controls its distortion. For closed balls we trim the excess
radii as in Section~\ref{sub:metric}.

Uniform convergence gives Gromov--Hausdorff convergence.
An unchanged open subset of the outer cap has positive volume.
The diameter bound and Bishop--Gromov comparison give a
uniform positive lower bound for every unit ball.
For the strictly positive version apply Lemma~\ref{lem:repair}
on each closed five-sphere with the constant family, $C=0$
and $K$ the entire sphere. The outer cap contains a ball of positive Ricci
curvature since $f''<0$ and $|f'|<1$ somewhere.
Taking length distortion at most $e^{1/i}$ preserves the limit
by the diameter bound and preserves noncollapse by comparison
with the old half-balls. All subsequent estimates use the
unperturbed metrics.

\subsection{Two sequences of scales}\label{sub:two-sequences-of-scales}
A useful consequence of \eqref{dist} is that at scale $r$
the error in comparing closed balls of radius $L_0 r$ in
$X_i$ and $X$, after division by $r$, is at most
$C_{L_0}(t_i/r+B_i)$ when the latter tends to zero.
Indeed the pairing first gives the estimate for distances
to the centers, hence also for all pairs in the enlarged
balls. Trim any overshoot along minimizing segments.
Here and below a closed ball carries the ambient distance.

Fix an address. At scale $h_i$ the comparison with $X_i$
costs $o(1)$ on each fixed rescaled ball. Between virtual
radii $\eps_i t_i$ and $h_i e^{T_i/4}$ the collar is exactly
round. The inner cap has diameter $o(h_i)$ and the outer
boundary cannot be reached by paths of length $O(h_i)$
from the center. Collapsing the cap and the corresponding
model tip separately in the two spaces therefore gives
the tangent $C(S^4(\rho_\infty))$, where $S^k(a)$ denotes a
round sphere of radius $a$.

Next use the loop between $X_i$ and $X_{i+1}$. At $v=1/2$
put $R_i=A/A'$, the true cone radius there. The portion
inside $v=2/5$ in $X_{i+1}$ has intrinsic diameter
$O(r_i^0 e^{2W_i/5})=o(R_i)$, by moving radially back to
the child block and using \eqref{scales}.
The outer end at $v=3/5$ is at distance much larger than
$R_i$ from this region. In units of $R_i$ apply the annulus
comparison of Section~\ref{sub:metric} with $\zeta=0$ on each
fixed ball. The inner true radius in these units tends to zero
and is comparable to $r_i^0e^{2W_i/5}/R_i$.
Since $t_{i+1}/R_i\to0$, \eqref{dist} transfers this comparison
to $X$. The link on the middle interval is the terminal
normalized metric scaled in length by $A'\to\rho_\infty$.
Proposition~\ref{path} and the cone distance formula give
the tangent
\begin{equation}\label{bad}
 Y_*=C(\rho_\infty Z_0),
\end{equation}
where a factor before a metric space multiplies distances.

The topological suspension description of $Z_0$ gives
\[
 H_3(Y_*,Y_*\setminus\{o\};\Z)
 \cong\widetilde H_2(Z_0;\Z)
 \cong H_1(P;\Z)\cong Q_8^{\rm ab}\cong(\Z/2\Z)^2.
\]
At every point of the round cone, homeomorphic to $\R^5$,
that group vanishes. This distinguishes the two unmarked
spaces. Furthermore $Y_*$ contains no line through its vertex,
since the link has diameter strictly less than $\pi$ and the
cone cosine law excludes antipodal points. All points outside $F$ have Euclidean tangents by
local smoothness, so $E(X)=F$.

\subsection{Size of the address set}\label{sub:size-of-the-address-set}
For addresses first differing at level $i$, with vector
difference $v$ between the two indices in that grid, we have
\begin{equation}\label{spacing}
 c d_i |v|\le d_X(x_\omega,x_{\omega'})\le C d_i |v|.
\end{equation}
Here we use the central chart of \cite[pages 43, 47]{HHL}.
In block units it contains $|z|<1/16$ and transverse
radius below $1/16$. The transverse coordinate is $\sqrt{P_0}$,
formed before the inner cutoff defining $Q$. It equals the
graph radius $\varrho$ below $2l_i$ and the unmodified normal
radius in the upper chart. On the overlap its radial derivative
is $1+O_I(\eps_i)$ by the squared-radius estimate.
The projection to the axial coordinates and this transverse
radius is uniformly Lipschitz in the chart, after cutting it
off to the site value inside disjoint annuli of size $c'd_i$
in physical units. The displacement there is $O(d_i)$,
so the cutoff derivative $O(1/d_i)$ is harmless. Extend the
map constantly on the interiors, including all later changes.
A path remaining in the chart has to move by $d_i|v|$
in the projection. A path leaving it costs at least $c S_i$
up to first exit, by the fixed margin of the grid from the
boundary. For the upper bound in $X_i$ go to a common height
above $3l_i$ in block units, move horizontally and return.
The cost is $O(d_i(1+|v|))$. Apply \eqref{dist} and $|v|\ge1$.

Put $L_i=\sum_{k=i_0}^i\log m_k$, $N_i=e^{3L_i}$ and
$\Delta_i=\log(1/S_{i+1})-L_i$. By \eqref{scales},
\[
 \Delta_i=\sum_{j=i_0}^i
  \big(W_j+2T_j+\widehat T_{j+1}+|\log\eps_j|+O(1)\big)
  \to\infty,\qquad \Delta_i=o(L_i),
\]
by \eqref{losses}. For the standard choice
$m_i=\lceil\exp(i^{16})\rceil$ we have
$\Delta_i\asymp i^4$, $\Delta_i-\Delta_{i-1}=O(i^3)$ and
$L_i\sim i^{17}/17$.
A level-$i$ cylinder, obtained by fixing the address through
level $i$, has diameter at most $CS_{i+1}$ by
\eqref{spacing}, so $N_i S_{i+1}^3\to0$ gives $\HH^3(F)=0$.
Let $\mu$ be the image of uniform product probability.
For $d_{i+1}\le r\le d_i$, by \eqref{spacing} an open or closed ball of radius
$r$ meets boundedly many level-$i$ cylinders, since earlier
divergences cost at least $cd_{i-1}$.
Within each of them the child indices lie in a box of side
$Cr/d_{i+1}$. Hence
\begin{equation}\label{mass}
 \mu(\bb_r)\le C N_i^{-1}\min(1,(r/S_{i+1})^3).
\end{equation}
For $0<s<3$ we have $N_iS_{i+1}^s\to\infty$.
Equation~\eqref{mass} gives $\mu(B_r)\le C_s r^s$,
including the gap between $S_{i+1}$ and $d_i$.
The mass distribution principle proves $\dH F=3$.

For $n>5$ take products of the finite stages with a fixed
flat $k$-torus, $k=n-5$. Products preserve noncollapse
and all tangents are exactly the five-dimensional tangents
times $\R^k$ by rescaling and subsequential compactness.
The product formula of Section~\ref{sub:topology} shifts the local homology
at the marked point by $k$. Thus the exceptional set is
$F\times\TS^k$. The product probability gives the dimension
lower bound $3+k$. Subdividing the torus at scale $S_{i+1}$
in the cylinder cover gives zero $(3+k)$-measure.
This proves Theorem~\ref{main}.

\subsection{Arbitrary scales}\label{allscales}
We prove Theorem~\ref{closure} in dimension five.
Since all tangents are metric cones based at their vertices,
identifying one ball of any fixed positive radius about the
vertex identifies the tangent. Indeed radial rescaling of
that ball gives all larger balls, and properness gives a
global pointed isometry by compactness. This observation
allows us to stay on one side of the ends of a block at
comparable scales.

Here are the two cases that exhaust the scales. For each radius
$s\downarrow0$ choose $i$ with $S_{i+1}<s\le S_i$. If
$s/S_{i+1}$ stays bounded on a subsequence, use the grid case
at level $i+1$ since $U_{i+1}/S_{i+1}\to0$. Otherwise pass to
$s/S_{i+1}\to\infty$. Passing once more, either $U_i/s\to0$
or $s/U_i$ is bounded. The first case is a grid at level $i$,
and the second lies between consecutive grids. We denote the
selected radii by $s_i$.
\paragraph{Scales in a grid.}
Consider rescaling by $s_i^{-1}$ along a subsequence with
\[
 U_i/s_i\to0,\qquad s_i\le C_0 S_i .
\]
We show that every such limit is
$\R^3\times C(S^1(\rho_\infty^4))$.
Work on a ball of radius $\lambda s_i$ for a fixed sufficiently
small $\lambda>0$ depending on $C_0$.
By \eqref{dist} we can work in $X_i$. Restore the original
homogeneous graph tips inside $U_i$ at all sites in this
grid. Both the removed and the restored pieces have intrinsic
diameter $O(U_i)$, by radial travel and the uniform link
diameter bound. Pair the center with the restored tip.
The annuli used in \eqref{dist} give a relative distance cost
\[
 O\big(U_i/s_i+U_i/d_i\big)=o(1)
\]
for this operation, even if the number of sites in the ball
is unbounded. The central chart argument for \eqref{spacing}
confines all paths of length $O(\lambda s_i)$ from the
marked site to that chart if $\lambda$ is small enough.

Use physical lengths, translate the axial origin to the
marked site, and write $u$ for the interpolated transverse
coordinate used in \eqref{spacing}. Write $c_i$ for the
coefficient at the $H_{\eps_i}$ end of the graph path.
The comparison metric in these coordinates is
\begin{equation}\label{flat}
 |dz|^2+(1+c_i^2)\,du^2+u^2d\theta^2 .
\end{equation}
We adapt the comparison on pages 47--48 of \cite{HHL}.
Take the layer thickness $h=\sqrt{\eps_i}\,s_i$.
In the comparison box $|z|+u\le C\lambda s_i$ the physical
spatial profile satisfies
$\beta(z)\le C\min(d_i,s_i)$, since it is Lipschitz, vanishes
at the marked site and is bounded by the spacing.
For $u=\varrho\ge h$ in the graph chart the axial derivatives
of the height are $O(\eps_i)$ and the radial derivative is
\[
 c_i\frac{\varrho}{\sqrt{\varrho^2+\eps_i^2\beta(z)^2}}
        =c_i+O(\eps_i).
\]
The square root in the choice of layer thickness is useful
here. At $\varrho=\eps_i d_i$ with $\beta=d_i$ the derivative
would be $c_i/\sqrt2$. The height cutoff at the spacing scale
costs only $O(\eps_i^2)$ in the first derivatives.
In the overlap $u$ and $\varrho$ have ratios and derivative
ratios $1+O(\eps_i)$ by the comparison on page 43 of \cite{HHL}.
Above it $u=D_0(s)$ and
\[
 \frac{ds}{du}=\sqrt{1+c_i^2}+O(\eps_i^2),\qquad
 \frac{D}{D_0}=1+O(\tau_i),\qquad A=1+O(\tau_i)
\]
by (5.18) there and the unmodified normal speed formula.
The conformal factors have relative error $O(\tau_i)$.
Thus above the layer the tensor comparison with \eqref{flat}
has relative error $O(\eps_i+\tau_i)$.

Within the layer the metric dominates
$(1-O(\tau_i))|dz|^2$, radial segments to the axis cost
$O(h)$ and axial lengths on the axis are bounded above by
$1+O(\tau_i)$ times Euclidean length. The last fact follows
from the Lipschitz bound on $\beta$. The map to \eqref{flat}
given by $(z,u,\theta)\mapsto(z,(u-h)_+,\theta)$ is continuous
and increases lengths by a factor at most $1+O(\eps_i+\tau_i)$,
moving the reference points by $O(h)$. This follows by
integrating the two region estimates along curves, using
zero transverse velocity almost everywhere on the axis in
transverse Cartesian coordinates. Conversely, in a reference
geodesic replace the portion between its first and last visits
to the layer by two radial joins and a straight axial segment.
The axial displacement is bounded by the length removed.
This also covers endpoints inside the layer.
All necessary coordinates fit in a box of size $C\lambda s_i$,
by projection for the restored metric and by \eqref{flat}
for the reference paths. Conversely axial and radial paths
reach such coordinates at cost $O(\lambda s_i)$.
The fixed margin at even the outermost sites permits choosing
$\lambda$ after the enlargement constants. Trimming the balls
therefore costs only $o(s_i)$.

Finally $(1+c_i^2)^{-1/2}\to\rho_\infty^4$.
Indeed along a convergent subsequence of coefficients the
graph limits off the axis have height $c_\infty\varrho$.
Dominated convergence in the volume integral of
Lemma~\ref{volume} gives the normalized volume of the link
of this product cone. By slicing the unit ball it is its
angle ratio $(1+c_\infty^2)^{-1/2}$, as in
\cite[(5.23)]{HHL}. This proves the asserted limit and, taking
$s_i=d_i$, the occurrence of a tangent splitting $\R^3$.

\paragraph{Scales between grids.}
It remains to consider, after passing to subsequences,
\[
 S_{i+1}/s_i\to0,\qquad s_i\le C_0 U_i .
\]
Here $S_{i+1}\ll U_i\ll S_i$, where $\ll$ means a ratio
tending to zero.

In $X_{i+1}$ take the cylinder running outwards from the
start of the child's reverse neck through the return path
and the round collar to the parent's graph section at $U_i$.
For its slices let
\[
 y=\rho_\infty^{-1}
      \left(\frac{\vol(\text{slice})}{\vol(S^4)}\right)^{1/4},
 \qquad k_y=y^{-2}g_{\text{slice}} .
\]
If $s$ denotes outward arc length, then uniformly on this cylinder
\begin{equation}\label{freeze}
 \frac{dy}{ds}=1+o(1),\qquad
 \sup_y\|k_y^{-1}\partial_{\log y}k_y\|=o(1).
\end{equation}
Indeed $y=\rho_i A/\rho_\infty$ on the parent's forward neck,
$y=\widehat\rho_{i+1}A/\rho_\infty$ on the child's reverse neck,
and on the return path
$y=A/\rho_\infty$. Use Proposition~\ref{grid},
Lemma~\ref{loop} and $A/r\asymp1$ on the moving parts.
The remaining collars have fixed links and the same slope
bounds. The angular identifications at the junctions are
fixed isometries of the matching slices. Thus the estimates
can be integrated in one coordinate system even when a
junction occurs at the scale of observation.
More precisely, on each moving piece with coordinate $r$ write
$y=\alpha A/\rho_\infty$, where $\alpha^4$ is the normalized
volume of the link $h$. Then $k_y=(\rho_\infty/\alpha)^2h$ and
\[
 k_y^{-1}\partial_{\log y}k_y
   =\frac{A}{rA'}h^{-1}\partial_{\log r}h .
\]
Writing $e_i$ for the supremum of the sum of the two errors in
\eqref{freeze}, the ratio of any two values of $k_y$ on a
nonzero fixed angular vector over a band $u\le y\le v$ is at
most $\exp(e_i\log(v/u))$. In particular the total duration of
a return path does not enter a comparison on a fixed ratio of radii.

On an affine constant-link collar the coordinate $y$ may differ from the
true radius by a constant factor tending to one, by \eqref{freeze}.
The two endpoint values of $y$ are comparable to $S_{i+1}$
and $U_i$, respectively. The region inside the first has
intrinsic diameter $O(S_{i+1})$ in $X_{i+1}$.
Fix $\lambda>0$ sufficiently small and $0<\xi<1/2$.
For large $i$ the band
$\xi\lambda s_i\le y\le30\lambda s_i$ lies on this cylinder.
Integration of \eqref{freeze} compares its metric, with
relative error $o_\xi(1)$, to
\[
 dy^2+y^2 k_{\lambda s_i}.
\]
The inner part costs $O(\xi\lambda s_i+S_{i+1})$ in
diameter by radial travel to the child. In units of $\lambda s_i$
the comparison of Section~\ref{sub:metric} applies with $L=1$,
$\alpha=\xi$, $\beta=30$ and $\zeta=o_\xi(1)$, since
$S_{i+1}=o(s_i)$ for fixed $\lambda,\xi$. This uses length
comparison, so $y$ need not be arclength.
Apply \eqref{dist} at generation $i+1$, since
$t_{i+1}=o(s_i)$. The frozen links $k_{\lambda s_i}$ are
independent of $\xi$. Along any subsequence on which they
converge, first let $i\to\infty$ for fixed $\xi$ and then let
$\xi\downarrow0$. This identifies the tangent as the cone
over their limit.

On the graph necks those links are uniformly bi-Lipschitz
to $S^4$. Pulling their distance functions back to a fixed
sphere and taking a uniformly convergent subsequence gives
a bi-Lipschitz sphere in the limit. On the return paths all
frozen links are isometric to $\rho_\infty$ times normalized
metrics in Proposition~\ref{path}. A convergent subsequence
either stays in a compact part of that path or tends to its
open end. Thus \eqref{bad} is the only possible non-Euclidean
topology. Conversely each fixed positive $\delta$ in the last
part of Proposition~\ref{path} occurs on all sufficiently late
return paths. The corresponding slices have $y/S_{i+1}\to\infty$
and $y/U_i\to0$, even at the two ends of a return path by
\eqref{scales}. Centering the scale at such a slice, the
same argument on every fixed band gives the cone over that
normalized link scaled by $\rho_\infty$ as a tangent.
Letting $\delta\downarrow0$ proves the closure assertion.
In $\R^k\times Y_*$ any line through the base point projects
to a constant in $Y_*$, since projections of a line to the
factors are constant or lines with constant speed.
Thus its splitting rank is exactly $k$. In particular this
tangent cannot itself split $\R^{k+1}$. All other tangents
are homeomorphic to $\R^n$ by the product description.
This completes Theorem~\ref{closure}.

\section{Splitting frequencies and covers at two ranks}\label{sec:common}
Here $q=n-4$, $p=n-2$ and $k_0=q-1$. We derive the following case of
the dimension bound of Hu, Huang and Liu
\cite[Theorem C, (1.9)--(1.10)]{HHL}
and the covers needed for general gauges from the same estimate.

\subsection{Packing and local covers}\label{sub:local}
Work in a bounded region and take $0<2R\le1$. In units of $2R$
the hypotheses of \cite[Theorem 1.7]{CJN} hold uniformly by
Section~\ref{sub:metric}. We use two consequences of quantitative
stratification, with different ranges of scales.

\paragraph{Comparison of the symmetry tests.}
Write $c_j(x,s)$ for the infimum of the unpointed GH distances
of the normalized closed ball at $x$ to the vertex-centred
unit balls of cones $\R^j\times C(Z)$, as in
\cite[Definitions 1.3 and 1.5]{CJN}. For $j\ge1$ and $b>0$,
at each fixed $x$ there exist $\epsilon,s_0>0$ such that
\begin{equation}\label{eq:gapconversion}
 0<s\le s_0,\quad d_j(x,s)\ge b
       \quad\Longrightarrow\quad c_j(x,s)\ge\epsilon .
\end{equation}
Indeed, otherwise take a tangent $Y$ along a sequence with
$c_j\to0$ and $d_j\ge b$. For a correspondence of distortion
$\lambda$ with a cone ball, a point $z$ paired with the centre
has distance at most $1+\lambda$ from the entire model ball.
Its distance from a unit vector opposite its Euclidean component
is at least $\sqrt{1+d(z,o)^2}$, with $o$ the vertex. Thus one
can include the pair of centres with an error tending to zero.
The unit ball of $Y$ is consequently a pointed limit of those
model balls. Passing to errors below $i^{-2}$ and dilating by $i$,
as in \eqref{eq:conetest}, gives $Y=\R^j\times W$. Here radial
shortening in each cone suffices for convergence on fixed balls.
The proper factor $W$ is geodesic since geodesics in $Y$ between
points of the zero slice stay in that slice. This contradicts
$d_j(\bb_1^Y)\ge b$. The same argument with $c_j\to0$ shows that
for $q\le a\le p$ we can cover $\mathcal S^a$ by countably many
bounded pieces $A$ on each of which
\[
 c_{a+1}(x,s)\ge\epsilon\quad (x\in A,\ 0<s\le s_0)
\]
with uniform positive constants, by using rational lower bounds
for $\epsilon,s_0$.

\paragraph{One scale at a time.}
For $0\le j\le p$ and $0<t<R$, a subset of $\bb_R(z)$ with
$c_{j+1}(x,s)\ge\epsilon$ for $t/4\le s\le2R$ can be covered
by $C(R/t)^j$ sets of diameter at most $t$. In units of $2R$
it lies in $\mathcal S^j_{\epsilon,t/(8R)}$ of \cite[(1.9)]{CJN}.
Take a maximal $t/2$-separated subset in the original metric.
The disjoint open $t/4$-balls have volume bounded below by
$c(t/R)^n$ in the rescaled metric and lie in the $t/(8R)$-tube
inside the unit ball there. The volume bound
\cite[Theorem 1.7, (1.13)]{CJN} proves the assertion, including
$j=0$.

\paragraph{Different radii on an all-scale stratum.}
Take $2R\le\min(1,s_0)$ on the piece $A$ above. For a finite
disjoint family of open balls with $x_i\in A\cap\bb_R(z)$
and $r_i<R/2$ we have
\begin{equation}\label{eq:packupper}
                 \sum_i r_i^a\le C R^a .
\end{equation}
This is the all-scale case in the published version of
\cite[p.~414, Remark 1.10, (1.16)]{CJN}. The distinction matters
because the radii here need not be comparable.

We give the deduction from the neck estimates to make explicit
the uniformity in the radii. Rescale to $2R=1$, reduce
$\epsilon$ to at most one, and take the constants
$\chi,\gamma\in(0,1)$ of \cite[Lemmas 2.17 and 2.18]{CJN}
for $\epsilon/4$. Fix $0<c_*<10^{-4}\min(\chi,\gamma)$
and put $\sigma_i=c_*r_i$. Transfer the finite family of centres to
one sufficiently late smooth approximant. There the balls of
radii $r_i/2$ are disjoint, and the gap is at least $\epsilon/2$
on $[\sigma_i,1]$ at each centre. Indeed the original distances
between centres are at least $r_i+r_j$, and convergence of
normalized balls is uniform on each of these finitely many compact
scale intervals by radial shortening. Moving the centre by
$\epsilon\sigma_i/8$ changes the gap by at most $\epsilon/8$ on
that interval. Hence $D_i=B_{\epsilon\sigma_i/8}(x_i)$ lies in
$\mathcal S^a_{\epsilon/4,\sigma_i}$ on the approximant.

Use one decomposition \cite[(2.18)--(2.19)]{CJN} covering the
unit ball by neck pieces $\mathcal N_\alpha\cap B_{R_\alpha}(z_\alpha)$
and balls $B_{R_\beta}(z_\beta)$, with
$\sum_\alpha R_\alpha^a+\sum_\beta R_\beta^a\le C$.
If $D_i$ meets a neck piece with $R_\alpha\ge100\sigma_i/\chi$,
assign $i$ to one such piece. By the claim in the proof of
\cite[Lemma 2.17]{CJN}, there is a neck centre $u_i$ within
$2\sigma_i/\chi$ of the point of intersection. Its hole radius
is at most this distance since the intersection point lies in
the neck. The neck measure $\mu_\alpha$ therefore satisfies
\[
 \mu_\alpha(B_{3\sigma_i/\chi}(u_i))\ge c\,\sigma_i^a,\qquad
 B_{3\sigma_i/\chi}(u_i)\subset
 B_{r_i/2}(x_i)\cap B_{1.1R_\alpha}(z_\alpha)
\]
by \cite[Theorem 2.9, (2.7)]{CJN}. For fixed $\alpha$ these
balls are disjoint. A maximal $R_\alpha/8$-separated subset of
the assigned centres $u_i$ has bounded size by doubling.
Balls of radius $R_\alpha/4$ about that subset cover all the
displayed balls and have doubles in $B_{2R_\alpha}(z_\alpha)$.
The upper estimate in (2.7) bounds their total measure by
$C R_\alpha^a$.

For an unassigned $i$, every ball of the second kind meeting
$D_i$ has $R_\beta\le\sigma_i/\gamma$ by
\cite[Lemma 2.18]{CJN}. Every meeting neck piece has
$R_\alpha<100\sigma_i/\chi$. Thus the full supporting balls
of all meeting pieces are contained in $B_{r_i/2}(x_i)$.
Their radii $s_\nu$ satisfy
$\sum_\nu s_\nu^n\ge c\,\sigma_i^n$ by the volume of $D_i$
and volume comparison. Hence $\sum_\nu s_\nu^a\ge c'\sigma_i^a$.
No supporting ball can occur for two unassigned indices.
Summing both bounds and undoing the rescaling proves
\eqref{eq:packupper}.

Both estimates hold with $j=a$ on $A$ whenever $2R\le
\min(1,s_0)$. In particular if $D\subseteq\mathcal S^a$ and
$\HH^a(D)=0$, then $\mathcal P^g(D)=0$ for $g(t)=O(t^a)$.
Indeed cover $D\cap A$ by small balls with arbitrarily small
sum of the $a$th powers of their radii. By \eqref{eq:packupper}
the packing premeasure of $A$ in each ball is bounded by a
constant times that power. Now take countable unions.

\subsection{Covers at intermediate scales}\label{sub:word}
Fix a piece $A$ as above, $b,\eta>0$ and $0<w<1$. Put $d=a-k_0$.
As in the pattern count in \cite[Proposition 3.3]{HHL},
we use two bounds for the number of children.
First subdivide $A$ countably by \eqref{eq:gapconversion}
with $j=q$ and threshold $b/2$, reducing $s_0$ on each piece.
Thus $d_q\ge b/2$ implies $c_q\ge\epsilon'$ there at all scales
up to $s_0$, with $\epsilon'>0$ fixed. Take $C\ge1$ bounding
the equal-radius covering constants for $(a,\epsilon)$ and
$(k_0,\epsilon')$. Choose $m\ge1$ so that $\delta=2^{-m}$
satisfies $2C\le\delta^{-\eta}$.

By the oscillation argument in Section~\ref{sub:reference},
the oscillation of $d_q(x,\cdot)$ on $[\delta R/4,2R]$
tends to zero at every $x$ as $R\downarrow0$. The block length
has already been fixed, independently of this convergence.
Subdivide $A$ countably so that this oscillation is less than
$b/2$ for $R\le R_0$ with a common dyadic $2R_0\le\min(1,s_0)$
on each new piece. Put $R_j=R_0\delta^j$. At $x$ mark block
$j$ if some radius in $[R_j,R_{j-1}]$ has $d_q(x,\cdot)\ge b$.

On one such piece let $A_J$ consist of points with at least
$wJ$ marks among the first $J$ blocks. With $R=R_J$, its
covering number at diameter $0<r<R_0$ satisfies
\begin{equation}\label{word}
 N_r(A_J)\le C_0 R^{-d(1-w)-\eta}
              r^{-k_0}\max(1,(R/r)^d).
\end{equation}
To see this, start with a finite cover at diameter $R_0$ and
fix a pattern of $J$ marks and omissions. At step $i$ each
parent of diameter $R_{i-1}$ lies in a closed ball of that
radius about one of its points. The cost in children of
diameter $R_i$ is at most $C\delta^{-a}$, or $C\delta^{-k_0}$
for a mark, since then the gap $b/2$ holds throughout the
interval required for the second cover. Each prefix has at
most $(1-w)J$ omissions. Thus at depth $j\le J$ the total
over all patterns costs at most
\[
 C_1(2C)^J\delta^{-k_0 j-d(1-w)J}.
\]
For $r\ge R$, stop at $R_j\le r<R_{j-1}$, so $R_j>\delta r$.
For $r<R$, refine the depth-$J$ sets at cost $C(R/r)^a$
each. This proves \eqref{word} since $a=k_0+d$.

If $\freq_x(b)>w$, then $x\in A_J$ infinitely often. Indeed
each marked block contains at most $m$ assigned bad shells,
and removing the initial shells and one incomplete block
changes the count by a bounded amount.

\begin{lemma}\label{lem:frequpper}
Let $n\ge5$, $X\in\mathcal X_n$, $q\le k\le n$ an integer,
$b>0$ and $0<v\le1$. Then
\[
 \dH\big(B_{q,b}(v)\cap\{\ell\le k\}\big)
 \le (1-v)k+v(q-1).
\]
\end{lemma}
\begin{proof}
Put $a=\min(k,p)$. Points outside $\mathcal S^p$ have only
Euclidean tangents \cite[Theorem 6.1]{CCI}
and hence zero frequency. Take $0<w<v$ and use \eqref{word}
at $r=R_J$. For $s>k_0+d(1-w)+\eta$ the $s$-costs are summable
in $J$, so the limsup on each piece is $\HH^s$-null. Take
countable unions, then let $\eta\downarrow0$ and $w\uparrow v$.
\end{proof}

For $a=q$ or $p$, with $d=a-k_0$, extend the gauge constantly to $1$ if needed and set
\[
 G_{g,d}(t)=\inf_{0<r\le1}\frac{g(r)}{r^{k_0}\min(1,(r/t)^d)},
 \qquad
 \lambda_{g,d}=\liminf_{t\downarrow0}
       \frac{\log G_{g,d}(t)}{\log t}.
\]
The logarithmic quotient is $+\infty$ for $G_{g,d}(t)=0$. For positive
gauges, changing the fixed upper endpoint has no effect on
$\lambda_{g,d}$ since the removed range contributes a quantity
bounded above and away from zero for small $t$.

\begin{lemma}\label{lem:common}
Let $0<v\le1$. If $\lambda_{g,d}>d(1-v)$ then
$\HH^g(\{x:\ell(x)\le a,\ s_x\ge v\})=0$.
\end{lemma}
\begin{proof}
We may assume $g$ is positive away from zero.
Choose $0<w<v$ and $\eta>0$ with
$d(1-w)+\eta<\alpha<\lambda_{g,d}$. It suffices to treat $\freq_x(b)>w$ for each fixed $b=1/i$, by a countable union.
For each large $J$, choose $r$ giving a quotient in
$G_{g,d}(R_J)$ at most $2R_J^\alpha$, also possible for
infimum zero. Then $r\to0$ by monotonicity and positivity.
By \eqref{word} the cost is at most
$2C_0R_J^{\alpha-d(1-w)-\eta}$. Summing the tails on
each piece proves the result.
\end{proof}

\subsection{Upper bounds in the comparison theorem}\label{masssec}
\begin{proof}[Proof of the bounds in Theorem~\ref{thm:bridge}]
By \eqref{eq:masschain}, $\smin\le\omega(x)\le s_x$. Thus
for $0<w<v$ we have
\begin{equation}\label{badcount}
 E_v\subseteq\{x:s_x\ge v\}\subseteq
       \bigcup_{m\ge1} B_{q,1/m}(w).
\end{equation}
Intersect with $\{\ell\le h\}$, apply Lemma~\ref{lem:frequpper}
and let $w\uparrow v$. Since every exceptional point has rank
at most $p$ by \cite[page 3, (1.3) and the subsequent paragraph]{BPS},
the bound at $h=p$ applies to all of $E_v$, hence also to the
set where $\omega(x)-\smin\ge v$.

For this dimension estimate one can also apply
\cite[Theorem C, (1.9)]{HHL} directly to \eqref{badcount}.
On $\{\ell=j\}$ the bound for each set on the right is
$(1-w)j+w\min\{j,q-1\}$. This is largest at $j=h$ for
$0\le j\le h$. Take the countable union and let $w\uparrow v$.
The cover \eqref{word} supplies the additional control at
intermediate radii used for general gauges.
\end{proof}
We prove sharpness in Section~\ref{sub:frequency}, after both
constructions have been given.

\section{The distribution of tangent cones in codimension two}\label{sec:distribution}
We return to $k=n-5$, $p=n-2$, $q=n-4$.
All gauges in this section are positive on $(0,1]$.
The quantities $G_{g,3}$ and $\lambda_{g,3}$ are those of
Section~\ref{sub:word} for the rank bound $p$.
In all universal measure statements in this section, the
limits range over the full class $\mathcal X_n$. The examples
used for necessity already have the fixed underlying manifolds
of Theorem~\ref{main}.

\subsection{Sharp bounds for the two endpoint masses}\label{sub:sharp-bounds-for-the-two-endpoint-masses}
\begin{theorem}\label{frequency}
Let $n\ge5$ and $0<v\le1$. Every noncollapsed Ricci limit
$X\in\mathcal X_n$ satisfies
\[
 \dH E_v\le p-3v .
\]
For each $v$ equality occurs on a limit of metrics on
$S^5\times\TS^k$ with nonnegative Ricci curvature.
In this example $E_v=E(X)$ and $\omega(x)=v$ throughout $E(X)$.
The topology and tangent conclusions of Theorems~\ref{main}
and~\ref{closure}, including \eqref{blind}, continue to hold.

More precisely, let $g$ be any positive nondecreasing gauge
on $(0,1]$ tending to zero at zero.
Then $\HH^g(E_v)=0$ for every such limit if and only if
$\lambda_{g,3}>3(1-v)$. When this condition fails, the equality
example can be chosen with $E_v$ not $\sigma$-finite for $\HH^g$.

For packing measure, for every such gauge $h$,
\[
 \mathcal P^h(E_v)=0\ \text{for all such limits}
  \quad\Longleftrightarrow\quad
 \limsup_{r\downarrow0} h(r)/r^p<\infty .
\]
In the equality example, in addition to the Hausdorff conclusion
for one prescribed $g$ with $\lambda_{g,3}\le 3(1-v)$, we can require
$\dim_{\rm P}E_v=p$ and non-$\sigma$-finiteness for any countable
list of packing gauges failing this condition.

\end{theorem}

For $g(r)=r^s$, $0<s<p$, one has $\lambda_{g,3}=\max(0,s-k)$.
In particular the critical power $s=p-3v$, when positive,
allows non-$\sigma$-finiteness. For $k=0$ and $v=1$ the gauge
$1/\log(e/r)$ has $\lambda_{g,3}=0$. The infimum in $G_{g,3}$ accounts for a possible
change of covering scale. For example, $g(r)=r^p$ gives
$G_{g,3}(t)=t^3$. Even when the upper logarithmic order is $p$,
a gauge can allow non-$\sigma$-finiteness, as we illustrate below.
For the dimension upper bound we use the frequency estimate
of Hu, Huang and Liu \cite[Theorem C]{HHL}, proved in our
conventions in Lemma~\ref{lem:frequpper}. To attain it we lengthen selected
conical regions with singular limiting link. In these examples
even a unit mass on the exceptional tangent is compatible
with \eqref{blind}. To handle widely separated favorable
scales we use different smoothing parameters inside and outside
a grid. This keeps the length of the reverse neck bounded
independently of the number of sites to be chosen in that grid.

There is a distinction between observing the mass along
a subsequence and requiring it for every limiting distribution.
For the latter condition we use the lower mass $\omega_-$ and
its level set $F_v$ defined in Section~\ref{sub:reference}.

\begin{theorem}\label{every}
Let $n\ge5$, $0<v\le1$ and $s=p-3v$. Then
$\dim_{\rm P}F_v\le s$. For every positive nondecreasing
gauge $g$ on $(0,1]$ tending to zero at zero,
one has
\begin{align*}
 \HH^g(F_v)=0\ \text{for all such limits}
   &\ \Longleftrightarrow\
        \limsup_{r\downarrow0}\frac{\log g(r)}{\log r}>s,\\
 \mathcal P^g(F_v)=0\ \text{for all such limits}
   &\ \Longleftrightarrow\
        \liminf_{r\downarrow0}\frac{\log g(r)}{\log r}>s .
\end{align*}
Given countably many gauges for which either strict inequality
fails, a single example has $F_v=E(X)$ of Hausdorff and packing
dimension $s$, not $\sigma$-finite for each corresponding
measure. At each of its exceptional points the empirical
probabilities converge to
$(1-v)\delta_{B_{\rm split}}+v\delta_{B_{\rm other}}$,
where the first ball comes from a tangent splitting $\R^p$
and the second from the unique tangent of non-Euclidean
topology in Theorem~\ref{closure}.
\end{theorem}

The two requirements can be imposed together. In the next
statement write $s_t=p-3t$, put $F_0=E(X)$ and set
$E_{u,v}=F_u\cap E_v$. Write $\overline d(g)$ and
$\underline d(g)$ for the upper and lower limits, respectively,
of $\log g(r)/\log r$ at zero.

\begin{theorem}\label{joint}
Let $n\ge5$, $0\le u\le v\le1$ and $v>0$. The optimal
Hausdorff and packing dimension bounds for $E_{u,v}$ are
$s_v$ and $s_u$, respectively. For arbitrary gauges as above,
\begin{align*}
 \HH^g(E_{u,v})=0\ \text{for all such limits}
  &\quad\Longleftrightarrow\quad
  \overline d(g)>s_u\ \text{ or }\ \lambda_{g,3}>3(1-v),\\
 \mathcal P^h(E_{u,v})=0\ \text{for all such limits}
  &\quad\Longleftrightarrow\quad
 \begin{cases}
  \underline d(h)>s_u & (u>0),\\
  h(r)=O(r^p) & (u=0).
 \end{cases}
\end{align*}
Both dimensions are attained together with $E_{u,v}=E(X)$
and, at every exceptional point,
\[
 \mathcal M_x=\{(1-t)\delta_{B_{\rm split}}+
                   t\delta_{B_{\rm other}}:u\le t\le v\},
\]
with the balls of Theorem~\ref{every}. The same example
can fail $\sigma$-finiteness for any one prescribed Hausdorff
gauge and countably many packing gauges for which the
respective nullity conditions fail.
\end{theorem}

In particular, the bounds and criteria are unchanged on requiring
both endpoint masses to equal the specified values. We give a
criterion for simultaneous Hausdorff gauges in Corollary~\ref{mixedcover}.

\paragraph{Zero mass.}
For the whole exceptional set, \cite[Theorem B and Corollary
3.13]{HHL} and the inclusion following Theorem~\ref{main}
give nullity for $g(r)=r^p\Phi(\log(1/r))$ provided that
$g$ is a gauge in the sense of Definition~\ref{def:measures},
$\Phi\ge1$ is eventually nondecreasing and
$\int^\infty\Phi(t)t^{-2}dt<\infty$.
On $\mathcal S^{q-1}$ use the dimension bound and
$\Phi(t)=O(t)$, by integrating from $t$ to $2t$.
The next result concerns the opposite direction.

\begin{theorem}\label{zero}
There is a constant $C>0$ such that for every $n\ge5$ there
is an example as in Theorems~\ref{main} and~\ref{closure}
with $\omega(x)=0$ on $E(X)$ and $E(X)$ not $\sigma$-finite
for Hausdorff measure with gauge
\[
 g_C(r)=r^p\exp\!\left(C(\log\log(1/r))^2\right)
 \qquad\text{near zero}.
\]
Each mixed set $M_j(X)$, $n-4\le j\le n-2$,
contains $E(X)$ and hence also fails $\sigma$-finiteness
for this gauge.
\end{theorem}

For comparison, in the product construction under the parameter
constraints of \cite[(4.2)]{HHL}, every finite constant in this
gauge gives zero measure on the address set by
\cite[Remark 1.2 and Proposition 4.4]{HHL}. Indeed for $C\ge1$
their integral with $\mathcal L\equiv C$ diverges. For $0<C<1$
compare with $g_1$. We change both the
coupling between adjacent levels and the speed on a single neck.
We give an exact criterion within the resulting family in
Section~\ref{zero-proof}. Universal nullity for
$r^p\log(1/r)$ on the mixed sets, asked in \cite[Section 7]{HHL},
is left open.

\subsection{The upper bounds for positive upper mass}\label{sub:the-upper-bounds-for-positive-upper-mass}
The upper estimate of Section~\ref{masssec} at $h=p$ gives
$\dH E_v\le p-3v$. By \eqref{badcount} and the rank bound,
Lemma~\ref{lem:common} with $a=p$ gives the Hausdorff
nullity assertion of Theorem~\ref{frequency}.
Since $E(X)\subset\mathcal S^p$ and $\HH^p(E(X))=0$,
Section~\ref{sub:local} gives $\mathcal P^g(E(X))=0$ for
$g(t)=O(t^p)$. This proves the required packing upper bound.

\subsection{Realizing the bound and the critical gauges}\label{sub:realizing-the-bound-and-the-critical-gauges}
We modify only the lengths of the exact central cones of
Lemma~\ref{loop}. In the $i$th loop cut at $v'=1/2$ in the
path parameter, and insert a conical interval of any logarithmic
length $P_i\ge0$. Here $v'$ distinguishes the loop parameter
from the prescribed mass $v$.
If $R_i$ is the true radius of the cut, use radii
$[e^{-P_i}R_i,R_i]$ with the same fixed link, scaling everything
on the inner side by $e^{-P_i}$. Thus the slice metrics and
their derivatives match on both sides. The recurrence
\eqref{recur} is unchanged. In \eqref{scales} the right hand
side for $S_{i+1}$ acquires the factor $e^{-P_i}$, with
$r_i^0$ still computed before lengthening this loop.
Consequently, if $D_i=\log(1/S_{i+1})$ and $D_i^0$ denotes
the corresponding value without any insertions, then
\begin{equation}\label{newlength}
 D_i=D_i^0+\sum_{h=i_0}^i P_h,\qquad
 D_i^0=L_i+\Delta_i,\qquad \Delta_i=o(L_i).
\end{equation}
Here $\Delta_i$ is computed before insertion.
All relative constants are independent of the $P_i$.
In particular, with $D_{i_0-1}=0$, fix a uniform $C>0$ such that
\begin{equation}\label{onelevel}
 \left|D_i-D_{i-1}-M_i-P_i-W_i-2T_i-\widehat T_{i+1}
                  -|\log\eps_i|\right|\le C .
\end{equation}
The occurrence of $\widehat T_{i+1}$ here is essential.
The bound for $D_i$ obtained by summing these upper bounds,
denoted by $\overline D_i$, is known before $m_{i+1}$ is chosen.

The one-step changed regions still have diameter $O(t_i)$,
since the new interval has physical length at most $R_i$.
The child and its outer neck now have diameter
$O(e^{-P_i}r_i^0)$. The separation annuli are unchanged,
so \eqref{dist}, \eqref{spacing} and \eqref{mass} persist.
In \eqref{freeze} the new interval has constant normalized
link, and logarithmic derivatives on the scaled inner pieces
are unchanged. The two endpoint values of $y$ are still
comparable to the new $S_{i+1}$ and to $U_i$.
Thus the proof at arbitrary scales and the topology conclusions
of Theorems~\ref{main} and~\ref{closure} hold for all choices
of the $P_i$.

We claim at every address, including after the torus product,
\begin{equation}\label{ratio}
 \omega(x)=\limsup_{i\to\infty}
                \frac{\sum_{h=i_0}^i P_h}{D_i}.
\end{equation}
In natural logarithmic scale, the interval of radii between
$U_i$ and $S_i$ has length $\log m_i+O(T_i+1)$.
After omitting length $i$ at either end, all normalized unit
balls on it approach the ball of the split product cone.
Indeed on this trimmed interval $s/S_i,U_i/s\le e^{-i}$.
For every fixed $L$ the central chart thus contains the enlarged
region needed to compare ambient distances throughout the
ball of radius $Ls$. The errors in \eqref{dist} and the grid
comparison tend to zero independently of the address, even
when the center varies with $i$.
On the inserted interval the same trimming gives
$s/R_i,e^{-P_i}R_i/s\le e^{-i}$. The region inside the inner
end has diameter $O(e^{-P_i}R_i)$ and
$t_{i+1}=o(e^{-P_i}R_i)$. The outer end escapes every fixed
rescaled ball. Thus convergence to the ball of \eqref{bad}
is again uniform, since the limit of the links is unchanged.
An interval shorter than $2i$ can be discarded altogether.
In the torus product the two models acquire the same
Euclidean factor.

Through the preceding levels the unused time is bounded by
$\Delta_{i-1}+O(i^2)=o(L_{i-1})$, since $L_{i-1}\ge c i^{17}$.
At an arbitrary cutoff in the current grid interval the additional
discarded length is at most $2i$. After this interval at least
$M_i-O(1)$ further time has elapsed and, by \eqref{onelevel},
the additional unused time is at most
\[
 C\big(i+W_i+T_i+\widehat T_{i+1}+|\log\eps_i|+1\big)=o(M_i).
\]
Thus the error is negligible even if a single level is much
longer than the entire preceding construction.
Replacing logarithmic lengths by counts of dyadic samples
divides them by $\log 2$ with an error $O(i)$ through these
levels. More precisely, let $\theta_J$ be the fraction of the
first $J$ samples in inserted intervals and let $B_s,B_t$
denote the two limiting balls in the order given above. For
$\|\varphi\|_\infty\le1$ and $\operatorname{Lip}\varphi\le1$,
\[
 \frac1J\sum_{j=1}^J\varphi(\mathcal B_j(x))
   =(1-\theta_J)\varphi(B_s)+\theta_J\varphi(B_t)+o(1).
\]
Indeed a fixed initial segment and the discarded samples cost
at most twice their relative number. On the remaining tail
the error is bounded by the supremum of the two uniform
approximation errors there, which tends to zero as the initial
segment grows. This proves the assertion for partial levels as
well as complete ones. The second ball belongs to $\mathcal N_x$ since its
tangent has rank $k<q$, and every tangent splitting $\R^q$
has Euclidean topology. The first ball is itself split. The running fraction increases
on an insertion and decreases between insertions. The end of
the $i$th insertion differs from $D_i$ in logarithmic time by
$O(W_i+\widehat T_{i+1}+1)$, independent of $P_i$.
These observations give \eqref{ratio} for arbitrary cutoffs,
including the case of only finitely many positive insertions.
Just before insertion the elapsed time is
$D_{i-1}+M_i+o(M_i)$, of which $L_i+o(L_i)$ is uninserted.
Taking the opposite endpoint of the running fraction therefore gives
\begin{equation}\label{ratioinf}
 \omega_-(x)=1-\limsup_i\frac{L_i}{D_{i-1}+M_i}.
\end{equation}
Here an insertion of zero length denotes its cut point.
The full cluster set of the fractions is the interval between
their lower and upper limits, since successive changes in the
dyadic running averages tend to zero. Thus every mixture
between these two masses occurs, and no other limit does.

Suppose $\lambda_{g,3}\le 3(1-v)$ and set $\alpha_0=1-v$.
Choose $e_i\downarrow0$ with $0<4e_i<v$. At each level we
also allow a prescribed upper bound on $d_i$, positive and
chosen after the preceding levels. Choose arbitrarily large
$D$ with
\[
 G_{g,3}(e^{-D})\ge e^{-3(\alpha_0+e_i)D},
\]
possible by the lower limit and the sign of $\log t$. Take
\[
 m_i=\left\lceil\exp((\alpha_0+2e_i)D)\right\rceil,\qquad
 P_i=(v-4e_i)D .
\]
For fixed $i$, as $D$ increases along the indicated choices,
$M_i\to\infty$ and $T_i+|\log\eps_i|=O_i((1+\log D)^2)$.
Thus we can require $e_iD\ge i$, $M_i\ge i^{16}$, $\overline D_{i-1}\le e_i^2D$, the
prescribed bound on $d_i\le l_i$, and
\[
 \overline D_{i-1}+W_i+2T_i+\widehat T_{i+1}
                       +|\log\eps_i|+C+1\le e_iD ,
\]
starting with $\overline D_{i_0-1}=0$.
By \eqref{onelevel}, $D_i\le D$ and $D_i/D\to1$.
In particular $L_i/D_i\to\alpha_0$, including when $v=1$.
Since $G_{g,3}(t)$ is nondecreasing in $t$, this gives
\[
 N_iG_{g,3}(S_{i+1})\ge N_iG_{g,3}(e^{-D})\ge \exp(3e_iD).
\]
The estimates hold regardless of subsequent choices.
Equations~\eqref{newlength} and~\eqref{ratio} give $\omega(x)=v$.
Also $D_{i-1}/M_i\le e_i/2$, so \eqref{ratioinf} gives
$\omega_-(x)=0$.

Let $\widetilde\mu$ be the product of the address probability
and normalized torus volume. For $d_{i+1}\le r\le d_i$,
\eqref{mass} yields
\[
 \widetilde\mu(\bb_r(x))\le
   C N_i^{-1}r^k\min(1,(r/S_{i+1})^3)
 \le \frac{C g(r)}{N_iG_{g,3}(e^{-D_i})}=o(g(r))
\]
uniformly. Section~\ref{sub:measures} now gives
non-$\sigma$-finiteness for $\HH^g$.

Finally $\liminf_i L_i/D_i=\alpha_0$ by \eqref{newlength}
and \eqref{ratio}. For $0<s<3\alpha_0$ this gives
$N_i S_{i+1}^s\to\infty$, so \eqref{mass} gives dimension at
least $k+s$ after taking products. The lower bound $k$ follows
already from one torus fiber. The upper bound proved above
gives equality. To obtain equality without a prescribed gauge
take the critical power when positive and $1/\log(e/r)$ when
$k=\alpha_0=0$. 
To impose the packing conditions as well, include in the
list the gauges $r^{p-1/j}$ for positive integers $j$.
Assign one gauge $h$ to each level after the first, repeating
each infinitely often. Before choosing $m_i$, select
$0<r_i<e^{-\overline D_{i-1}}$ such that
\[
 h(r_i)/r_i^p\ge i\,e^{3\overline D_{i-1}}.
\]
Impose $d_i\le r_i$ in the preceding choice. Since
$r_i<S_i<d_{i-1}$, \eqref{mass} at level $i-1$ gives
\[
 \widetilde\mu(\bb_{r_i}(x))
 \le C N_{i-1}^{-1} r_i^p e^{3D_{i-1}}\le C h(r_i)/i .
\]
On the subsequence for $h$ the lower limit of $M_h$ is zero.
Thus Section~\ref{sub:measures} gives non-$\sigma$-finiteness
for each of the packing measures.
The extra gauges and the upper bound give packing dimension $p$.
This finishes Theorem~\ref{frequency}.

For an explicit borderline case take $a_1=2$ and $a_{j+1}=a_j^2$.
Let $f(0)=0$ and let $f$ be continuous and piecewise linear,
of slope three on $[a_{2j-1},a_{2j}]$ and zero elsewhere
on $[0,\infty)$. Put $g(e^{-D})=\exp(-kD-f(D))$.
Then $g$ tends to zero and its upper logarithmic order is $p$.
Since $0\le f'\le3$ almost everywhere, the infimum defining
$G_{g,3}(e^{-D})$ is attained at $r=e^{-D}$ and equals $e^{-f(D)}$.
At $D=a_{2j+1}$ we have $f(D)/D\to0$, so $\lambda_{g,3}=0$.
Thus this gauge permits non-$\sigma$-finiteness for every
prescribed $v$, including one.

\subsection{Requiring the mass for every limit distribution}\label{sub:requiring-the-mass-for-every-limit-distribution}
We prove Theorem~\ref{every}. Given $\zeta>0$, first choose
$0<w<w'<v$ and $\eta>0$ so that $3(v-w)+\eta<\zeta$.
By \eqref{eq:masschain}, each $x\in F_v$
has $s_x^-\ge v$. Thus for some integers $b_0,J_0\ge1$
more than $w'J$ of the first $J$ shells are bad at $1/b_0$
for every $J\ge J_0$. Decompose $F_v$ into countably many
pieces with $b_0,J_0$ fixed and refine by the bounded pieces of
Section~\ref{sub:local}. This decomposition may depend on $\zeta$.

We claim that after further countable subdivision the covering
number at diameter $r$ is at most $C r^{-s-\zeta}$ on each
piece for all sufficiently small $r$. With threshold $1/b_0$
and the chosen $\eta$, fix the block length $m$ and subdivide
to obtain a common initial radius as in Section~\ref{sub:word}.
With $R_0=2^{-a_0}$ and $\delta=2^{-m}$, at each
point the first $J$ blocks contain at least
$w'(a_0+mJ)-a_0-O(1)$ bad shells, at most $m$ per block.
Thus each point has at least $wJ$ marked blocks for all large
$J$, uniformly on the piece. Use \eqref{word} with $d=3$
at $r=R_J$ and pass between
consecutive geometric scales.

If the upper logarithmic order exceeds $s$, choose $\zeta$
so that $g(r)\le r^{s+2\zeta}$ along a sequence decreasing
to zero. The covers give Hausdorff nullity.
If the lower order exceeds $s$, the inequality holds at all
small radii. In a packing with $2^{-j-1}<2r\le2^{-j}$ the
centers have mutual distances greater than $2^{-j-1}$ by
the geodesic property. Their number on each piece is at
most $C'2^{j(s+\zeta)}$. The tail of the costs is bounded
by the tail of $C'\sum_j2^{-j\zeta}$, giving zero packing
premeasure on each piece. This proves both sufficient
conditions and the packing dimension upper bound.

For the converse, return to the standard choice
$m_i=\lceil\exp(i^{16})\rceil$ and use the notation of
\eqref{newlength}. Write $\alpha_0=1-v$ and $s=k+3\alpha_0$.
For each gauge failing the Hausdorff inequality require the
estimate below at all sufficiently large times $D=\log(1/r)$.
For a gauge failing only the packing inequality choose a
sequence of times tending to infinity along which
$\log g(e^{-D})/(-D)$ tends to its lower limit. Require
the estimate just at these times.

There are nonincreasing $\eta_i>0$ tending to zero with
\begin{equation}\label{slow}
 \eta_i\ge1/i,\qquad
 \eta_{i-1}/\eta_i\le i/(i-1),\qquad
 g(e^{-D})\ge e^{-(s+\eta_i)D}
\end{equation}
for every fixed gauge once $i$ is sufficiently large and
for all its required times $D\ge L_i/2$.
Indeed choose increasing indices $i_j$ such that for the first
$j$ gauges the logarithmic orders at all their required
times $D\ge L_{i_j}/2$ are at most $s+1/j$. Repeat a gauge
if the list is finite and nonempty. For an empty list
one may add $r^s$ if $s>0$, or $1/\log(e/r)$ if $s=0$.
Let $u_i=1/j$ for $i_j\le i<i_{j+1}$ and put $u_i=1$
on the initial segment. Take
$\eta_i=i^{-1}\max_{1\le h\le i}hu_h$.
This sequence has the stated bounds, and tends to zero by
splitting the maximum at a fixed large index.

Choose the insertions so that from some index onwards
\begin{equation}\label{slowtimes}
 D_i=\frac{L_i}{\alpha_0+\eta_i} .
\end{equation}
This is possible since $D_i-D_i^0$ is then eventually
positive and increasing. In fact the increments in \eqref{slowtimes}
are at least $(L_i-L_{i-1})/(\alpha_0+\eta_i)$,
whereas those of $D_i^0$ are $L_i-L_{i-1}+O(i^3)$ and
$L_i-L_{i-1}\sim i^{16}$. Use the accumulated difference
at the first modified index and successive differences thereafter.
By \eqref{slow},
$1\le D_i/D_{i-1}\le (L_i/L_{i-1})i/(i-1)\to1$,
also when $\alpha_0=0$.
The fraction of inserted time at $D_i$ tends to $v$,
and the entire time between consecutive cutoffs is
$o(D_{i-1})$. The two-ball argument proving \eqref{ratio}
therefore gives convergence of the empirical probabilities
themselves at every address. In particular $F_v=E(X)$.

For $d_{i+1}\le r\le d_i$ we have
$\log(1/r)\ge L_i/2$ for large $i$ by \eqref{scales}
and \eqref{newlength}. At required times \eqref{mass}
and \eqref{slow} give
\[
 \frac{\widetilde\mu(\bb_r(x))}{g(r)}
 \le C\exp\big((3\alpha_0+\eta_i)D_i-3L_i\big)
 = C\exp(-2\eta_iD_i)\longrightarrow0 .
\]
Indeed $0<3\alpha_0+\eta_i<3$ eventually, so
$r^{-3\alpha_0-\eta_i}\min(1,(r/S_{i+1})^3)$
is maximal at $S_{i+1}$. The estimate holds at all sufficiently
small radii for a Hausdorff gauge and at the prescribed diameters
for a packing gauge. The two criteria in Section~\ref{sub:measures}
give the respective non-$\sigma$-finiteness assertions. Finally
$L_i/D_i\to\alpha_0$ gives the Hausdorff dimension lower
bound $s$ by \eqref{mass} and the torus argument.
Together with the packing dimension bound this proves
Theorem~\ref{every}.

\subsection{Prescribing both endpoints}\label{sub:prescribing-both-endpoints}
The upper bounds of Theorem~\ref{joint} follow from the two
separate bounds. When $u=0$, if $\overline d(g)>p$, then
$\liminf_{r\downarrow0}g(r)/r^p=0$, so $G_{g,3}(t)=0$ for
every $t>0$. The construction for Theorem~\ref{frequency}
gives all assertions in this case by \eqref{ratioinf}.
When $u=v>0$, Theorem~\ref{every} suffices. In fact
$\overline d(g)\le s_u$ gives $g(r)\ge c_\delta r^{s_u+\delta}$
for $0<r\le1$ and $0<\delta<3v$. Considering $r\le t$ and
$r\ge t$ separately yields $G_{g,3}(t)\ge c_\delta t^{3(1-v)+\delta}$.
Hence $\lambda_{g,3}\le3(1-v)$.

Suppose $0<u<v$ and put $A=1-u$, $B=1-v$, so $0\le B<A<1$.
Fix $g$ with $\overline d(g)\le s_u$ and $\lambda_{g,3}\le3B$.
We may use $r^{s_v}$ if $s_v>0$ or $1/\log(e/r)$ if $s_v=0$
when no such gauge is specified. Include $r^{s_u}$ among
the prescribed packing gauges. Use the standard grid and
the slow sequence \eqref{slow} for $s=s_u$, with the Hausdorff
estimate for $g$ and the required times for the packing gauges.
Define
\[
 H_i=\frac{L_i}{A+\eta_i},\qquad Q_i=H_i-D_i^0 .
\]
As in \eqref{slowtimes}, $Q_i$ is eventually increasing and
$Q_i\ge cL_i$ for all large $i$, since $A<1$. Our default
schedule has cumulative inserted time $Q_i$ and $D_i=H_i$.
After any finite modification resume by taking the maximum of
$Q_i$ and the preceding cumulative insertion. This gives
nonnegative successive lengths and eventually agrees again
with the default schedule.

We describe a sequence of modifications indexed by $j$.
After returning to the default schedule, keep it for at least
two more levels. Extend it until a required time for the next
packing gauge lies in an interval $d_{i+1}\le r\le d_i$
at such a level, cycling through the list so that each occurs
infinitely often. This is possible by following the infinite
default continuation up to that time. Once level $i$ is fixed,
both ends of this interval are fixed, since all $m_i$ have
already been chosen. At these times the estimate following
\eqref{slowtimes} applies unchanged.

Choose $e_j\downarrow0$ with $B+4e_j<A$. Select arbitrarily
large $D$ such that $G_{g,3}(e^{-D})\ge e^{-3(B+e_j)D}$. Let $a$
be the first index with $L_a\ge(B+2e_j)D$. For fixed $j$
we can require $a$ beyond the preceding chosen levels,
$L_a\le(B+3e_j)D$, and $e_jD\ge j(1+D^{4/17})$,
since $L_i\sim i^{17}/17$ with increments $O(i^{16})$.
Continue by default up to $a-1$. Raise the cumulative insertion
at $a$ to $D-D_a^0$, so $D_a=D$. This is allowed since
$H_a<D$. Then resume as above.

Set $C_j^*=D-D_a^0$. For the consecutive levels $i\ge a$
with $Q_i\le C_j^*$ the cumulative insertion stays at $C_j^*$.
The first level with $Q_i>C_j^*$ uses the default estimate.
On the constant part,
\[
 D_i-D=D_i^0-D_a^0,\qquad c L_i\le Q_i\le D-D_a^0\le D .
\]
In particular $i^4=O(D^{4/17})$ uniformly in $j$, since the
lower constant in $Q_i\ge cL_i$ is fixed for the prescribed
profile. For $0<t'\le t$ and every $r>0$,
\[
 \min(1,(r/t')^3)\le (t/t')^3\min(1,(r/t)^3).
\]
Taking the infimum in the gauge formula gives
$G_{g,3}(t')\ge (t'/t)^3G_{g,3}(t)$. Consequently
\[
 \log\big(N_iG_{g,3}(e^{-D_i})\big)
 \ge 3e_jD-3(\Delta_i-\Delta_a)
 \ge 3e_jD-O(D^{4/17})\longrightarrow\infty .
\]
Thus the estimate for $\widetilde\mu/g$ from
Theorem~\ref{frequency} applies throughout this interval of
levels. On default levels use instead the estimate following
\eqref{slowtimes}. Together these prove non-$\sigma$-finiteness
for $\HH^g$, and the selected default levels do the same for
each packing measure.

On default levels $L_i/D_i\to A$, while at the modified
indices $L_a/D_a\to B$. Between them $D_i=L_i+\Delta_i+D-D_a^0$,
so $L_i/D_i\ge L_a/(L_a+D-D_a^0)-o(1)$ since $\Delta_i=o(L_i)$.
Also $D_i\ge H_i$. Hence the lower and upper limits are $B,A$.
Since $M_i=o(L_{i-1})$, we have
\[
 0\le\frac{L_i}{D_{i-1}+M_i}-\frac{L_{i-1}}{D_{i-1}}
 =\frac{M_i(D_{i-1}-L_{i-1})}{D_{i-1}(D_{i-1}+M_i)}
 \le\frac{M_i}{L_{i-1}}\longrightarrow0 .
\]
Thus \eqref{ratio} and \eqref{ratioinf} give $\omega=1-B=v$
and $\omega_-=1-A=u$, with every intermediate mixture attained.
The lower
Hausdorff bound follows from \eqref{mass} as before and the
packing bound from the gauge $r^{s_u}$. This proves
Theorem~\ref{joint}.

\begin{corollary}\label{mixedcover}
Under the hypotheses of Theorem~\ref{joint}, let $(g_j)_{j\ge1}$
be a sequence of gauges. In every such limit one can cover
$E_{u,v}$ by countably many sets each of finite Hausdorff
measure for some gauge in the list if and only if for some $m$
the gauge $g^{(m)}=\min_{j\le m}g_j$ satisfies
\[
 \overline d(g^{(m)})>s_u\quad\text{or}\quad
 \lambda_{g^{(m)},3}>3(1-v).
\]
If this holds the covering sets can be taken null for their
respective gauges. Otherwise a single example realizing both
dimensions and the specified distributions admits no such cover.
\end{corollary}
\begin{proof}
In the first case take covers of mesh tending to zero with
summable total $g^{(m)}$-cost. Assign each member to a minimizing
index. Every point is covered infinitely often for some fixed
index among the first $m$. The corresponding limsup sets
are null by the tail sums.

In the other case, for $u=0$ use $g^{(i)}$ when choosing
level $i$ in Theorem~\ref{frequency}. For $0<u<v$ use
\eqref{slow} for the whole Hausdorff list and $g^{(j)}$
for modification $j$ in the preceding proof. For $u=v$
use Theorem~\ref{every} with that list. In each case the
same probability satisfies $\widetilde\mu(\bb_r(x))=o(g_j(r))$
uniformly on its support for each fixed $j$. Every set of finite
measure for any of these gauges has outer probability zero.
\end{proof}

For instance pair the borderline gauge above with the one
obtained by replacing $f(D)$ by $3D-f(D)$. Both have
exponent zero for $d=3$, but for their minimum the exponent is at least
$3/2$, since $\max(f(D),3D-f(D))\ge3D/2$ and its slopes
are between zero and three. For $u=0$ and $v>1/2$ this gives
a null cover by the two gauges although neither alone gives
universal nullity.

\subsection{Zero mass and the cost of a forward neck}\label{zero-proof}
Fix the constants in Proposition~\ref{grid}, including $C_T$,
and use exactly the parameters of Section~\ref{match}, with arbitrary $M_i=\log m_i\ge i^{16}$.
We impose no insertions, so $P_i=0$ and $D_i=L_i+\Delta_i$.
By \eqref{ratio}, $\omega=0$ on the exceptional set. Write
\[
 \Psi_g(D)=3D+\log G_{g,3}(e^{-D})
\]
with value $-\infty$ if the infimum vanishes.

\begin{proposition}\label{zerotest}
In this family there is an example with $\HH^g(E(X))>0$
if and only if
\begin{equation}\label{excess}
 \limsup_{D\to\infty}
 \frac{\Psi_g(D)-6C_T(\log D)^2}{\log D}=+\infty .
\end{equation}
In that case one can obtain non-$\sigma$-finiteness.
The coefficient refers to the prescribed neck lengths only.
We make no optimality claim over all constructions.
\end{proposition}

\begin{proof}
First we check that one can use both sides of the scale
$S_{i+1}$ in $G_{g,3}$. At any sufficiently small diameter $r$
the address set times the torus has a cover by at most
\[
 C N_i r^{-k}\max\{1,(S_{i+1}/r)^3\}
\]
sets of diameter at most $r$. Indeed for $r\ge S_{i+1}$
use the cylinders and subdivide the torus. For $r<S_{i+1}$
choose $j\ge i+1$ with $S_{j+1}<r\le S_j$.
There are at most $(S_{i+1}/S_j)^3$ cylinders of level $j-1$
per cylinder of level $i$, since $m_h S_{h+1}\le S_h$.
Group the indices in the next grid into boxes of side
$\max(1,\lfloor r/d_j\rfloor)$ in index units. There are
at most $C(S_j/r)^3$ boxes per grid, each giving diameter
$O(r)$ by \eqref{spacing} and the cylinder diameter bound.
In both cases reduce the fixed multiple of $r$ to $r$ by
ambient doubling. No regularity of the gauge is needed.
Consequently, if $N_iG_{g,3}(S_{i+1})\to0$ then $\HH^g(E(X))=0$.
Indeed choose the quotient within $1/(iN_i)$ of its infimum.
The resulting diameters tend to zero by positivity and
monotonicity of $g$. Conversely $N_iG_{g,3}(S_{i+1})\to\infty$
suffices for non-$\sigma$-finiteness by \eqref{mass}.

Set $J_h=1+\log(1/\eps_h)$ and $J_i^*=\max_{i_0\le h\le i}J_h$.
By \eqref{onelevel}, $\Delta_i\ge2C_T(J_i^*)^2$ since $W_h$
absorbs the bounded error for large $i_0$. For $i_0\le h\le i$,
$M_he^{-J_i^*}\le M_he^{-J_h}\le h^{-128}$ by the choice of $\eps_h$.
Extend these summands by zero for $h>i$. Each tends to zero for
fixed $h$ since $J_i^*\to\infty$. Dominated convergence gives
$L_ie^{-J_i^*}\to0$. Since $D_i\sim L_i$ by \eqref{newlength},
$J_i^*-\log D_i\to\infty$. Hence
\[
 \frac{\Delta_i-2C_T(\log D_i)^2}{\log D_i}\longrightarrow+\infty .
\]
If \eqref{excess} fails,
\[
 \log(N_iG_{g,3}(S_{i+1}))=\Psi_g(D_i)-3\Delta_i\to-\infty .
\]

Suppose instead that \eqref{excess} holds. At each level $i$,
with earlier choices fixed, for $D/2\le M_i\le D$ we have
$J_i=\log D+O_i(1)$. Bound the elapsed time $D_{i-1}$ by
$\overline D_{i-1}$ from the estimate following \eqref{onelevel}.
The shortened length in Proposition~\ref{grid} and \eqref{onelevel}
then give a constant $K_i$ determined before choosing $D$ such that
\[
 D_i\le M_i+2C_T(\log D)^2+K_i\log D
\]
for all sufficiently large $D$, independently of future grids.
The term $J_i(1+|\log b_i|)/b_i$ contributes only $O_i(\log D)$.
The reverse neck of the following grid is already bounded as well.
Take $D$ arbitrarily large with
$\Psi_g(D)\ge6C_T(\log D)^2+(3K_i+4)\log D$ and set
\[
 m_i=\left\lfloor
 \exp\big(D-2C_T(\log D)^2-K_i\log D\big)\right\rfloor .
\]
Require also $D\ge e^i$ and $M_i\ge\max(i^{16},D/2)$.
Then $D_i\le D$, and by monotonicity of $G_{g,3}$,
\[
 \log(N_iG_{g,3}(S_{i+1}))\ge3M_i+\log G_{g,3}(e^{-D})
                    \ge4\log D-3 .
\]
This proves the converse.
\end{proof}

For the gauge in Theorem~\ref{zero}, extended monotonically
away from zero, $\Psi_{g_C}(D)=C(\log D)^2$ for large $D$.
Indeed $g_C(r)/r^k$ is increasing and $g_C(r)/r^p$ decreasing
near zero, so the quotient is minimized at $r=e^{-D}$ for
large $D$. Take any fixed $C>6C_T$. All neck constants are
five-dimensional. The mixed-set assertion follows from the
two splitting ranks $k$ and $p$. This proves Theorem~\ref{zero}.

\section{Rows with a prescribed topology}\label{sec:rows}

For Theorem~\ref{thm:main} and the second equality case of
Theorem~\ref{thm:bridge} we combine iterated rows \cite{HHL3,HHL}
with slowly varying links \cite{CN}. As in
\cite[Sections 1.3--1.5]{Reed}, we fix radial transition costs
before choosing the number of holes. Our five-dimensional blocks
have nonnegative Ricci curvature on each piece, matching boundary
metrics and nonnegative sums of outward second forms
(Section~\ref{sub:curv}). These estimates hold for arbitrarily
many holes. The smoothing accuracy may depend on their number.
All row parameters are independent of the grid parameters.

\subsection{The cap and the links}
\label{sub:cap}

Recall the punctured projective plane $W=D(\mathcal L)$ of
Section~\ref{sub:topology}. Perelman \cite[Section 2]{Perelman}
constructed a Ricci-positive metric on this space with round,
strictly convex boundary. Burdick \cite{Burdick} extended the
core construction to higher-dimensional projective spaces.
We choose the two warping functions explicitly to fix the
boundary scale and to obtain a function with strictly negative
Laplacian for the closing block.

Write $g_3=\sum_{i=1}^3\sigma_i^2$ for the unit round metric of
$S^3$, in the coframe dual to the standard left-invariant frame
with $[X_1,X_2]=2X_3$ and cyclic permutations. The first field is
tangent to the Hopf fibres.
\begin{lemma}\label{lem:cap}
There is a metric $h$ on $W$ inducing $g_3$ on $\partial W$, with
$\Ric_h\ge c h$ and $\II_h\ge c g_3$ for some $c>0$. There is a
smooth $w\ge0$ with $w|_{\partial W}=0$ and $-\Delta_h w\ge c$.
\end{lemma}
\begin{proof}
For a small fixed $b_0>0$ and $0\le t\le b_0$ put
\[
 U=\sin t,\quad V=\sin b_0\,\frac{1+t^2/16}{1+b_0^2/16},\qquad
 \bar h=dt^2+U^2\sigma_1^2+V^2(\sigma_2^2+\sigma_3^2).
\]
At zero the circle of period $2\pi$ closes smoothly. Indeed $U$
is odd with derivative one and $V$ is positive and even. In a local
trivialization $\sigma_1=d\varphi+\omega$ with a smooth base form
$\omega$, which gives the smooth polar extension over the disc.
More explicitly, $\sigma_2^2+\sigma_3^2$ descends to the
Hopf base. In fibre coordinates $x=t\cos\varphi$, $y=t\sin\varphi$,
we have $t^2d\varphi=x\,dy-y\,dx$ and
$(U^2-t^2)/t^4$ is smooth in $t^2$. After subtracting
$dx^2+dy^2$ from $dt^2+U^2(d\varphi+\omega)^2$, the remaining
terms are smooth and vanish on the zero section as tensors on
the normal plane.
We have $U\le V$ by comparing first derivatives and their common
terminal value. The radial, first angular and remaining two Ricci
eigenvalues are respectively
\begin{align*}
 &1-2V''/V,\qquad 1-2\cot t\,V'/V+2U^2/V^4,\\
 &-V''/V-\cot t\, V'/V-(V'/V)^2+2(2V^2-U^2)/V^4 .
\end{align*}
These are \eqref{r0}--\eqref{ri} with $(f_1,f_2,f_3)=(U,V,V)$.
The computation is local and unchanged on passing from
$S^3/Q_8$ to its Riemannian cover $S^3$ with the lifted metric.
In particular the sign changes of pairs of orbit directions
still force all mixed entries to vanish. Compare also \cite[Section 4]{CN}.
The first two entries are positive since $V''/V\le1/8$ and
$\cot t\,V'/V\le1/8$. In the last entry, $U\le V$ gives an angular contribution at
least $2/V^2$, whereas the three negative terms are uniformly
bounded as $b_0\downarrow0$. The terminal principal curvatures
are positive by the formulas for $U$ and $V$.
Take $h=\bar h/\sin^2 b_0$ and $w=b_0^2-t^2$. In particular
$-\Delta_h w=2\sin^2 b_0(1+t\cot t+2t V'/V)$.
\end{proof}

For small $a>0$ and $0<\theta<\pi/4$ let $L(a,\theta)$ consist of
\[
 d\alpha^2+a^2\sin^2\alpha\,g_3,\qquad
 \theta\le\alpha\le\pi-\theta,
\]
with a copy of $(W,(a\sin\theta)^2h)$ attached at each end by the
given boundary coordinates. Its underlying space is the double
$DW$. Its volume is
\begin{equation}\label{eq:volume}
 \mathcal V(a,\theta)=|S^3|a^3\int_\theta^{\pi-\theta}\sin^3 t\dd t
               +2(a\sin\theta)^4\vol_h(W).
\end{equation}
On the band the meridional sectional curvature is one and the
spherical sectional curvatures are at least one. On the caps the
Ricci eigenvalues are at least $c/(a\sin\theta)^2$. The sum of
the outward curvatures is bounded below by
$(c-a\cos\theta)/(a\sin\theta)$. Choose the compact interval
of small positive $a$ so that even after its later enlargement
$a<\min\{1,c,\sqrt{c/3}\}$, with $c$ from Lemma~\ref{lem:cap}.
Thus $\Ric\ge3$ in unit directions, strictly on the caps,
and the interface inequality is strict.
All comparisons below are uniform on this interval. Letters $c,C$
also denote positive bounds which may change from line to line.

\subsection{The exterior and the tube}\label{sub:the-exterior-and-the-tube}

Take a smooth positive profile $f(z)$ on an interval. On $\rho\ge f(z)$ use
\begin{equation}\label{eq:exterior}
 g=d\rho^2+A(\rho)^2dz^2+D(\rho)^2g_3.
\end{equation}
Take a smooth nondecreasing $\chi$ equal to zero up to one
and one from two onwards. For $p=3/2$ set
\begin{align}
 P=-A'&=\sum_{\nu} K_\nu\eps^2\delta_\nu^{p-1}
                 \rho^{-p}\chi(\rho/\delta_\nu),\quad A(0)=1,
                 \label{eq:A}\\
 D'&=a A^2,\qquad D(0)=0. \label{eq:D}
\end{align}
There will be at most two terms. The constants $K_\nu>0$ are fixed
before choosing $\eps>0$ small. Independently of the scales
$\delta_\nu>0$,
\[
 A_\infty=1-\eps^2\sum_\nu K_\nu\int_1^\infty t^{-p}\chi(t)\dd t,
 \quad \rho P\le \eps^2\sum_\nu K_\nu,\quad P'\ge-pP/\rho .
\]
In particular $A\ge0.99$, $D\asymp a\rho$ and $D'/D\ge0.9/\rho$.
Using the two fibre dimensions $1,3$ in
\cite[Proposition 2.5]{DU}, we obtain the Ricci eigenvalues in
the $\rho,z$ and spherical directions, respectively,
\begin{align}
 &P'/A+6PD'/(AD),\qquad P'/A+3PD'/(AD),\notag\\
 &2(1-D'^2)/D^2+3PD'/(AD).\label{eq:ricouter}
\end{align}
Indeed the sectional curvatures for the base plane, the radial
and longitudinal planes with a sphere direction, and sphere
planes are, respectively,
\[
 \frac{P'}A,\qquad \frac{2PD'}{AD},\qquad
 \frac{PD'}{AD},\qquad \frac{1-D'^2}{D^2}.
\]
The first two entries in \eqref{eq:ricouter} dominate
$c((P')_++P/\rho)$, and the last dominates $c/D^2$.
In fact, putting $Z_P=(P')_++P/\rho$, we have
\[
 \rho^2 Z_P\le C_\chi\eps^2\sum_\nu K_\nu,\qquad
 \Ric_g\ge c Z_P g .
\]
Indeed $\rho/\delta_\nu\le2$ on the support of each differentiated
cutoff and $\delta_\nu/\rho\le1$ on each active term. This also
controls $Z_P$ by $C/D^2$ in the sphere directions.

Fill the tube by a copy of the interval times $W$ with metric
\begin{equation}\label{eq:tube}
 ds^2+R(s)^2 h,\qquad W_0=\frac{ds}{dz}=(A(f)^2+f'^2)^{1/2},
 \qquad R(s(z))=D(f(z)).
\end{equation}
Here primes on $f$ refer to $z$. On the interface all functions
of $\rho$ are evaluated at $f$. The outward normal of the exterior
is $(f'A^{-1}\partial_z-A\partial_\rho)/W_0$.
Its longitudinal curvature and the second derivative of $R$ are
\begin{align}
 k_z&=\frac{Af''+P(A^2+2f'^2)}{W_0^3},\label{eq:II}\\
 R_{ss}&=\frac{D'}{W_0^4}
 \left[A^2 f''-\frac PA f'^2(A^2+2f'^2)\right].\label{eq:Rss}
\end{align}
For the second identity differentiate $D'f'/W_0$ and use
$D''=-2PD'/A$. The inner longitudinal curvature is zero. The
sum in sphere directions is at least $(c-D')/D>0$, and the
mixed boundary terms vanish. Inside, the longitudinal and vertical
directions are Ricci orthogonal. Applying Section~\ref{sub:curv}
with fibre dimension four, we find that the Ricci values on
$\partial_s$ and $e/R$ for $h$-unit $e$ are respectively
\[
 -4R_{ss}/R,\qquad (\Ric_h(e,e)-RR_{ss}-3R_s^2)/R^2 .
\]
Since $|R_s|\le 2a\eps$ when $|f'|\le\eps$, it suffices that
\begin{equation}\label{eq:conditions}
 |f'|\le\eps,\qquad f''\le0,\qquad P(f)\ge 2|f''|.
\end{equation}

Take $m\ge2$ equally spaced centres $z_j$ in $[-1/2,1/2]$ including
the endpoints, with spacing $l=1/(m-1)$. On a gap put
\[
 f(z)=\eps l F((z-z_j)/l),
\]
where $F$ is a smooth concave symmetric arch on $[0,1]$ equal
to distance to the nearer endpoint within $1/4$ of the ends.
Choose $F'$ by smoothly decreasing from $1$ to $-1$ with odd
symmetry about $1/2$. Beyond the extreme centres use the minimum
of $\eps(|z|-1/2)$ and $\eps |z|/2$, smoothing the bend near
$|z|=1$ by convolution in $|z|$ with an even probability kernel
supported in $(-1/4,1/4)$. Where the profile bends, either
$f\asymp\eps l$ and $|f''|\le C\eps/l$, or $f\asymp\eps$ and
$|f''|\le C\eps$. Choose
\[
 \delta_1=c_0\eps l,\qquad \delta_2=c_0\eps,\qquad K_1=K_2=K,
\]
with $c_0<10^{-4}$ sufficiently small, then $K$ sufficiently large.
This gives \eqref{eq:conditions}. Indeed on either bend let
$\ell=l$ or $1$, respectively. The term with $\delta=c_0\eps\ell$
has cutoff one at $f$ and contributes at least
$cKc_0^{p-1}\eps/\ell$. Thus one choice works on all gaps. Use a separate tube filling on each
component where $f>0$. At a zero of $f$ the tip is to be excised.
We choose $c_0$ small enough at the outset for the closing
profile in Section~\ref{sub:terminal}.

For $r_j=((z-z_j)^2+\rho^2)^{1/2}<\delta_1$ we have $A=1,D=a\rho$.
Extend $r_j$ over each attached fibre by its boundary value.
Polar coordinates give the exact cone over $L(a,\arctan\eps)$.
In particular, the two caps at a tip come from the fillings on
opposite sides of its centre.

\subsection{Making the child links strictly curved}\label{sub:making-the-child-links-strictly-curved}

We need strict Ricci curvature on the smooth pieces of a link
to start a transition in either radial direction. Merely decreasing
the slope towards the tip of a fixed cone would have the wrong
concavity.
\begin{lemma}\label{lem:perturb}
For fixed sufficiently small $\eps$ there is a $\mu\in(0,\eps^2]$
independent of $m$ such that each child link can be replaced by
\[
 H^-=\lambda_-^2 L(a,\arctan\eps),\qquad
 \lambda_-=(1+\mu)^{-1/2}.
\]
The change is supported in $r_j<l/8$ and preserves the Ricci and
boundary inequalities. The new cone is exact for $r_j<\delta_1$.
\end{lemma}
\begin{proof}
Suppress the subscript on $r_j$. Add $\mu\xi(r/l)dr^2$ to the
exterior, with a smooth nonincreasing cutoff equal to one
up to $1/16$ and supported in $[0,1/8)$. On the tube change only the arclength in
\eqref{eq:tube}, using the new boundary metric. Here
$f=\eps|z-z_j|$.

Where $\xi=1$ the exterior is a graph of $\sqrt\mu r$ over
\eqref{eq:exterior}. The ambient contribution to the graph Ricci
form on a vector $X$ differs from $\Ric_g(X,X)$ by
\[
 -\frac{\mu\,\Rm_g(X,\nabla r,\nabla r,X)}{1+\mu|\nabla r|_g^2}.
\]
This follows by contracting with the inverse graph metric. The
curvature operator is diagonal in the planes used for
\eqref{eq:ricouter}. The projection of $X\wedge\nabla r$ onto
$\Lambda^2 TS^3$ vanishes because $\nabla r$ has no spherical
component. Hence the purely spherical curvature of order
$D^{-2}$ does not contribute. Using $|\nabla r|_g\le A^{-1}$
on the remaining planes bounds the loss by
$C\mu((P')_++P/\rho)|X|_g^2$. The base part of
$\Hess_g r$ is the Euclidean Hessian plus $O(P)$, since the base
Christoffel symbols are $O(P)$. The spherical eigenvalue is
$(\rho/r)D'/D$ and the mixed block vanishes. Thus relative to the
graph metric the eigenvalues of the Hessian lie in
$[-CP,C/\rho]$. The second fundamental form of the graph is this
Hessian times $\sqrt\mu/(1+\mu|\nabla r|_g^2)^{1/2}$ up to sign.
The negative part of the quadratic Gauss contribution is bounded
by $C\mu P/\rho$. Indeed in a principal frame its entries are
$\kappa_j\sum_{h\ne j}\kappa_h$, and each negative product has
one factor bounded by $C\sqrt\mu P$ and the other by
$C\sqrt\mu/\rho$. The graph metric and $g$ are uniformly
equivalent. The total loss is at most $C\mu Z_P g$, absorbed by
\eqref{eq:ricouter} for small $\mu$, even where $Z_P=0$.

There is an exact sign check at the interface, including in
the cutoff annulus. Write $M=\mu\xi(r/l)$,
$x=z-z_j$ and $y=\rho-kx$ at a boundary ray of slope
$k=\pm\eps$. The exterior is on the side $y\ge0$. On $y=0$ put
$J=1+k^2$ and $\dot M=\partial_x M$. Then $k\dot M\le0$.
The base metric coefficients $E,F,G$ in the coordinates $x,y$
satisfy
\[
 E=A^2+k^2+MJ,\qquad F=k(1+M),\qquad G=1+Mk^2/J.
\]
Here $r_x^2=J$, $r_xr_y=k$ and $r_{xx}=r_{xy}=0$ on the ray.
Differentiating before restriction gives
$E_x=-2APk+J\dot M$, $E_y=-2AP+k\dot M$ and $F_x=k\dot M$.
With $\Delta=EG-F^2$, the longitudinal outward curvature equals
$\sqrt\Delta\,\Gamma^y_{xx}/E^{3/2}$, and
\begin{align*}
 \Delta\,\Gamma^y_{xx}
 &=E(F_x-E_y/2)-FE_x/2\\
 &=AP\big(A^2+2k^2+M(1+2k^2)\big)
              -\tfrac12 k\dot M(1-A^2)\ge0 .
\end{align*}
The sphere contribution is still absorbed by the cap since
$|\nabla D|\le D'\le a$. Inside use $ds=\sqrt E\,dx$. Thus
\[
 \frac{E^2R_{ss}}{D'}=
 -\frac{Pk^2}{A}(A^2+2k^2+2MJ)-\frac{Jk\dot M}{2}.
\]
This is nonpositive where $\xi=1$, and $|R_s|\le2a\eps$.
In the cutoff region the last term is nonnegative and must be
controlled by the first term.

On $l/16\le r\le l/8$ we have
$\eps/32\le \rho/l\le 1/8$ in the exterior, since $\rho\ge\eps|x|$.
The first term in \eqref{eq:A} has cutoff one and gives
\[
 lP\ \ge\ K\eps^2(c_0\eps)^{p-1}8^p=:p_\eps>0 .
\]
For the other term put $u=\rho/l$ and $v=\delta_2/l$. When the
term is active, $c_0\eps\le v\le u\le1/8$. Thus $lP$ and its
first derivative in $u$ are uniformly bounded for fixed $\eps$.
In the rescaled coordinates the coefficients $A,D/l$ have bounded
$C^2$ norms and positive lower bounds. By \eqref{eq:ricouter}
the rescaled Ricci eigenvalues are bounded below by a positive
constant depending on the fixed data. The perturbation in these
coordinates has $C^2$ norm at most $C\mu$, so this positivity
persists for $\mu$ small independently of $m$. At the interface
$l|\dot M|\le C\mu$. In the formula for $lE^2 R_{ss}/D'$ the
first term is at most $-c p_\eps\eps^2$ and the second is at most
$C\eps\mu$. We can impose $\mu\le c'\eps p_\eps$ with $Cc'\le c/2$
as well as $\mu\le\eps^2$. This gives $R_{ss}\le0$ on the
cutoff annulus with the same choice at all sites, since the
supports for distinct centres are disjoint.
In the innermost region the radial part becomes
$(1+\mu)dr^2$ on both pieces, giving the claimed link.
\end{proof}

\subsection{Restoring an exact exterior cone}
\label{sub:restore}

Set $A_*=A_\infty$, $a_*=aA_*^2$, $k=\eps/2$, and
$t=(A_*^2 z^2+\rho^2)^{1/2}$, extended over the fibres by the
boundary value. For large $t$ we have $f=k|z|$ at the interface
and $\rho\ge c\eps t$ in the exterior. In this region
\[
 P\le C\eps^2(\delta_1^{1/2}+\delta_2^{1/2})\rho^{-3/2}.
\]
On $T\le t\le 5T$, after division of lengths by $T$, $A$ tends to
$A_*$ and $D/T$ tends to $a_*\rho/T$ in $C^2$ as $T\to\infty$,
uniformly in $m$ for fixed $\eps$. Indeed, integrating
\eqref{eq:A} from $\rho$ to infinity gives
$0\le A-A_*\le C_\eps\min\{1,\rho^{-1/2}\}$, so
$0\le D-a_*\rho=a\int_0^\rho(A(u)^2-A_*^2)\,du
\le C_\eps\sqrt{\rho}$.
For fixed $\eps$, take $T$ large enough that $c\eps T\ge2\delta_2$.
On the exterior portion $\rho\ge c\eps T$, both profile cutoffs
are then one. By \eqref{eq:A} and $D'=aA^2$, for $0\le j\le2$,
\[
 |\partial_\rho^j(A-A_*)|\le C_\eps\rho^{-1/2-j},\qquad
 |\partial_\rho^j(D-a_*\rho)|\le C_\eps\rho^{1/2-j}.
\]
All constants here are independent of $m$ since $\delta_1\le\delta_2$.
The same convergence
on the inside follows from \eqref{eq:tube}. In the limit the
change of variable $z\mapsto A_*z$ gives a cone of link
$L(a_*,\arctan(k/A_*))$.

Replace $A,D$ by $A_*+\beta(t/T)(A-A_*)$ and
$a_*\rho+\beta(t/T)(D-a_*\rho)$, respectively, with smooth
$\beta$ decreasing from one to zero between $2$ and $3$.
Use the new coefficients in \eqref{eq:tube}, evaluating them
along the boundary. Denote them again by $A,D$. In the transition
they depend on both variables. To bound Ricci here, work in
$(z/T,\rho/T)$ on $1\le t/T\le5$. The cutoff and its first two
derivatives in these coordinates are bounded. Thus the errors
in $A$ and $D/T$ relative to the limiting coefficients are still
$O_\eps(T^{-1/2})$ in $C^2$. The same holds after restriction
to the two straight rays, hence for the coefficients of the
scaled tube metric in $(z/T,y)$, $y\in W$. Both limiting metrics
are uniformly positive definite in fixed charts for fixed $\eps$,
since $\rho/T\ge c\eps$ up to the rays. The coordinate formula
for Ricci and the nonnegative Ricci curvature of the limiting
cones give the lower bound $-C_\eps T^{-5/2}$ in physical unit
directions, uniformly in $m$.

For $Z=\partial_z+f'\partial_\rho$ on either ray we have
\[
 \nabla_Z Z=-AA_\rho\,\partial_\rho+
        A^{-1}(A_z+2f'A_\rho)\,\partial_z .
\]
Consequently the longitudinal outward curvature multiplied by
$W_0^3$ is
\[
 -(A^2+2k^2)A_\rho-f'A_z\ge0.
\]
Indeed $A-A_*\ge0$ and both the original profile and the cutoff
decrease with $\rho$, while $f'A_z\le0$. The spherical sum stays
positive by convergence.

Make a common conformal change by the factor $e^{-2v(t)}$. Put
$v=0$ up to $T$ and increase $v'$ smoothly and monotonically
from zero to $\eps^2/T$ on $[T,2T]$, keeping it constant through
$4T$. By Section~\ref{sub:curv}, the change of Ricci tensor
in dimension five is
\begin{equation}\label{eq:conformal}
 3\Hess v+(\Delta v)g+3(dv\otimes dv-|\nabla v|^2g).
\end{equation}
On the limiting five-dimensional cone the tensor
$3\Hess t+(\Delta t)g$ equals $(7g-3\,dt\otimes dt)/t$.
Thus, for each fixed $\eps$ and all sufficiently large $T$
independent of $m$, scaled convergence gives on $[T,4T]$
\[
 3\Hess t+(\Delta t)g\ge\frac{1}{2T}g,\qquad |\nabla t|\le2 .
\]
The terms involving $v''$ are nonnegative. The remaining
terms in \eqref{eq:conformal} are bounded below by
$(cv'/T-C(v')^2)g$. The possible cutoff loss is confined to
$2T\le t\le3T$, where $v'=\eps^2/T$ and the gain is at least
$c'\eps^2/T^2$. Fixing $\eps$ first, we may choose one $T$ to
absorb the loss for every $m$.
The exterior normal derivative of $t$ at the seam equals
$\rho(A_*^2-A^2)/(AW_0 t)\le0$. The other derivative is zero.
The conformal boundary formula
$\widehat\II=e^{-v}(\II-\partial_\nu v\,g_{\partial})$
preserves the sum inequality.

From $4T$ onwards prescribe
$(tv')'=(\eps^2/T)\psi(t/T)$ with smooth nonnegative $\psi$
equal to one near $4$ and zero from $5$ onwards.
For arclength $dx=e^{-v}dt$ the radius $t e^{-v}$ has derivative
$1-tv'$ decreasing to $\lambda_+=1-C_*\eps^2>0$, where
$C_*=4+\int_4^5\psi$. The warped product Ricci inequalities hold
since the link has Ricci eigenvalues at least three and this
derivative lies in $(0,1]$. This gives an exact outer cone with
\begin{equation}\label{eq:outerlink}
 H^+=\lambda_+^2 L(aA_*^2,\arctan(k/A_*)).
\end{equation}
Its true radius there is $t e^{-v}/\lambda_+$. We may cut at
$t=6T$, taking $T$ as large as needed independently of $m$.
Use the same initial profile of $Tv'/\eps^2$ as a function
of $t/T$ for every $m$. In particular $v(6T)$ and hence the
cut radius are independent of $m$.

\subsection{Closing the last generation}
\label{sub:terminal}

We also need a block with a single outer boundary and no holes.
Its outer link volume can be made arbitrarily close to $|S^4|a^3$
for any of the admissible $a$.
Let $f=\eps F$ where $F$ is the convolution of $|z|/2$ with a
smooth even probability density positive on $(-1,1)$ and supported
in $[-1,1]$. Take just one term in \eqref{eq:A} with
$\delta=c_0\eps$. For $|z|\le3$ we have $f\asymp\eps$ and
$P(f)\ge cK\eps$ after taking $c_0$ sufficiently small. By
\eqref{eq:Rss},
\begin{equation}\label{eq:terminal}
 R_{ss}\le C a\eps\,{\bf1}_{\{|z|\le1\}}-ca P(f) f'^2 .
\end{equation}
To handle the convex bend change the inside to
\[
 N^2ds^2+R^2h,\qquad N=1+L\eps^2\zeta(z)w(y),
\]
where $y\in W$ and $0\le\zeta\le1$ is smooth, one on $[-1,1]$
and zero for $|z|\ge2$. Since $w=0$ on the boundary, the first
fundamental forms still agree.

With $e=N^{-1}\partial_s$, the longitudinal and mixed terms are
\begin{align*}
 \Ric(e,e)&=-\frac{4R_{ss}}{N^2R}+
 \frac{4R_sN_s}{N^3R}-\frac{\Delta_h N}{NR^2},\\
 |\Ric(e,\cdot)|_{\rm fibre}&=
 \frac{3|R_s|\,|\nabla_h N|}{N^2R^2}.
\end{align*}
In a rescaled $h$-orthonormal frame the vertical block is
\[
 \frac{\Ric_h}{R^2}-\frac{\Hess_h N}{NR^2}
 -\left(\frac{R_{ss}}{N^2R}-\frac{R_s N_s}{N^3R}
          +\frac{3R_s^2}{N^2R^2}\right)\Id .
\]
For example, the mixed Christoffel symbols are
$\Gamma^s_{si}=N_i/N$, $\Gamma^j_{si}=(R_s/R)\delta_i^j$,
$\Gamma^s_{ij}=-RR_sh_{ij}/N^2$ and
$\Gamma^i_{ss}=-N(\nabla_h N)^i/R^2$, giving the displayed formulas.

On $|z|\le2$, $R\asymp a\eps$ and $|R_s|\le C a\eps$.
Keep $K\eps^2$ small and $L\eps^2\|w\|_\infty\le1$, so
$A\ge0.99$ and $1\le N\le2$. In the next bounds constants
may depend on $a,c_0$ and the fixed profiles, independently of
$L,K,\eps$. On $|z|\le1$ we have $N_s=0$ and
$-\Delta_hN\ge c L\eps^2$. On $1\le |z|\le2$ we have
$|f'|=\eps/2$, $|N_s|\le C L\eps^2$ and $-\Delta_hN\ge0$.
By \eqref{eq:terminal},
\[
 \Ric(e,e)\ge
 \begin{cases}
    c_aL-C_a & (|z|\le1),\\
    (c_aK-C_aL)\eps^2 &(1\le |z|\le2).
 \end{cases}
\]
On $|z|\le2$ the inner longitudinal boundary curvature is
$\partial_{\nu_h}N/(RN)\ge-C_a L\eps$, while the exterior
contributes at least $c_a K\eps$ by \eqref{eq:II} and convexity.
The spherical sum is unchanged and the boundary mixed terms
vanish. With $\Ric^\top$ the vertical Ricci endomorphism,
\[
 R^2\Ric^\top\ge(c-C_a(1+L)\eps^2)\Id,\qquad
 R^2|\Ric(e,\cdot)|_{\rm fibre}^2\le C_a L^2\eps^4 .
\]
Only the positive part of $R_{ss}$ needs an upper bound here.
Fix $L$ so the first longitudinal bound is at least one, then $K$
so both coefficients $c_aK-C_aL$ in the longitudinal and boundary
bounds are positive. For small $\eps$ the Schur complement
cost is at most $C'_a L^2\eps^4$, absorbed in either region.
For $|z|\ge2$ we have $N=1$ and $f''=0$. Thus
\eqref{eq:conditions} applies up to the exterior restoration,
which proceeds as in Section~\ref{sub:restore}. Formula
\eqref{eq:outerlink} gives the asserted volume limit.

\begin{proposition}\label{prop:row}
For each sufficiently small $a$ as above and each sufficiently
small $\eps>0$, the row has, for every $m\ge2$, one outer cone
boundary of true radius $B\ge10$ and $m$ inner cone boundaries
of true radius $\gamma l$, where $0<\gamma<10^{-3}$.
The links $H^+,H^-$ and the parameters $B,\gamma$ can all be
chosen independently of $m$. Both link volumes
tend to $|S^4|a^3$ as $\eps\to0$. The pieces satisfy the Ricci and
interface inequalities stated at the start of the section.
\end{proposition}
\begin{proof}
Take the inner cut, for instance, at $r_j=\delta_1/2$, whose
true radius is $\sqrt{1+\mu}\,\delta_1/2$, and use the outer
cut just described. The volume assertion follows from
\eqref{eq:volume} and $\mu\le\eps^2$.
\end{proof}

\paragraph{Uniformity in the number of children.}
For fixed $a$, first choose the cap, the profiles, $c_0$ and $K$.
The two terms of \eqref{eq:A} have the same integral after
rescaling, even if $m=2$ and their scales coincide. Thus
$A_*$ and $a_*$ depend on $a,\eps$ and the fixed data only.
For each allowed $\eps$ the lower bound $p_\eps$ for $lP$ on
the cutoff region and the rescaled $C^2$ bounds in
Lemma~\ref{lem:perturb} give one $\mu$ for every child and every
$m$. The supports are disjoint. The tail estimate of
Section~\ref{sub:restore} then gives one restoration radius $T$
for all $m$. In particular one may fix
\[
 \gamma=\tfrac12 c_0\eps\sqrt{1+\mu},\qquad
 B=6T e^{-v(6T)}/\lambda_+,\qquad H^-,H^+
\]
before $m$ is known. The unscaled spacing $l$, the inner radius
$\gamma l$ and the normal neighbourhoods available for smoothing
the whole row can depend on $m$.

\section{Smoothing and connecting the links}\label{sec:smoothing}

There are two different requirements on a smoothing. Inside a row
the available normal neighbourhood can shrink as the number of
holes increases. At a conical end the angular smoothing must
match a connection for which the ratio of end radii has already
been fixed. We first estimate the part of the Ricci tensor
concentrated at a smoothed interface. We then use this estimate
on the four-dimensional link to vary the smoothing width over
an interval of fixed length. The distinction between the jump
on a link and the jump on its cone is essential in this argument.

\subsection{Smoothing with exact angular data}\label{sub:smoothing-with-exact-angular-data}

\begin{lemma}\label{lem:smooth}
Let a compact piecewise smooth block have finitely many disjoint,
properly embedded smooth interface hypersurfaces, with matching
induced metrics and nonnegative sums of outward second forms.
Assume the metrics are smooth up to each interface and satisfy
$\Ric\ge k g$ on each piece. At any boundary components assume
there are exact conical collars with radial interfaces, and that
the interfaces meet the boundary only in these collars. There exist smooth
metrics converging to the original metric with bi-Lipschitz distortion
at most $1+Cd$ and satisfying $\Ric\ge(k-Cd)g_{\rm new}$
for all sufficiently small convolution widths $d>0$, with $C$
depending on the fixed block and cutoffs.
On smaller specified conical collars they are exact cones over
links smoothed in angular normal distance. The cutoff bands
for this smoothing can be fixed on the links in advance. We
take even cutoffs equal to one near each seam and supported
compactly inside disjoint angular normal charts.

More precisely, write $t$ for signed distance after the conformal
change to product collars used below, $\gamma_d$ for the smoothed
tangential tensor in this chart and $J$ for the difference of the
left and right traces of $\partial_t\gamma$. If $\phi_d$ is the
kernel in the proof, then in $|t|\le d$ we have
\begin{equation}\label{eq:retained}
 \Ric_{g_d}\ \ge\ (k-Cd)g_d+
  \tfrac14\phi_d(t)\big(J+\tr_{\gamma_d}(J)\,dt^2\big).
\end{equation}
Here $J$ is extended by zero in the $t$ direction. There is no
assumption on the rank of $J$.
\end{lemma}
\begin{proof}
Extend the collars slightly if needed. Choose a function $u$ smooth
on either side, with common boundary values and zero normal
derivatives along the interface, equal to $\log r$ on the desired
collars for true cone radius $r$. This is possible by cutting off
$\log r$ with a radial cutoff in each collar. Use signed Gaussian
coordinates $t,y$ for $e^{-2u}g$ based at the interface. Then
\[
 g=e^{2u}(dt^2+\gamma(t,y)),\qquad
 J=\gamma_t(0-,y)-\gamma_t(0+,y)\ge0 .
\]
Indeed $J=2e^{-u}(\II_-+\II_+)$ on tangential vectors, since
both normal derivatives of $u$ vanish. The charts are glued by
using common coordinates on the interface and the two normal
exponentials. Changes of the interface coordinates are independent
of $t$, and reversing the choice of side replaces $t$ by $-t$.
These charts define the smooth structure across the interface.
Their transitions have the form $(t,y)\mapsto(\pm t,\psi(y))$,
so the even convolution below commutes with pullback.
We compare lengths before and after smoothing by the identity map.
The continuous tensor in these charts induces the glued distance.
Indeed, paths made of finitely many one-sided arcs give one inequality.
For the other, approximate a rectifiable path in small flattened
charts by inscribed polygons. Each chord splits into at most two
one-sided segments, and comparison with the constant metric at a
chart centre costs a factor tending to one by continuity and
positive definiteness.
Here $u$ is $C^1$ because its tangential derivatives match and
its normal derivatives vanish. The tensor $\gamma$ and its pure $y$ derivatives
are continuous. Distributionally
$\gamma_{tt}=(\gamma_{tt})_{\rm reg}-J\delta_0$.
There is no singular part in the second derivatives of $u$
or the mixed derivatives of $\gamma$. On the cone the rescaled metric is the product
of the log radius line and the link. In particular $t$ there is
signed normal distance in the link.

Fix a smooth even probability kernel $\phi$ supported in $[-1,1]$,
positive in the interior and nonincreasing on $[0,1]$. Smooth $u$
and $\gamma$ separately by convolution in $t$ with
$\phi_d(t)=d^{-1}\phi(t/d)$. Blend back to the original values
by a smooth cutoff supported in the normal chart and equal to one
near $t=0$. We use even cutoffs in the normal variable, so that
the prescription also agrees on changes of side. The cutoff multiplies the difference between the
convolution and the original tensor.

We distinguish the support of the cutoff from the convolution
width $d$. In each product end use the prescribed angular cutoff
depending only on $t$. This works on the whole smaller collar
because the normal geodesics stay at fixed radius. Away from the
ends take a possibly much narrower tubular neighbourhood for
the given block. Within the product regions interpolate between
the two cutoffs with a partition in the log radius coordinate,
extending the narrower cutoff by zero. The support stays in
normal charts, and the cutoff is one on a neighbourhood of the
whole interface. In the smaller collar $u=\log r$ and the
$(\dd\log r)^2$ component are unchanged by convolution. The
result there is exactly $dr^2+r^2 H_d$ in the original radius, with $H_d$ obtained by applying
the same prescription on the link with $u=0$.
More precisely, leave a closed buffer inside each product
region between the prescribed smaller collar and the end of
the product chart. Perform the interpolation there. The wide
charts stay at fixed radius. Compactness then allows the normal
neighbourhood on the remainder to be narrowed so that it misses
the wide supports outside the buffer.
For a homothety of the entire block by a length factor $s>0$,
\[
 e^{-2(u+\log s)}s^2g=e^{-2u}g,\qquad
 s^2(dr^2+r^2 H_d)=d\bar r^2+\bar r^2 H_d,\quad \bar r=sr .
\]
The normal coordinate, angular cutoff and convolution width are
unchanged. The true radius is multiplied by $s$.

Here are explicit product neighbourhoods for the cuts in
Section~\ref{sec:rows}. Each component of $\{f>0\}$ gives one
interface, an interval times $S^3$ after cutting. Consecutive
components end at disjoint latitudes of their common child link.
The closing block has a single such interface. At a child take
$1/3<r_j/\delta_1<2/3$. On either filling ray the modified
longitudinal term is $(1+\mu)dr_j^2$ and
$R=a\sin(\arctan\eps)r_j$. On the exterior the same radial
term occurs. Thus the common radius for $u$ is
$\sqrt{1+\mu}\,r_j$. At the outer cut, including that of the
closing block, take $11/2<t_{\rm ext}/T<13/2$, where
$t_{\rm ext}$ denotes the variable $t$ of Section~\ref{sub:restore}.
Before the conformal change the filling has longitudinal term
$dt_{\rm ext}^2$ and $R=a_*\sin(\arctan(\eps/(2A_*)))t_{\rm ext}$.
After the change the common radius is $t_{\rm ext}e^{-v}/\lambda_+$.
In both products the interfaces are radial, so the two normal
derivatives of the log radius vanish. The indicated intervals
have room on both sides of the cuts within the exact cones, using
the continuation across the cut before smoothing. We may use the
fixed angular bands there and interpolate farther from the cuts.
The interior tubular radius and the convolution width may
depend on the number of holes.

For this fixed block take $d$ arbitrarily small
inside that neighbourhood. Outside $|t|\le d$ the errors through
order two are $O(d)$ by the one-sided bounds through order
three and the mean value theorem, including on the fixed
transition bands. No uniform tubular radius in the interior
of a sequence of blocks is needed.

On $|t|\le d$ compare Ricci with the convolution of the one-sided
Ricci tensors. Write $\gamma_d$ for the smoothed metric.
The singular term from $\partial_t^2\gamma$ contributes
\begin{equation}\label{eq:jump}
 \tfrac12\phi_d(t)\big(J+\tr_{\gamma_d}J\,dt^2\big).
\end{equation}
Keep the actual inverse $\gamma_d^{-1}$ in this term.
For the regular terms the coefficients depending on the metric
alone change by $O(d)$ across the averaging interval.
Write $\bar g=dt^2+\gamma$ in dimension $m$.
The conformal correction in Section~\ref{sub:curv}, with
background metric $\bar g$, has no term involving
$\gamma_{tt}$. To see all the
products of discontinuous derivatives, write $G=\gamma_t$.
Using $\Gamma^t_{ij}=-G_{ij}/2$ and
$\Gamma^j_{ti}=(\gamma^{-1}G)^j_i/2$ gives
\begin{align*}
 (\Ric_{\bar g})_{tt}
   &=-\tfrac12\tr_\gamma\gamma_{tt}
                   +\tfrac14\tr((\gamma^{-1}G)^2),\\
 (\Ric_{\bar g})_{ti}
   &=\tfrac12\big(\nabla^j G_{ji}-\partial_i\tr_\gamma G\big),\\
 (\Ric_{\bar g})_{ij}
   &=(\Ric_\gamma)_{ij}-\tfrac12(\gamma_{tt})_{ij}
     +\tfrac12(G\gamma^{-1}G)_{ij}
     -\tfrac14(\tr_\gamma G)G_{ij}.
\end{align*}
Here $\nabla$ is the slice connection. In particular the mixed
term contains a tangential derivative of $G$ and terms linear
in $G$ with continuous coefficients. The two quadratic terms
in the tangential block and the one in the normal block are
the only products of two discontinuous first derivatives.
The conformal terms are linear in $G$ with continuous coefficients
since $u$ is $C^1$. All second derivatives other than the singular
part already treated occur linearly with continuous coefficients
and are piecewise bounded.

Write $\langle\cdot\rangle_d$ for convolution and
$\alpha=\int_{t/d}^1\phi(v)\dd v$ for the weight on the negative
side. Denote the quadratic part in $G$ by $Q_d$, with
inverse fixed at $\gamma_d^{-1}(t,y)$. The regular coefficient
errors just discussed are $O(d)$ in norm. In particular, both
$du$ and the tangential first derivatives of $\gamma$ are
Lipschitz across the seam by their matching traces. Each sampled
$G$ is within $O(d)$ of its corresponding one-sided trace. The
quadratic identity for two weighted values therefore gives
\[
 Q_d(\langle G\rangle_d)-\langle Q_d(G)\rangle_d
      =-\alpha(1-\alpha)Q_d(J)+O(d).
\]
No simultaneous diagonalization of the two traces is required.
Indeed, with $G_\pm$ the traces, polarizing each quadratic
entry of $Q_d$ at $\alpha G_-+(1-\alpha)G_+$ leaves the defect
$-\alpha(1-\alpha)Q_d(G_--G_+)$. For the matrix product the two
cross terms are $G_-\gamma_d^{-1}G_+$ and
$G_+\gamma_d^{-1}G_-$, in that order. All replacements by traces
here involve bounded factors.
With $D_J=J+\tr_{\gamma_d}(J)\,dt^2$, the full covariant tensor
therefore satisfies
\begin{align*}
 \Ric_{g_d}-\langle\Ric_g^{\rm reg}\rangle_d
   &=\tfrac12\phi_d(t)D_J-\alpha(1-\alpha)Q_d(J)+E_d,\\
 |E_d|_{g_d}&\le Cd .
\end{align*}
Indeed, for a regular term linear in a bounded jet $Z$ with
coefficient $A$ depending on the continuous data above, the
error is at most $\sup_{|v|\le1}|A_d(t)-A(t-dv)|\,\sup|Z|$,
where $A_d$ uses the smoothed data. This is $O(d)$, also for
mixed entries. Such a replacement would not be justified for
the unbounded kernel in \eqref{eq:jump}.

Put $s=\tr_{\gamma_d}J$. In a
$\gamma_d$-orthonormal eigenbasis of $J$ with eigenvalues
$\lambda_j\ge0$, the tangential entries of $Q_d(J)$ are
$\lambda_j(2\lambda_j-s)/4$ and its normal entry is
$\sum_j\lambda_j^2/4$. Thus
\[
 -\tfrac{s}{4}D_J\le Q_d(J)\le\tfrac{s}{4}D_J .
\]
For $0\le t\le d$ the smaller tail is
$\alpha\le(1-t/d)\phi(t/d)$, and for $-d\le t\le0$ the same
bound holds for $1-\alpha$ with $|t|$ in place of $t$. Hence
$\alpha(1-\alpha)\le d\phi_d(t)$. This estimate continues to
hold where the kernel tends to zero at the edge of the band.
We may require $d\sup s\le1$ since the smoothed inverse is
uniformly bounded for this fixed block. Thus \eqref{eq:jump}
now yields, for the smoothed metric $g_d$ and small $d$,
\[
 \Ric_{g_d}\ge \langle\Ric_g^{\rm reg}\rangle_d
        +\tfrac14\phi_d(t) D_J-Cd\,g_d
 \ge (k-C'd)g_d+\tfrac14\phi_d(t) D_J .
\]
Here the first average uses only the ordinary one-sided tensors,
and $\langle g\rangle_d-g_d=O(d)$. The estimate also holds in
the kernel of $D_J$ and wherever its rank changes. The metric
itself changes by $O(d)$ uniformly. The constants can be chosen
uniformly on smooth compact parameter families with fixed collar
charts. For rows they may depend on the entire finite row.
\end{proof}

\begin{lemma}\label{lem:width}
Fix $H=\lambda^2 L(a,\theta)$ with $a$ as in Section~\ref{sub:cap},
$0<\lambda<1$ and $0<\theta<\pi/4$. Fix the angular cutoffs
and write $H_d$ for the smoothing. For each sufficiently small $b>0$
there exists $d_*>0$ such that whenever $0<\eta\le d_0\le d_*$
one can interpolate from $H_\eta$ to
$H_{d_0}$ in a metric
\[
 dx^2+B(x)^2H_{d(x)},\qquad 0\le x\le1,\quad B(0)=1,
\]
with nonnegative Ricci curvature and $B'$ decreasing from $1$
to $1-b$. The reverse change is possible with $B'$ decreasing
from $1+b$ to $1$. The ends have constant links and affine $B$.
In each orientation the function $B$ is independent of $\eta$.
\end{lemma}
\begin{proof}
Here we smooth the four-dimensional link in its own normal
coordinates with $u=0$. On its interfaces $J$ is positive definite
by the cap inequality in Section~\ref{sub:cap}. The radial null direction of the jump tensor on the
five-dimensional cone is absent on the link.
Consequently $D_J$ dominates a positive multiple of $H_d$ in the
kernel bands $|t|\le d$ for this fixed link. The one-sided bound is
$3/\lambda^2>3$. Applying \eqref{eq:retained} gives,
for some $\sigma,c>0$ and all small $d$,
\begin{align}
 \Ric_{H_d}&\ge(3+\sigma+c\Phi_d)H_d,\label{eq:margin}\\
 |\partial_d H_d|&\le C,\qquad
 |\partial_d^2 H_d|+|\nabla\partial_d H_d|\le C(1+\Phi_d),
 \label{eq:dder}
\end{align}
where $\Phi_d$ is the sum of the two kernels in normal coordinates
and is zero outside the collars. In \eqref{eq:dder}, differentiating
$\int\gamma(t-dv,y)\phi(v)\dd v$ twice produces a singular
contribution only from $\gamma_{tt}$. More precisely,
$\partial_d^2\gamma_d$ and $\partial_t\partial_d\gamma_d$ have
respective jump contributions
$-(t/d)^2\phi_d(t)J$ and $(t/d)\phi_d(t)J$ in the kernel band.
The regular parts and the tangential derivatives of
$\partial_d\gamma_d$ are bounded. To see both singular terms,
differentiate the integrand with arguments $t-dv$. The factors
of $\gamma_{tt}$ are $v^2$ and $-v$ respectively. Pairing
$-J\delta_0(t-dv)$ against the kernel gives exactly the two
expressions above. First spatial derivatives of $H_d$ are
uniformly bounded, so the connection adds only a bounded term.
The cutoff is independent of $d$.

Choose $-B''=b\kappa$ with $\kappa$ smooth, nonnegative, supported
in $(0,1)$, of integral one and positive on a closed middle interval.
Vary $d$ inside that interval by
$d=\eta+(d_0-\eta)\zeta^2$ with $\zeta$ a smooth monotone step from zero
to one or the reverse. Then
\[
 |d'|+|d''|+|d'|^2/d\le C d_0 .
\]
Use the slice formulas of Section~\ref{sub:curv}.
Write $S=(B'/B)\Id+F$ with $F=d'H_d^{-1}\partial_dH_d/2$.
All norms on the slice are taken in $B^2 H_d$. We have
$1\le B\le3$ and, by \eqref{eq:dder},
\begin{align*}
 |F|&\le C|d'|,\qquad
 |\nabla F|\le C|d'|(1+\Phi_d),\\
 |F'|&\le C\big(|d''|+|d'|^2(1+\Phi_d)\big)\le C d_0 .
\end{align*}
Indeed, writing $M_d=H_d^{-1}\partial_d H_d$, we have
$2F'=d''M_d+(d')^2(H_d^{-1}\partial_d^2H_d-M_d^2)$.
Now use $\Phi_d\le C/d$ and $|d'|^2/d\le4(d_0-\eta)|\zeta'|^2$.
Let $p=B'/B$. Substitution into \eqref{eq:slice} gives
\begin{align*}
 \Ric_{xx}&=-4B''/B-\tr F'-2p\tr F-\tr(F^2),\\
 \Ric_{x\cdot}&=\Div F-d_{\rm slice}\tr F,\\
 \Ric^\top&=B^{-2}\big(\Ric_{H_d}^{\sharp}-3(B')^2\Id\big)
                 -(B''/B)\Id\\
 &\quad -F'-4pF-(\tr F)(p\Id+F).
\end{align*}
Here $F'$ is the derivative in fixed slice coordinates.
In the first and last lines all the terms involving $F$ or
$F'$ are $O(d_0)$. No trace constraint on $F$ is used.
Choose $b$ so $3(1+b)^2<3+\sigma/2$.
On the closed interval supporting the change, $\kappa$ has a
positive lower bound. By \eqref{eq:margin} we obtain
\begin{align*}
 \Ric_{xx}&\ge c b-Cd_0,\qquad
 \Ric^\top\ge \big(c'(1+\Phi_d)-Cd_0\big)\Id,\\
 |\Ric_{x\cdot}|&\le C|d'|(1+\Phi_d).
\end{align*}
Choose $d_0$ small so the tangential lower bound is at least
$c'(1+\Phi_d)/2$. The mixed norm alone need not be small.
Completing the square against the tangential block costs at most
\[
 \frac{C|d'|^2(1+\Phi_d)^2}{c'(1+\Phi_d)/2}
 \le C_1\big(|d'|^2+|d'|^2/d\big)\le C_2d_0 .
\]
All constants here are independent of $\eta$. With $b$ fixed,
take $(C+C_2)d_0<cb/2$ for a positive radial remainder.
On the fixed portions use concavity and \eqref{eq:margin}.
In both orientations only $d(x)$ depends on $\eta$.
In particular the estimate takes a supremum over
$0<\eta\le d_0$ \emph{after} division by the angular lower
bound. Without the kernel term in \eqref{eq:retained}, the
square of the mixed entry would contain $|d'|^2/d^2$, which
this interpolation does not control uniformly.
Indeed $\int_0^1 |d'|/d\,dx\ge\log(d_0/\eta)$.
\end{proof}

\subsection{A connection of prescribed length ratios}\label{sub:a-connection-of-prescribed-length-ratios}

In this subsection $H_0$ is the link at the smaller radial end,
the outer boundary of the next row. The larger end has link $H_1$,
the inner boundary of the current row. The order is important.

\begin{proposition}\label{prop:connection}
Let $H_j=\lambda_j^2 L(a_j,\theta_j)$, $j=0,1$, with
$0<\lambda_j<1$ and volumes $V_0>V_1$. Suppose the $a_j$ lie in
a sufficiently small compact interval of small positive numbers and
$0<\theta_j\le\theta_* $ for a fixed sufficiently small $\theta_*>0$.
Fix the angular cutoff bands at both ends, using even cutoffs
depending only on angular normal distance as in Lemma~\ref{lem:smooth}. There are constants
$\eta_0^*,\eta_1^*>0$ and $\mathcal A>4$ such that for every
$0<\eta_j\le\eta_j^*$ and every $L>0$ there is a smooth
Ricci nonnegative connection between the two cones over
$H_{j,\eta_j}$. It contains a conical annulus of logarithmic
length $L$ with link homeomorphic to $DW$. The true end radii of
the whole connection, in increasing order, satisfy
\[
 R_{\rm out}/R_{\rm in}=\mathcal A e^L .
\]
For fixed $L$ the radial arclength divided by $R_{\rm in}$
can also be fixed independently of $\eta_0,\eta_1$.
\end{proposition}
\begin{proof}
Write $V=V_1$. First join the unscaled links along a path through
$\theta_*$, constant near both ends and near the middle. Prescribe
the volume $\mathcal V$ in \eqref{eq:volume} by smooth interpolation
between $V_0/\lambda_0^4$ and $V_1/\lambda_1^4$, taking their mean
at the middle. Choose the angle path first, nondecreasing to
$\theta_*$ and then nonincreasing. Use a monotone interpolation
of the volume between its two end values. Since
$\partial_a\mathcal V>0$ and $\mathcal V(a,0)=|S^4|a^3$, solving
for $a$ requires only a small enlargement of the original interval
when $\theta_*$ is small. All these volumes are strictly greater
than $V$. Normalizing lengths by $(V/\mathcal V)^{1/4}$ therefore
gives a strict Ricci margin above three on both pieces.

Smooth the unscaled angular family by Lemma~\ref{lem:smooth}
and then normalize its volume to $V$. Use sufficiently small
smooth width profiles, constant near the ends and middle. Use
cutoffs depending only on angular normal distance. Keep the
unscaled link fixed for a short interval at either end, so that
one can pass from the prescribed cutoff to a common narrower
one while remaining in the same normal charts.
At the endpoints use widths $\bar d_j/\lambda_j$ with the same
scaling of the cutoff bands. Here it is the angular metric
alone that is dilated. For $H=\lambda^2 L$ the normal variable
is $\tilde t=\lambda t$. The tangential tensor to be averaged is
$\lambda^2\gamma(\tilde t/\lambda)$, so
\[
 \int\lambda^2\gamma((\tilde t-dv)/\lambda)\phi(v)\dd v
   =\lambda^2\int\gamma(t-(d/\lambda)v)\phi(v)\dd v .
\]
Using the same cutoff under this identification gives
$H_d=\lambda^2 L_{d/\lambda}$ after pullback, including the
normal term. This differs from scaling a whole cone, which
preserves angular width. Since the link has dimension four,
normalization to volume $V$ therefore gives endpoint tensors
\[
  H_{j,\bar d_j}/Q_j^2,\qquad
  Q_j=(\vol H_{j,\bar d_j}/V)^{1/4},
\]
where $H_{j,d}$ means smoothing the scaled link $H_j$.
For this fixed path the angles have a positive minimum. One can
use common charts by identifying the meridians by signed distance
near the interfaces, using the fixed bundle coordinates near the
two zero sections and interpolating monotonically in the intervening
intervals. For instance, integrate a positive smooth derivative equal
to the prescribed derivatives in small end collars and adjusted
by a positive constant in the middle to give the required length.
Thus this is a smooth family on a fixed manifold with
$\Ric\ge(3+\sigma)g$, where $\sigma>0$ may depend on the two
links. More explicitly, let $m_*>1$ be the minimum of
$(\mathcal V/V)^{1/4}$ along the unsmoothed path. The minimum
of the corresponding smoothed quantity is at least $(1+m_*)/2$
for all sufficiently small widths. The unnormalized smoothed links have
a uniform Ricci lower bound $3-o(1)$ by Lemma~\ref{lem:smooth}. Thus one may fix $\sigma>0$ before
choosing the widths. This uses only convergence of the volumes,
which need not be preserved by smoothing.
In fact a common lower bound after normalization is
$(3-o(1))((1+m_*)/2)^2>3$ for small enough widths.

Take $b>0$ so small that $3(1+4b)^2<3+\sigma$,
$(1-b)(V_0/V)^{1/4}>1+4b$, and Lemma~\ref{lem:width} applies at
both ends. Decrease $\bar d_j$ as necessary to have
\[
 Q_0(1-b)>1+3b,\qquad 1<Q_1(1+b)<1+2b.
\]
This is possible since $Q_0\to(V_0/V)^{1/4}$ and $Q_1\to1$.
We take both reference widths below the thresholds of
Lemma~\ref{lem:width} and require
\[
 |\vol H_{j,d}-V_j|<(V_0-V_1)/4
 \quad(0<d\le\bar d_j,\ j=0,1).
\]
Uniform convergence on this fixed path permits these choices
however small $V_0-V_1$ may be. In particular the order of the
two volumes persists for every pair of actual widths.
Now freeze the whole smoothed path, put $\eta_j^*=\bar d_j$
and allow the actual end widths $\eta_j$ to be arbitrary in the
stated ranges. Use Lemma~\ref{lem:width} at the smaller end,
decreasing the slope
from one to $1-b$. In normalized coordinates the new slope is
$Q_0(1-b)$. Reduce it smoothly by concavity on the fixed link to
$1+3b$. For example, start the normalized coefficient at one
and decrease its derivative by the required amount over a unit
interval using a smooth step constant at both ends. Its derivative
relative to $H_{0,\bar d_0}$ is at most one, so this segment has
nonnegative Ricci curvature by \eqref{eq:margin} and \eqref{eq:slice}.
We need to finish the normalized path at slope $Q_1(1+b)$,
so the reverse width change then ends at slope one.

For completeness, the following slow deformation gives that
decrease in slope. This is the constant-volume method of
\cite[Section 2]{CN} and \cite[Lemma 5.1]{HHL}.
The normalized links form a smooth family on a closed connected
oriented manifold and their volume forms have constant integral.
Moser's theorem \cite[Theorem 2]{Moser} thus permits pullback
to a fixed volume form. We specify the flow because the
identification in Section~\ref{sub:finite} must preserve the
Hopf coordinates.
Choose the meridian charts above constant in the path parameter
$v$ on stationary intervals. Use $\tau\in[0,1]$ with distance
from either end a fixed positive multiple of the bundle radius
there. On principal orbits the normalized smoothed metric has form
\[
 u_v^2\,d\tau^2+\alpha_v^2\sigma_1^2+\beta_v^2(\sigma_2^2+\sigma_3^2).
\]
Indeed normal convolution and cutoff act separately on the two
angular coefficients, and meridian reparametrization creates no
mixed term. The volume form is $J_v(\tau)d\tau\,d\vol_{g_3}$
with $J_v=u_v\alpha_v\beta_v^2$.
The flow of the field
\[
 -\frac{\int_0^\tau\partial_v J_v(y)\dd y}{J_v(\tau)}\partial_\tau
\]
does this by the divergence formula. Near a zero section the
density is distance in a fixed smooth polar coordinate times a
positive even function. For example, write
$J_v(\tau)=\tau j_v(\tau^2)$ near zero, with $j_v$ smooth and
positive. The radial coefficient is then
\[
 -\tau\,\frac{\int_0^1 u\,(\partial_v j_v)(u^2\tau^2)\dd u}
                  {j_v(\tau^2)} .
\]
In bundle coordinates $(x,y)$ the resulting field has the form
$f_v(x^2+y^2)(x\partial_x+y\partial_y)$, so is smooth and vanishes
on the zero section. At the other end use the tail integral,
since the total volume is constant. This flow fixes the Hopf
coordinate along each open meridian. For the flow $\Psi_v$
starting at the identity, the
derivative of the pulled-back density vanishes since
$\partial_v J_v+\partial_\tau(J_v X_v^\tau)=0$, where $X_v$
is the displayed field. The pullback family is constant on the
stationary intervals, and its endpoint identifications with the
respective original normalized links are isometries.
In particular on the open set of principal orbits the map
has the form $(\tau,\xi)\mapsto(\psi_v(\tau),\xi)$ with
$\xi\in S^3$. On either zero section it is the identity on
the base $S^2$. This verifies the compatibility with the
collapses along the Hopf circles used in Section~\ref{sub:finite}.

Use $dr^2+B(r)^2G(r)$ for the pulled-back path with $t=\log r$.
On each half traverse it with a fixed smooth step in an interval
of $t$-length $T$. Split the available slope drop equally between
the two halves. For a drop $\Delta>0$ set
$-\partial_t B'=(\Delta/T)\kappa((t-t_0)/T)$, with a smooth
probability density supported in $(0,1)$ satisfying
$\kappa\ge\kappa_0>0$ on the support of the step derivative. Here $B'$ denotes the
arclength derivative. Use an independent origin of $r$ on each half, chosen
so that $B/r$ at its start equals its initial slope. Then $B/r$ stays between the final and
initial slopes by integration.
Apply the slow variation estimate of Section~\ref{sphere} to
each reparametrized half, with $W=T$ and $\psi=\kappa$.
The required margin is at least
$3+\sigma-3(1+3b)^2>0$. A common sufficiently large $T$ works
for both halves and depends only on the frozen paths and slopes.
The bound $|G^{-1}\partial_{\log r}G|\le C/T$ holds throughout.
Neither constant depends on $\eta_0,\eta_1$ or $L$.

\par\smallskip\noindent\emph{The affine ends.}
At a constant-link end write $B=p(r-r_*)$ with $p>0$.
The radius measured from the virtual vertex is $B/p$, and the
angular tensor at unit radius is $p^2G$. Replacing $(B,G)$
by $(QB,G/Q^2)$ also replaces $p$ by $Qp$, so the two data
agree in either normalization. Rescaling the whole segment
by a length factor $s$ sends $B(r)$ to $sB(r/s)$. This keeps
the slope and angular tensor fixed and multiplies $B/p$ by $s$.
In particular the links at the two changes of normalization
are exactly $(1-b)^2H_{0,\bar d_0}$ and $(1+b)^2H_{1,\bar d_1}$.
For any segment with affine ends write
\[
 F_{\rm seg}=\frac{B_{\rm end}\,p_{\rm start}}
                   {B_{\rm start}\,p_{\rm end}} .
\]
These factors multiply, since each next segment can be rescaled
to match the common true radius, and the conical germs then
agree by translation of arclength and the link isometry.
In detail, let $R_*$ be the matched radius and $\tau$ signed
arclength increasing toward the large end, zero at the junction.
On each side $B=p(R_*+\tau)$ with that side's slope $p$.
Extend the endpoint isometry constantly in $\tau$, including
when it comes from the volume-form flow above. Both metrics then
have the identical expression
\[
 d\tau^2+(R_*+\tau)^2 H_*,\qquad H_*=p^2G .
\]
Thus all derivatives match, and the identification introduces
no radial cross term. This also applies when an end is attached
to the smoothed collar of a row.
For the two width changes the factors are
$B_{\rm forward}(1)/(1-b)$ and $(1+b)B_{\rm reverse}(1)$,
both greater than two by integration of their slopes. The
fixed-link segment also has factor greater than one.

For each slow half let $r_{\rm end}=e^T r_{\rm start}$. Integrating
$(B-rB')'=-rB''$ from its initial zero value gives
\[
 F_{\rm slow}=e^T+\frac{\Delta}{p_{\rm end}}
                    \int_0^1 e^{Tv}\kappa(v)\dd v .
\]
For example, in the integral of $-rB''$ the change of variable
$r=r_{\rm start}\exp(Tv)$ contributes the factor
$r_{\rm start}\Delta\exp(Tv)\kappa(v)\,dv$. Division by
$r_{\rm start}p_{\rm end}$ gives the second term, which
measures the translation of the virtual vertex.
The two halves have the same middle link and slope at the
junction. Insert on this cone a segment of true radius ratio
$e^L$. If $F_{\rm in},F_{\rm out}$ denote the width factors,
$F_{\rm fix}$ the fixed-link factor and $F_{\rm slow}^{\pm}$
the two slow factors, the resulting identity is
\begin{equation}\label{eq:five}
 \frac{R_{\rm out}}{R_{\rm in}}
  = F_{\rm in} F_{\rm fix} F_{\rm slow}^{-}
        e^L F_{\rm slow}^{+} F_{\rm out}=\mathcal A e^L .
\end{equation}
Each width factor is greater than two, so $\mathcal A>4$.
All five factors have been fixed independently of $\eta_0,\eta_1$.
To check the arclength assertion let $F_j$ be the successive
factors including $e^L$ and let $D_j$ be
each segment's radial length divided by its initial true radius.
Matching successive radii gives exactly
\[
 \frac{\text{total radial length}}{R_{\rm in}}
       =\sum_j D_j\prod_{k<j}F_k .
\]
On a width change the initial radius is $1/p_{\rm start}$ and
$D_j=p_{\rm start}$ in the unit interval model. On the inserted
cone $D_j=e^L-1$. All other segments were fixed using only the
reference widths. Thus neither the ratios nor this sum at fixed
$L$ depend on the actual widths.
\end{proof}

\begin{remark}\label{rem:limits}
For a sequence of connections with $\lambda_j\to1$,
$V_j\to V_\infty>0$ and both end angles tending to zero, we can
take $b\to0$ and all angular smoothing distortions tending to one.
Then all the slopes and the changes of radial normalization at
the finitely many junctions tend to one. The true middle links
converge to $L(\widehat a,\theta_*)$ with
$\mathcal V(\widehat a,\theta_*)=V_\infty$.
We can also arrange $\lvert G^{-1}\partial_{\log r}G\rvert\to0$
uniformly on the slow portions by increasing $T$ separately in
each connection. None of these requirements uses the final
smoothing widths of the rows.
\end{remark}

\subsection{Removing the curvature error away from the collars}
\label{sub:positive}

We use the local conformal deformation of Aubin and Ehrlich
\cite{Aubin,Ehrlich}. For a closed sphere the deformation in
\cite[Theorem A.2]{MRS} suffices, as in \cite[Lemma 5.3]{HHL}.
Here we give a single argument for the closed approximants of
both constructions and for blocks with fixed boundary collars
and a small negative Ricci error.

\begin{lemma}\label{lem:repair}
Let $M$ be a connected compact smooth five-manifold, possibly with
boundary. In a fixed finite atlas suppose the smooth metrics
$g_d$, $d\downarrow0$, are uniformly elliptic with uniformly bounded
first derivatives. Suppose $\Ric_{g_d}\ge-Cd\,g_d$ on $M$ and
$\Ric_{g_d}\ge0$ outside a fixed compact $K\subset\operatorname{int} M$.
Suppose also that $\Ric_{g_d}\ge\kappa g_d$ on a fixed nonempty
open ball $O\Subset\operatorname{int} M$, for $\kappa>0$.
For all sufficiently small $d$ a conformal change, equal to the
identity on fixed smaller boundary collars, gives nonnegative Ricci
curvature everywhere and positive Ricci curvature on $K\cup O$.
The length distortion can be made arbitrarily close to one by
first prescribing the tolerance and then taking $d$ small.
\end{lemma}
\begin{proof}
Write $g=g_d$ and
\[
 L_g w=3\Hess_g w+(\Delta_g w)g,\qquad
 F_c(w)=L_g w-c|dw|_g^2g .
\]
We construct a single $w\in C^\infty_c(\operatorname{int}M)$
and $c,\delta>0$ such that, uniformly in $d$,
\[
 F_c(w)\ge0\quad\text{off }O,\qquad
 F_c(w)\ge\delta g\quad\text{on }K\setminus O .
\]

In a relatively compact coordinate ball of radius $R$ put
$s=|x|^2$, $h=R^2-s$ and $b=e^{-\lambda/h}$, extended by zero.
For any smaller closed concentric ball of positive radius, called
the core, one can choose $\lambda$ so that $F_{c_b}(b)>0$
on the open ball outside the core, uniformly on compact subsets,
for some $c_b>0$. Indeed
\[
 L_g b=b\lambda h^{-2}
 \left[(\lambda h^{-2}-2h^{-1})(3\,ds\otimes ds+|ds|_g^2g)
                  -L_g s\right].
\]
There $|ds|_g$ is bounded below and $L_gs$ is uniformly bounded.
Thus for large $\lambda$ the right side dominates
$c_0 b\lambda^2 h^{-4}g$, whereas
$|db|_g^2\le C b^2\lambda^2 h^{-4}$. This comparison persists
arbitrarily close to the outer edge, where all derivatives vanish.

Cover $K$ by finitely many such balls in the interior, ordered
so that each core lies in the union of $O$ and the earlier open
balls. To obtain them, join points to $O$ by interior paths,
cover each path successively by balls centred in the preceding
open region, shrink their cores, and take a finite subcover of
$K$ together with its chains. Start with $w=0$. At each step
reduce $c$ if needed so that $c\le c_b$ and use
\[
 F_{c/2}(w+ab)\ge F_c(w)+aF_c(b)\qquad(0<a\le1).
\]
The part of the new core outside $O$ is compact in the previous
positive region, where the inductive lower bound is uniform
on compact sets off $O$. It absorbs the bounded negative part
of $aF_c(b)$ for small $a$. Elsewhere off $O$ the new term is
nonnegative and is strictly positive in the new open annulus.
This proves the assertions by finite induction and compactness.

By \eqref{eq:conformal}, off $O$ and for $0<3t<c$,
\[
 \Ric_{e^{-2tw}g}\ge\Ric_g+tF_c(w).
\]
On $O$ the change is uniformly $O(t)$ because $w$ is fixed and
the first derivatives of $g$ are bounded. Choose $t>0$ small
enough for positivity there and for the desired distortion,
then $Cd<t\delta$. The support is a compact subset of the
interior independent of $d$.
\end{proof}

For each fixed row and for the closing block the hypotheses
hold for the metrics of Lemma~\ref{lem:smooth}. The signed normal
charts are fixed before $d$ is chosen. Convolving the continuous,
piecewise smooth coefficients there preserves a uniform first
derivative bound, including on the fixed cutoff bands.
On the smaller exact collars \eqref{eq:margin} gives nonnegative
Ricci curvature for small $d$, so one may take the complement
of open subcollars for the compact set in Lemma~\ref{lem:repair}.
In the next estimate $K$ denotes the coefficient in \eqref{eq:A}.
For $O$ take a small exterior
coordinate ball with $|z|<1/8$, $7/8<\rho<9/8$ and $T>2$.
It misses the child perturbations since $r_j>l/8$. Keep the
seam cutoffs away from its closure. The term with scale
$c_0\eps$ in \eqref{eq:A} gives
$P\ge K c_0^{1/2}\eps^{5/2}(9/8)^{-3/2}$ there in either block,
so \eqref{eq:ricouter} gives strict positivity on the closure. All constants here may depend on the individual block.

\section{The row limit, its local homology and its tangent cones}\label{sec:limit}

\subsection{Parameters and the finite manifolds}
\label{sub:finite}

We first work in dimension five. Choose $a_i$ strictly increasing
to a small $a_\infty>0$ in the interval of Proposition~\ref{prop:connection}.
Use the same cap, arch and tail profiles, cutoff functions in
the row construction, $c_0$ and $K$ for all ordinary rows.
This is possible by compactness of the parameter interval for
$a$ and the two rescaled bend estimates of
Section~\ref{sec:rows}. The choices of $\mu$ and $T$ in the
perturbation and exterior restoration may depend on $a_i,\eps_i$,
but are made uniformly in the number of holes.
For row $i$ use Proposition~\ref{prop:row} with $a=a_i$. Write
$V_i^\pm=\vol H_i^\pm$. By taking $\eps_i\le 2^{-i}$ sufficiently
small we get
\[
 V_{i+1}^+>V_i^-,\qquad V_i^\pm\longrightarrow
 V_\infty=|S^4|a_\infty^3.
\]
Indeed, put $v_i=|S^4|a_i^3$. Choose open intervals $J_i\ni v_i$
with $\sup J_i<\inf J_{i+1}$ and $\sup J_i<V_\infty$.
Proposition~\ref{prop:row} lets us choose $\eps_i$ with both
$V_i^+$ and $V_i^-$ in $J_i$. Keep the link angles
below $\theta_*$. Choose the closing block with $a_{\rm cl}>a_\infty$
so close to $a_\infty$ that it is still in the chosen interval,
and then take its $\eps$ small enough for the outer volume to
exceed $V_\infty$. We start in the interior of the interval and
take all $\eps$ small enough that the exterior coefficients
$aA_*^2$ lie in it as well.
Let $B_i\ge10$, $B_i\to\infty$, be the
outer radii, increasing the restoration radii as necessary.
In row units denote the radius of a hole by $\gamma_i l_i$,
where $l_i=1/(m_i-1)$ and $0<\gamma_i<10^{-3}$.

Fix cutoff bands on these links as in Lemma~\ref{lem:smooth},
using the same bands on every copy of a given link. Prepare
the connections of Proposition~\ref{prop:connection} from
$H_{i+1}^+$ out to $H_i^-$ and also those from the closing block
to $H_i^-$. Impose Remark~\ref{rem:limits} on the first sequence.
Inside each hole keep a conical annulus with link the final smoothing
of $H_i^-$, from radius $\gamma_i l_i$ down to
$e^{-2i}\gamma_i l_i$. Give the middle annulus of the connection
logarithmic length $2i+P_i$, where $P_i\ge0$ is still free.
At the outer boundary of row $i+1$ also continue its exact outer
cone outwards by logarithmic length $i+1$ before the width change.
This last collar belongs to the connection into the preceding row.
Write $\mathcal A_i$ for the constant in
Proposition~\ref{prop:connection} for this pair. In physical units
the small end of the connection is at $e^{i+1}B_{i+1}s_{i+1}$
and the large end at $e^{-2i}\gamma_i s_i l_i$. Thus the matching
condition is
\[
 e^{i+1}B_{i+1}s_{i+1}\,\mathcal A_i e^{2i+P_i}
          = e^{-2i}\gamma_i s_i l_i .
\]
The ratio of the next row's outer radius to $l_i$, in current
row units, is
\[
 \gamma_i e^{-2i}\,(\mathcal A_i e^{2i+P_i})^{-1}e^{-(i+1)}
   =\tau_i e^{-P_i},\qquad
 \tau_i=\gamma_i e^{-(5i+1)}/\mathcal A_i .
\]
Thus $\tau_i<10^{-3}\gamma_i$ even at $i=1$.
It depends on neither $m_i$ nor $m_{i+1}$, and is independent
of the actual row smoothing widths. The additional length $P_i$
will be chosen separately. The same construction with a fixed
middle length works for each closing connection.

Let $s_i$ be the multiplier of lengths in row $i$, with $s_1=1$.
Set
\begin{equation}\label{eq:scales}
 d_i=s_i l_i,\qquad
 c_i=\tau_i/B_{i+1},\qquad
 s_{i+1}=c_i e^{-P_i} d_i .
\end{equation}

\paragraph{Order of choices.}
The data in \eqref{eq:scales} separate into three stages.
First, the unscaled links and cutoff bands determine which
angular paths and curvature margins can be used. For each pair
fix its path, the two reference widths $\bar d_j$ and the slow
times of Proposition~\ref{prop:connection}. This fixes
$\mathcal A_i$ by \eqref{eq:five}, the admissible end widths
and $c_i$. For the variants in Section~\ref{sub:frequency} the
paths may depend on a prescribed finite set of thresholds.
Those tests are fixed at this first stage as well.

Second, choose the integers $m_i$ and the lengths $P_i$.
Starting with $s_1=1$, these numbers determine the row scales
and all row boundary radii by \eqref{eq:scales}. Splitting $P_i$
between two cones preserves these data. Including the two
fixed lengths $2i$, their expansion factors have product
$e^{4i+P_i}$ for every split. The intermediate matching radii
and the closing scale can depend on the split. We fix the split
before choosing any actual widths.
For a given $u\in[0,1]$, choose $m_i$ and $P_i$ by
\begin{equation}\label{eq:choice}
 L_i=\log(m_i-1)\ge i^2(1+|\log c_i|),\qquad
 P_i=\begin{cases}
 u L_i/(1-u)&u<1,\\
 i L_i&u=1 .
 \end{cases}
\end{equation}
Third, choose the actual smoothing width of each finite row.
For row $i$, let $\bar\eta_i>0$
be the minimum of the admissible end widths of its incoming,
outgoing and closing connections, omitting any absent connection.
Identical holes use identical data. For this finite row in row
units, Lemma~\ref{lem:smooth} gives a constant $C_i$ and a
positive width threshold $\delta_i^{\rm row}$ such that for
$0<\eta_i<\delta_i^{\rm row}$ the Ricci lower bound is
$-C_i\eta_i$ and the distortion is at most $1+C_i\eta_i$.
Both constants may depend on $m_i$. Apply Lemma~\ref{lem:repair}
to this row, denoting its constants by $c_i^{\rm rep}$ and
$\delta_i^{\rm rep}$. Enlarge $C_i$ to include its error
constant and decrease $\delta_i^{\rm row}$ to meet all end
curvature and deformation thresholds. First fix $t>0$ with
$3t<c_i^{\rm rep}$ so small that positivity persists on $O$
and $e^{t\|w_i\|_\infty}\le1+2^{-i-2}$. Then choose
\[
 0<\eta_i<\min(\bar\eta_i,\delta_i^{\rm row}),\qquad
 C_i\eta_i\le2^{-i-2},\qquad C_i\eta_i<t\delta_i^{\rm rep}.
\]
The resulting
smooth row metric $\tilde g_i$ has nonnegative Ricci curvature,
strictly positive on $O$, and total length distortion at most
$(1+2^{-i-2})^2\le1+2^{-i}$. The sign is preserved by the
rescaling $s_i^2\tilde g_i$. The conformal factor is identically
one near every attaching section. Thus the same distortion
bound holds on the angular metrics, by restriction to a slice
and division of lengths by its true radius. It continues to
hold throughout every exact cone extension of that end.

In the scaled collars the angular metrics are precisely
$H^\pm_{i,\eta_i}$, by Lemma~\ref{lem:smooth}. Use $\eta_i$
at the small end of the incoming connection when $i>1$, and
at the large end of both possible outgoing connections.
The same $\eta_i$ works for every copy and every truncation.
The small end of a closing connection may use its own width.
Indeed the prescribed large radius and the fixed ratio determine
the closing block's scale before its width is chosen. Apply the
same two choices to that fixed block with total distortion at
most two, retaining its exact attaching collar. Use the same
corrected closing block for all copies at a given depth.

For a fixed $i$ there are only finitely many constraints on
$\eta_i$, all with strictly positive upper bounds. Shrinking
$\eta_i$ changes only the row smoothing and the angular
interpolations at its incident ends. The functions $B$ on the
width changes are fixed by Lemma~\ref{lem:width}. Thus none of
the factors of \eqref{eq:five} requires a new choice of $m_i$
or $s_{i+1}$. Fix these choices once for all $i$. Every
truncation now has the same tensor on the common prefix before
the closing attachments. Ambient distances require the separate
estimates in Section~\ref{sub:distances}.

At depth $N$ insert a closing block into each final hole using its
connection. At the root continue the outer cone by a smooth concave
warping function whose derivative decreases from one to zero, keep
a short product cylinder and double along a slice in the cylinder.
We take the root width small enough that its smoothed link
has Ricci eigenvalues greater than three by \eqref{eq:margin}. Thus by \eqref{eq:slice} the extension has nonnegative Ricci
curvature. All end identifications are made on open collars.
Each row is connected, since every fibre meets the exterior
and an outward path there reaches the connected outer boundary.
All the attachments are connected and fill the designated
boundary components. Thus $M_N$ is a smooth, connected, closed
five-manifold with $\Ric\ge0$ and a nonempty open region of
positive Ricci curvature. Fix $p_N$ in the interior of the
common cylinder. A fixed open subset of positive volume within
intrinsic distance $1/2$ of this point in the cylinder lies in
$B_{1/2}(p_N)$ for every $N$.

\paragraph{The fixed smooth manifold.}
We identify $M_N$ for every finite depth, keeping track of the
actual attaching maps. Write $\pi:S^3=S(\mathcal L)\to S^2$ for
the Hopf map. For a compact disc $D$ with a closed marked subset
$A\subset\partial D$, put
\[
 \mathcal Q(D,A)=(D\times S^3)/{\sim},\qquad
 (x,\xi)\sim(x,\xi')\ \text{if }x\in A,\ \pi(\xi)=\pi(\xi').
\]
There are no other identifications except equality. This is a
compact Hausdorff space since the relation is closed. The same
notation for an interval gives
$W=\mathcal Q([0,1],\{0\})$ via
$(v,\xi)\mapsto(\pi(\xi),v\xi)$. Marking both endpoints gives
$DW$.

First consider a single row. Its exterior in the $(z,\rho)$
half-plane is a disc. Use the cuts $r_j=\delta_1/2$ and $t=6T$ of
Proposition~\ref{prop:row}. The region is given by
\[
 \max\left\{f(z),\max_j
  \sqrt{\big(\delta_1^2/4-(z-z_j)^2\big)_+}\right\}
 \ \le\ \rho\ \le\ \sqrt{(6T)^2-A_*^2z^2}.
\]
The graphs meet only at the two outer ends since $T$ is large
and $f(z)=k|z|$ on the tails. Since $f(z)=\eps|z-z_j|$ near each cut,
the circular arc replaces the part of the graph with
$|z-z_j|\le\delta_1/(2\sqrt{1+\eps^2})$.
These intervals are disjoint. The remaining graph consists of
$m+1$ closed arcs, retaining the endpoints of the cuts. The
closing block has just one such arc and no circular cuts.

For each remaining arc $I$ attach a rectangle $I\times[0,1]$
along $I\times\{1\}$ and mark $I\times\{0\}$. The result is
again a disc. In fact two discs glued along a proper closed
boundary arc of each form a disc, as one sees by mapping them
to half-discs with matching diameters. Applying $\mathcal Q$ now
gives exactly the filled block. We use the identity in $\xi$
on the round boundary of each $W$, and both cut functions are
constant on each attached fibre. Thus the full end fibres are
retained. Each boundary link corresponds to the closure of one
unmarked boundary arc, including at either end a rectangle side
$\{z_{\rm end}\}\times[0,1]$ over the adjacent graph endpoint.
Only the two endpoints of the full link arc are marked.

These labels work through the metric construction.
Smoothing changes the tensor on the same space. In the conical
collars the signed normal coordinates on the links keep $\xi$
fixed, since the meridian is orthogonal to the orbits on both
sides. Use the same Hopf coordinates for the two caps of each
link and order the caps along its meridian. The common charts
of Proposition~\ref{prop:connection} reparametrize this interval.
The volume-form flow there changes only the meridian parameter
and fixes its endpoints. More explicitly, let $\chi_j$ map the
common model to the original link at end $j$ and let $\Psi_j$
be the volume-form flow at that end. In normalized coordinates
the endpoint tensor is
\[
 (\chi_j\circ\Psi_j)^*(H_{j,\bar d_j}/Q_j^2).
\]
Thus the endpoint isometries supplied by these pullbacks, or
their inverses, have the form
$(u,\xi)\mapsto(h_0(u),\xi)$ with $h_0$ an interval homeomorphism.
We use precisely these isometries, extended constantly in
arclength, and the identity at the double. No condition on the
images of intermediate latitudes is needed.

Consequently each connection, including its collars, is represented
by a rectangle marked along the two sides traced by the meridian
endpoints. The root extension and cylinder have the same description.
Cutting the overlapping collars at matching slices, we glue the
discs along whole link arcs by the indicated interval maps.
Taking $\mathcal Q$ commutes with these gluings. Indeed the same
$\xi$ is identified on the interiors of the arcs and the same
Hopf circles collapse at the matched endpoints, giving a continuous
bijection from the glued compact space to the Hausdorff quotient.
One can see the topology of the base discs without any
smoothness assumption on the meridian maps. A homeomorphism
of a proper closed boundary arc onto the diameter of a half-disc
extends first around the rest of the boundary and then across
the disc by radial extension in disc coordinates. Use the same
parametrization on the two arcs to be identified. The union is
a disc, with the unused boundary arcs in their original cyclic
order on the respective sides. Removing leaves of the finite
tree one at a time proves this assertion for the entire base.
After the terminal blocks have been inserted only the root
link arc is free. Applying the same argument to the two copies
along this arc gives a disc with its entire boundary marked.

Identify this last disc with the closed unit disc $D^2$. The map
\[
 (y,\xi)\longmapsto
 \big(\pi(\xi),\sqrt{1-|y|^2}\,\xi,y\big)\in P_\star
\]
is onto and its fibres give exactly the relation defining
$\mathcal Q(D^2,\partial D^2)$. Compactness gives a homeomorphism
$M_N\cong P_\star$.

The homotopy sequence of $S^3\to P_\star\to S^2$
\cite[Theorem 4.41]{Hatcher} gives $\pi_1(P_\star)=0$.
The homeomorphism then gives $\pi_1(M_N)=0$. They are closed and
smooth, and we choose compatible orientations. By Barden's
classification \cite[Theorem 2.3 and Corollary 2.3.1]{Barden}
they are diffeomorphic. We do not need the displayed quotient
map to induce a diffeomorphism. Fix $p_\star\in P_\star$ and
choose diffeomorphisms $F_N:P_\star\to M_N$ with
$F_N(p_\star)=p_N$. Indeed one can precompose any identification
with a diffeomorphism moving $p_\star$ to the required preimage,
using flows supported in a finite chain of coordinate balls.
Pullback preserves the pointed isometry classes. We compare
distances on the original glued spaces, so the $F_N$ need not
agree on common prefixes. This argument works for every choice
of the branching numbers and lengths used below.

\subsection{Distance estimates and convergence}
\label{sub:distances}

We record uniform estimates, including for paths that leave a row.
A descendant of a hole means any point in the entire portion
attached inside its boundary, including the boundary itself.
Use the physical radii
\[
 U_i=B_i s_i,\qquad h_i=\gamma_i d_i,\qquad
 U_{i+1}=\tau_i e^{-P_i}d_i\le10^{-3}h_i,\qquad h_i\le U_i .
\]
A neck includes the collars on both sides of the connection.
Each neck separates a single subtree from the rest of the
construction. The only connection between the two halves of the
double is the fixed root cylinder. Constants below are independent
of the row, its size and the truncation depth.

First, a row has intrinsic diameter at most $C B_i s_i$. In row
units an inside point can travel along its $W$-fibre to the
interface for cost at most $C D(f)$. A conical cut at a child
removes a whole fibre whenever it removes its boundary at the
given $z$. In the exterior, increasing $\rho$ at fixed $z$ and
angle reaches the outer boundary without crossing any hole. The
cost is at most $C B_i$ since the graph perturbations are bounded
and the final conformal factor is at most one. At the outer cut
$t=6T$ the true radius is comparable to $T$ uniformly, by the
formula for $v$. The outer link has bounded diameter. These bounds
survive the prescribed small bi-Lipschitz change.

For clarity, the following bounds hold also on the closing
connections. There are a bounded number of pieces in a neck.
The slopes in each normalization have uniform positive lower
and finite upper bounds. Indeed we take $b<1/8$, and the $Q_j$
in Proposition~\ref{prop:connection} are bounded above and away
from zero since all unsmoothed volumes, including that of the
closing link, range in a compact subinterval of $(0,\infty)$.
All angular smoothings may be taken with distortion at most two.
The descriptions by a band and two caps give uniformly bounded
link diameters, unchanged by isometric pullbacks.

Measure radial arclength $y$ outwards on a neck, starting with the
true radius $a$ of its small end. For an ordinary neck $a=U_{i+1}$.
Write $B$ for the warping coefficient, keeping the normalized
link and its common middle slope throughout the inserted cone.
Use the original end normalizations on the adjoining collars.
Primes denote derivatives in physical arclength. Define
$\mathcal R=B/B'$. At a change of normalization both numerator
and denominator are multiplied by the same factor. Thus
$\mathcal R$ is continuous and equals the true radius on every
affine constant-link interval. To compare it with $y$, join the
following coefficients into a single function $\widehat B(y)$
by taking
\[
 B,\qquad B/Q_0,\qquad (Q_1/Q_0)B,
\]
before, between and after the two changes of
normalization in Proposition~\ref{prop:connection}. Indeed $B$
and $B'$ are multiplied first by $Q_0$ and later by $1/Q_1$.
The rescalings used to match the physical radii preserve the
slopes. Thus $\widehat B$ is $C^1$ and concave, with $\widehat B(a)=a$,
initial slope one and final slope $Q_1/Q_0>0$. Hence
$y\widehat B'(y)\le\widehat B(y)\le y$. For the left inequality,
integrate $\widehat B'(s)\ge\widehat B'(y)$ from $a$ to $y$ and
use $a\ge a\widehat B'(y)$. Since
$\widehat B'(y)\ge Q_1/Q_0$, we obtain
\begin{equation}\label{eq:radiuscompare}
 y\le\mathcal R(y)=\widehat B(y)/\widehat B'(y)\le (Q_0/Q_1)y,
 \qquad (Q_1/Q_0)h_i\le y_+\le h_i .
\end{equation}
In particular $B\asymp y$, the neck length is at most $h_i$,
and the true radii increase across successive affine pieces,
since $\mathcal R'=1-BB''/(B')^2\ge1$ within each piece.
A useful consequence for any two sections, including junctions, is
\begin{equation}\label{eq:logradius}
 \left|\log\frac{\mathcal R(y_2)}{\mathcal R(y_1)}
       -\log\frac{y_2}{y_1}\right|\le\log\frac{Q_0}{Q_1}.
\end{equation}
Indeed $\log(\mathcal R(y)/y)$ lies in a single interval of
this length. The error is independent of the length of the
inserted cone. On ordinary connections the right side tends
to zero by Remark~\ref{rem:limits}.
The closing block itself has diameter
at most $Ca$, since its unscaled model is fixed.

Let $\Delta_i$ bound the intrinsic diameter of the descendants
of any one level $i$ hole in a truncation of depth $N$. At
$i=N$ one can take $\Delta_N\le C h_N$ by the closing estimate.
For $i<N$ two descendants can be joined by following the neck
radially, using the next row of diameter at most $C U_{i+1}$,
and traversing at most two deeper subtrees. Thus the bounds
can be chosen to satisfy
\[
 \Delta_i\le C(h_i+U_{i+1})+2\Delta_{i+1}.
\]
Since $U_{i+1}\le10^{-3}h_i$ and
$h_{i+1}\le U_{i+1}$, the resulting series is bounded by
$C'h_i\sum_{j\ge0}(2\cdot10^{-3})^j$ uniformly in the
truncation depth. We have proved
\begin{equation}\label{eq:tail}
 \diam_{\rm intrinsic}(\text{descendants of one level }i
                  \text{ hole})\le C h_i .
\end{equation}
The same path argument works for any two points in the union
of open prefixes without closings, stopping at any finite depth
containing both points. The entire subtree starting with row $i$
has intrinsic diameter at most $C U_i$.

Extend $y$ constantly by $a$ on the inside and by $y_+$ on the
outside. This is a global $1$-Lipschitz function. Indeed its
differential has norm one in the neck, the boundary values
match, and no other attachment joins the two sides. Thus every
section $y=t$, including one in a varying part, has distance at
least $t-a$ from any point of the inner subtree. The region up to
that section has diameter at most $Ca+2(t-a)\le C't$, by returning
along radial curves to the inner subtree. On an affine conical
piece its true radius $B/B'$ is comparable to $y$. In particular
these estimates apply on every exact subannulus.

For two descendants of distinct holes in the same row with
indices differing by $v\ge1$, we have
\begin{equation}\label{eq:sep}
 c v d_i\le d(x,y)\le C v d_i .
\end{equation}
For the upper bound use \eqref{eq:tail}, go up from the equator
of each hole to $\rho=2l_i$ in row units and travel horizontally.
The profile on the intervening gaps is at most $\eps_i l_i$.
For the lower bound take a primitive in $z$ of the indicator of
the complement of the intervals
$[z_j-\gamma_i l_i,z_j+\gamma_i l_i]$. It is constant on each
hole boundary. Extend it constantly inside the respective hole.
In row units its Lipschitz constant is bounded on each original
piece because $A,W_0$ and the conformal factor have uniform
positive lower bounds and the graph addition is nonnegative.
The traces agree on the seams. Here and below a common length
bound for a continuous scalar function on the pieces passes to
the glued metric, even for infinitely many crossings. In a
flattened chart the function is locally Lipschitz by agreement
on the separating hyperplane. Its composition with an arclength
curve is locally absolutely continuous. At almost every contact
time the curve is differentiable and the time is a density
point of the contact set. Its velocity is then tangent to the
interface. Difference quotients through contact times give the
same derivative bound from the common trace, using the induced
metric. Integration gives the asserted bound, which passes to
the smoothed metric by the distortion estimate.
The values on the two holes differ by
at least $(1-2\gamma_i)vl_i$, even for paths visiting other
holes arbitrarily many times.

To handle paths that leave this row, extend $\rho$ onto a filled
fibre by its boundary value $f(z)$. The function
\[
 \min\{1,(\max\{|z|,\rho\}-1)_+\}
\]
is zero on the hole boundaries and one at the outer cut. Extend
it by these constants into the holes and beyond the cut. It is
uniformly Lipschitz in row units by the same piecewise argument
and $|f'|\le\eps_i$. Leaving the row through the outer cut costs
at least $c s_i$, which suffices since $vd_i\le s_i$. This proves
\eqref{eq:sep} for the ambient path distance.

Let $\Omega$ be the increasing union of finite open prefixes
with matching collars and without final closings. Use its path
metric and denote its completion by $X_5$. Curves on compact
time intervals in $\Omega$ lie in some finite prefix by compactness
of their images, so the preceding path bounds apply.
Interior points keep their local Riemannian metric since leaving
a relatively compact coordinate ball costs a positive distance
from its centre. The separation estimates and the $1$-Lipschitz extension of
each neck coordinate $y$ pass to the completion. No completion
point can be added at an intermediate value of $y$. Indeed,
a sequence whose $y$-values tend there eventually lies in a closed
subband in the interior of the neck, compact already in $\Omega$.
Hence a continuous path from one side to the other in $X_5$
still crosses every intermediate section. On an exact conical
subannulus the true radius is $y$ plus a constant. Clipping
this translate at the two end radii gives a global $1$-Lipschitz
function, even though $\mathcal R$ on the whole neck need not
be $1$-Lipschitz.

Each infinite choice of successive holes specifies a Cauchy
limit by \eqref{eq:tail}. This limit lies outside $\Omega$
since sufficiently late descendants avoid any fixed relatively
compact coordinate neighbourhood. Given any sequence in
$\Omega$, either a fixed compact prefix contains infinitely
many terms or the sequence eventually leaves every compact prefix.
In the latter case pass first to one side of the double and
then, by finite branching and diagonal extraction, to a subsequence
on which every finite initial choice is eventually fixed.
The tail estimate makes it Cauchy and identifies the limit with
the address so obtained. Distinct addresses on one side are separated by
\eqref{eq:sep}, and the two sides by a cylinder of fixed positive
length. Thus $X_5$ is compact and the added points are two copies
of a compact address set $F$. The completion is geodesic, since
approximate midpoints in the dense length space give actual
midpoints by compactness, followed by dyadic subdivision.
The address map is continuous for the product topology because
the diameter bound in \eqref{eq:tail} tends to zero uniformly.
It is therefore a homeomorphism onto its image by compactness.
Each side is a product of finite discrete spaces with at least
two choices per level. The cylinders are clopen and form a base,
and any one of them contains distinct addresses. Thus the two
sides together form a nonempty compact metrizable space with
a clopen base and no isolated points. By Brouwer's
characterization \cite[Theorem 7.4]{Kechris} it is a Cantor set.

For convergence set $N_i=\prod_{j\le i}m_j$. In the common closed
prefix ending at the level $i$ hole boundaries, collapse each of
these $2N_i$ components separately to one point. Denote the result
by $Q_i$ with the quotient length metric, defined by finite chains
of paths in the prefix and free jumps on each collapsed boundary.
It is compact, and the finitely many disjoint compact boundary
components are at positive pairwise distances before collapse.

Map $\Omega$ and each $M_N$, $N\ge i$, onto $Q_i$ by sending the
entire portion inside each boundary to its image point. The maps
are nonexpanding. In a path one can replace the part from the
first to the last visit to a given closed subtree by a single
free jump, with the same convention at a path endpoint inside
a subtree. Proceed on the remaining path until no excursion
remains. Conversely, in a finite near-minimizing chain in $Q_i$,
include all contacts along its arcs when recording visits to a
given boundary. They form a compact set on the finitely many
closed parameter intervals, so first and last contacts exist even
for infinitely many visits. Replace the subchain between them by
one free jump. A later deletion can only remove that jump or
leave it intact, since the boundaries are disjoint. The resulting
chain lifts with at most one connection of positive cost per
subtree, including any endpoints there.
By \eqref{eq:tail}, on either space the distance loss is at most
$2C N_i h_i$. On the infinite side the map extends continuously
to $X_5$ with the same two distance inequalities. In detail,
let $Y$ denote $M_N$ for $N\ge i$ or $X_5$, and write
$\pi_i^Y:Y\to Q_i$ for this map. For both choices,
\[
 0\le d_Y(z,w)-d_{Q_i}(\pi_i^Y z,\pi_i^Y w)\le 2C N_i h_i .
\]
The fibre product over $Q_i$ is a pointed correspondence by
surjectivity, with distortion at most $2C N_i h_i$.
Indeed the two nonnegative losses from the common quotient
distance lie in the same interval. As $l_i=1/(m_i-1)$, we have
$m_i l_i\le2$. Equations \eqref{eq:scales} and
$c_i\le10^{-3}$ imply, with $N_0=1$,
\[
 N_i s_{i+1}\le2\cdot10^{-3}N_{i-1}s_i,\qquad
 N_i h_i\le2\gamma_i N_{i-1}s_i .
\]
It follows that
\begin{equation}\label{eq:prefixlimit}
 \sup_{N\ge i}d_{\mathrm{pGH}}\big((M_N,p_N),(X_5,p)\big)
 \le C N_i h_i\le 2C\gamma_i(2\cdot10^{-3})^{i-1}\longrightarrow0 ,
\end{equation}
where $p$ is the common cylinder point. This also proves that
the closing blocks leave no further identifications in the limit.

For the strictly positive version in dimension five, apply
Lemma~\ref{lem:repair} once more on each closed $M_N$ separately,
with the constant family, $C=0$, $K=M_N$ and a positive ball
in a root row. Take length distortion at most $e^{1/N}$. By \eqref{eq:prefixlimit} and the uniform diameter bound, these metrics
have the same pointed limit. For large $N$ the old half-ball is
inside the new unit ball and its volume decreases by at most
a factor $e^{5/N}$. No common prefix is required after this
last change. In the remaining arguments we use the nonnegative
metrics before this last deformation.

\subsection{Dimension and the two types of tangent cone}
\label{sub:dimension}

With $D_i=\log(1/s_{i+1})$, equations
\eqref{eq:scales}--\eqref{eq:choice} give
\begin{equation}\label{eq:proportions}
 D_i=\sum_{j\le i}(L_j+|\log c_j|+P_j),\quad
 \frac{\log N_i}{D_i}\to 1-u,\qquad
 \frac{\sum_{j\le i}P_j}{D_i}\to u .
\end{equation}
Indeed $|\log c_j|\le L_j/j^2$. Splitting the sum at a
fixed $J$ and then sending $J$ to infinity gives
$\sum_{j\le i}|\log c_j|=o(\sum_{j\le i}L_j)$.
For $u=1$ the same argument gives $\sum L_j/\sum jL_j\to0$.
Replacing $\log(m_j-1)$ by $\log m_j$ costs at most $O(i)$.
These arguments impose no upper bound on the growth of the $L_j$.

On a fixed side, a cylinder with its first $i$ choices prescribed
has diameter
at most $C s_{i+1}$ by applying \eqref{eq:sep} in the next row
and \eqref{eq:tail} within a single hole. For $s>1-u$ we have
$N_i s_{i+1}^{s}\to0$ by \eqref{eq:proportions}. Also
$N_i s_{i+1}\to0$ even at $u=0$ by the geometric estimate above.
Thus $\dH F\le1-u$ and $\HH^1(F)=0$.
Give each choice the uniform probability independently and write
$\nu$ for the induced Borel probability on one side. For every closed
or open ball of radius $d_{i+1}\le r\le d_i$,
\begin{equation}\label{eq:mass}
 \nu(B_r(x))\le \frac{C}{N_i}\min(1,r/s_{i+1}).
\end{equation}
Indeed $d_i/d_{i-1}=c_{i-1}e^{-P_{i-1}}l_i\to0$.
By \eqref{eq:sep}, for large $i$, two addresses in the ball
cannot first diverge before level $i$, since then they would
be at least $c d_{i-1}>2r$ apart. Their level $i$ indices differ
by at most $2r/(c d_i)$, so only boundedly many cylinders occur.
Each meets at most $\min(m_{i+1},1+2r/(c d_{i+1}))$ children
intersecting the ball, with mass $1/(N_i m_{i+1})$ each.
Use $r\ge d_{i+1}$ and $m_{i+1}d_{i+1}\ge s_{i+1}$ to obtain
\eqref{eq:mass}. For $0<s<1-u$, use
$\min(1,t)\le t^s$ and $N_i s_{i+1}^s\to\infty$ to get
$\nu(B_r(x))\le C_s r^s$ at every small radius. Summing over
covers as in Section~\ref{sub:measures} proves $\dH F=1-u$.
At $u=1$ nonemptiness suffices for
the lower bound.

Fix an address. Use the child annulus and the middle annulus of
generation $i$ with respective logarithmic lengths $2i$ and
$2i+P_i$. In either annulus let $\alpha_i,\beta_i$ be its true
end radii. At scale $r_i=\sqrt{\alpha_i\beta_i}$, we have
$\alpha_i/r_i\to0$ and $\beta_i/r_i\to\infty$. The inside has
diameter at most $C\alpha_i$ by the section estimate in
Section~\ref{sub:distances}. Apply Section~\ref{sub:metric} with $\zeta=0$ to get the
full cone whenever the links converge.

On the child annuli the links tend to the spherical suspension
of the round $S^3$ of radius $a_\infty$. The two caps have diameters
tending to zero, as do the omitted ends of the suspension. Collapsing
each of these four small sets in its own space reduces the comparison
to the bands, where the metrics are bi-Lipschitz with distortion
tending to one. Thus one tangent is
\[
 Y_0=\R\times C(S^3_{a_\infty}),
\]
by ordinary polar coordinates. It is homeomorphic to $\R^5$.
The middle annuli give, by Remark~\ref{rem:limits},
\[
 Y_1=C(L(\widehat a,\theta_*)).
\]
Apply Mayer--Vietoris \cite[Section 2.2]{Hatcher} to the two
halves of $DW$, enlarged by collars. Since $W$ retracts onto
$S^2$ and its boundary is $S^3$, the relevant segment is
\[
 0=H_2(S^3;\Z)\longrightarrow \Z^2
 \longrightarrow H_2(DW;\Z)\longrightarrow H_1(S^3;\Z)=0.
\]
Thus $H_2(DW;\Z)=\Z^2$, and by Section~\ref{sub:topology}
the third local homology at the vertex of $Y_1$ is $\Z^2$. Every other point of $Y_1$
is a manifold point. This distinguishes the underlying spaces
without specifying the vertex.
The same calculation applies to every positive angle, since
the underlying link is always the double $DW$.

Take $X=X_5\times\TS^{n-5}$ with a fixed flat torus, using a point
for the zero-dimensional factor. The approximants are the same
products with $M_N$. Pullback by $F_N\times\Id$ puts all
the metrics on $P_\star\times\TS^{n-5}$ with the fixed base
point $(p_\star,z_0)$, where $z_0$ is fixed in the torus.
The approximants are complete and boundaryless, with
nonnegative Ricci tensor. Their unit balls
at $(p_N,z_0)$ contain
$B_{1/2}(p_N)\times B_{1/2}(z_0)$ of uniformly positive volume,
by the cylinder estimate in Section~\ref{sub:finite}. Product correspondences give
convergence for the square-sum distance. On each fixed ball of
a blow-up the rescaled torus is eventually Euclidean there, so
each five-dimensional tangent gives its product with $\R^{n-5}$.
Conversely, any sequence giving a product tangent has a subsequence
with convergent five-dimensional factor by volume comparison
and pointed compactness. The product formula of
Section~\ref{sub:topology} shifts the local homology at the
vertex by $n-5$. In particular, at
each address times a torus point the two blow-up sequences
give an $n$-dimensional topological manifold and a space with a
point of local homology $\Z^2$ in degree $3+(n-5)=n-2$.
The latter group vanishes everywhere in the former space.
Off the two address sets times the torus the metric is locally
smooth, so all tangents there are Euclidean. This proves the
claimed equality of the exceptional set with that product.

Howroyd's product inequalities \cite{Howroyd} bound the Hausdorff
dimension of $F\times\TS^{n-5}$ between
$\dH F+\dH\TS^{n-5}$ and $\dH F+\dim_{\mathrm P}\TS^{n-5}$.
Both bounds equal $n-4-u$ since the flat torus has both
dimensions $n-5$. We retain the direct estimates to obtain
critical nullity and the ball bounds needed for gauges.
The upper covers above, with $O(s_{i+1}^{-(n-5)})$ torus balls
per cylinder, give total cost at exponent $n-5+s$ bounded by
$C_s N_i s_{i+1}^s$. The product of $\nu$ and normalized torus
volume gives mass at most $C_s r^{n-5+s}$ on balls when
$0<s<1-u$. Consequently
\[
 \dH E(X)=n-4-u,\qquad \HH^{n-4}(E(X))=0 .
\]
For $u=1$ the lower bound follows already from one torus.
For $u=0$ this proves the dimension and measure assertions
of Theorem~\ref{thm:main}.

\paragraph{Local homology of the limit itself.}
We give the argument for all the choices of scales above. In
dimension five fix an address $x$. For each neighbourhood $U$
of $x$ we construct homomorphisms whose composite
\[
 H_3(U;\Z)\longrightarrow H_3(X_5;\Z)
     \longrightarrow \prod_{j=1}^\infty\Z
\]
is onto. The second arrow is given by a sequence of continuous
maps to $S^3$. Their supports, relative to a fixed pole, shrink
towards $x$ and avoid $x$.

At each sufficiently late generation follow the address up to
that row, then enter a hole different from its chosen one. The
resulting closed subtrees $T_j$, including their incoming necks,
are pairwise disjoint. They approach $x$ and have diameters
tending to zero by \eqref{eq:tail} and \eqref{eq:sep}. They lie
in an arbitrarily small ball about $x$ contained in $U$.
On the first row of $T_j$ select two consecutive holes.
Choose a continuous function of $z$ increasing from $-1$
to $1$ on a closed subinterval strictly inside the graph interval
between the two cuts and constant on either side. Use the same value on a whole
filling fibre. Extend by the corresponding constants over all
the child subtrees. On the incoming neck interpolate from the
trace on the outer link of the row to the constant $-1$ at
the other end, using the product coordinates. Extend by $-1$
outside $T_j$. Call the resulting function $\psi_j$.

The Hopf projection $\pi$ is continuous on $\Omega$, including
the zero sections, by the description of the attaching maps
in Section~\ref{sub:finite}. Thus
\[
 p_j=(\psi_j,\pi):\Omega\longrightarrow
       \Sigma S^2\cong S^3
\]
uses the suspension convention with the two ends collapsed
\emph{separately}. It extends continuously to $X_5$ since for
this fixed $j$ every address has a neighbourhood where the map
is constant at one pole. Indeed the finitely many child subtrees
of the chosen row have constant values and their addresses are
separated from the entering sections by the neck coordinate.
All addresses outside $T_j$ are separated from its interior
by a finite prefix. No extension of $\pi$ alone is needed.

There is a map $a_j:S^3\to T_j$ on which $p_j$ has degree one.
Start with the zero section $I\times S^2$ of the filling between
the two holes. Over each marked interval the Hopf quotient
itself identifies the image of $I\times S^3$ with $I\times S^2$.
No section of $S^3\to S^2$ is involved. At each end continue
along the corresponding marked side of the neck. This reaches one endpoint of the next
outer link, hence the zero section of an extreme filling of the
next row. Follow that section to its extreme child and repeat.
These maps agree on their end spheres because each identification
preserves $\pi$. Parametrize the concatenation by an open
interval, assigning summable lengths to the pieces on both
tails. By \eqref{eq:tail} each tail converges uniformly in the
$S^2$ parameter to one address. Collapsing the two end spheres
separately therefore gives the required map from $\Sigma S^2$.
The composite with $p_j$ preserves the sphere parameter and
changes only the suspension coordinate by an endpoint-preserving
map, so is homotopic to the identity. All $p_k a_j$ with $k\ne j$
are constant.

Apply Lemma~\ref{lem:shrinking} with $d=3$, $Z_j=S^3$
and the degree homomorphisms. The images and the closed supports
are contained in $T_j$, and $x$ is outside every $T_j$.
This gives both the stated neighbourhood surjection and
\[
 \operatorname{rank} H_3(X_5,X_5\setminus\{x\};\Z)=2^{\aleph_0}.
\]

The product formula of Section~\ref{sub:topology} now gives
the same rank in degree $n-2$ at each address paired with a torus point.

The neighbourhood surjection in degree three also persists, by taking the slice at
the given torus coordinate and composing the maps with projection.
Thus the limit is not locally contractible at any exceptional
point, and the smooth complement shows that $E(X)$ is exactly
its nonmanifold locus.
This completes the proof of Theorem~\ref{thm:main}.

\subsection{All tangents at an address}\label{sub:all}

For $0\le\theta\le\theta_*$ define $a(\theta)$ by
$\mathcal V(a(\theta),\theta)=V_\infty$. Existence and uniqueness
follow from the interval choice in
Proposition~\ref{prop:connection} and strict increase in $a$.
In particular $a(0)=a_\infty$ and $a(\theta_*)=\widehat a$.
Write $Y(\theta)=C(L(a(\theta),\theta))$ for $\theta>0$ and
$Y(0)=Y_0$, so $Y(\theta_*)=Y_1$.

\begin{proposition}[All tangent cones]\label{prop:family}
For every $x\in E(X)$ in the construction of
Section~\ref{sub:finite},
\begin{equation}\label{eq:all}
 \operatorname{Tan}(X,x)=
 \{Y(\theta)\times\R^{n-5}:0\le\theta\le\theta_*\}.
\end{equation}
The family is continuous in pointed GH distance and its members
are pairwise nonisometric. At $\theta=0$ the cone is homeomorphic
to $\R^n$ and has rank $n-4$. For $\theta>0$ its rank is $n-5$
and its nonmanifold locus is precisely the vertex times
$\R^{n-5}$. For each fixed $\theta$ a single sequence of scales
realizes the indicated cone uniformly over $E(X)$ on every
bounded ball.
\end{proposition}

We first give the comparison used in the proof. In dimension
five write $I_i=[h_i,U_i]=[\gamma_i d_i,B_i s_i]$ and call
$(U_{i+1},h_i)$ the $i$th gap.

\begin{lemma}[Comparison on a row]\label{lem:rowcompare}
Fix $R,K\ge1$. Write $d_r=r^{-1}d_{X_5}$ and let $o$ be the
origin of $Y_0$. For all sufficiently large $i$, every address
$p$ and every $h_i/K\le r\le K U_i$ satisfy
\[
 d_{\mathrm{pGH}}\big((\bb_R^{d_r}(p),p),(\bb_R^{Y_0}(o),o)\big)
 \le C_{R,K}\big(|a_i-a_\infty|+2^{-i}\big).
\]
Both balls carry their ambient distances. For the background data
of Section~\ref{sub:finite} and the smoothing widths chosen there, the constant
and the threshold for $i$ are independent of the numbers of holes
and the extra lengths $P_i$. In particular
the rescalings converge uniformly in this range to $Y_0$ in the
pointed GH sense.
\end{lemma}
\begin{proof}
We first compare with $Y_{0,i}=\R\times C(S^3_{a_i})$, using
$d_*$ for its distance and $o$ for its origin as well. Put
$E_i=2^{-i}$ and $L=40(R+1)$. All implicit constants may depend
on $R,K$ and the fixed background data.
The key is to control the total axial distance lost through
the holes. A pointwise right inverse will then give a
correspondence of closed balls.

\emph{Axial coordinates.}
In the generation $i$ row selected by the address $p$, let
$z_j$ be the centre of its chosen hole. Include the outer collar of
logarithmic length $i$ and continue each inner collar down to
true radius $e^{-i}h_i$. Use the original cone coordinates on
these extensions. The comparison with the smoothed metric by the
identity map has bi-Lipschitz constant at most $1+2^{-i}$ on the row by
the combined distortion bound in Section~\ref{sub:finite}. Restriction to a conical
section and division by its true radius give the same bound for
the links, hence for the entire constant-link extensions. The
width itself may depend on the number of holes.

In rescaled units put
\[
 Z=\frac{s_i(z-z_j)}{r},\qquad H=\frac{s_i\rho}{r},\qquad
 \Delta=\frac{d_i}{r},\qquad \alpha=e^{-i}\gamma_i,\qquad
 \delta=\alpha\Delta .
\]
The centres are consecutive multiples of $\Delta$ including zero.
The remaining holes have true radius $\delta$ and coordinate
radius $\delta/\sqrt{1+\mu_i}\le\delta$ in $(Z,H)$.
The portion inside each has diameter $O(\delta)$ by the section
estimate of Section~\ref{sub:distances}. We have $2\delta<\Delta$ and
\begin{equation}\label{eq:smallholes}
 \delta(1+r/d_i)=\delta+\alpha\le e^{-i}(K+\gamma_i).
\end{equation}
Extend $H$ over each filling by its boundary value, at most
$\eps_i |Z|$ since $f(z_j)=0$ and $|f'|\le\eps_i$.
Inside each remaining hole assign its centre coordinate and
height zero, keeping the original coordinates on the boundary.

Let $\Psi(Z)$ be the integral from zero to $Z$ of the indicator
of the complement of the intervals of half-width $\delta$ about
the centres. This nondecreasing $1$-Lipschitz function satisfies
\[
 |\Psi(Z)-Z|\le\delta+2\alpha|Z| .
\]
Indeed, extending the centres to the whole lattice can only
increase the deleted length. Each full period deletes $2\delta$.
A remainder $t\in[0,\Delta)$ starting at a centre deletes at most
$\delta$ if $t\le\Delta-\delta$, and otherwise at most
$2\delta\le\delta+2\alpha t$. This proves the estimate on both
sides of zero. On $|Z|\le L$ the error is $O(E_i)$ by
\eqref{eq:smallholes}, regardless of how many intervals occur.

\emph{Confinement of short paths.}
Continue $v$ on the outer collar by its affine formula in
$\log t$. There $v=O((1+i)\eps_i^2)=O(E_i)$. On the exterior,
\eqref{eq:A}--\eqref{eq:D} give $A=1+O(\eps_i^2)$ and
$D/\rho=a_i+O(\eps_i^2)$ uniformly in the cutoff scales, by
integration. The outer interpolation preserves these bounds.
At most one graph perturbation is present at any point, of
relative size $O(\mu_i)$. Since $\mu_i\le\eps_i^2$,
$\eps_i\le E_i$ and $\inf_i a_i>0$, exterior lengths, including
the smoothing, are comparable within a factor $1+CE_i$ to
lengths for
\[
 dZ^2+dH^2+a_i^2H^2g_3 .
\]
On the fillings, $Z$ and $H$ have Lipschitz bounds $1+CE_i$
and $C\eps_i$, respectively, by \eqref{eq:tube} and the same
metric changes.

Although the assigned coordinates may jump at a hole boundary,
$\Psi(Z)$ and $(H-2\delta)_+$ have constant matching traces
there. Indeed the full cut, including its two caps, satisfies
$|Z-Z_k|\le\delta$ and $H\le\delta$ for its centre $Z_k$, since
the cut radius is constant on each filling fibre. Both traces
are therefore $(\Psi(Z_k),0)$ as a pair.
The functions vanish at $p$ and have Lipschitz bound $1+CE_i$
along paths throughout the extended row with its subtrees.
Indeed the piecewise bounds glue as in \eqref{eq:sep}, even for
infinitely many crossings. In each remaining subtree's interior
the functions are locally constant, including at completion points.

The outer collar runs from $U_i$ to $e^i U_i$ at the small
end of the preceding neck. By the clipped arclength function
of Section~\ref{sub:distances}, every path from $p$ leaving the extended row
with its subtrees has rescaled length at least
\[
 (e^i-1)U_i/r\ge (e^i-1)/K .
\]
Thus for large $i$ any path from $p$ of length at most
$10(R+1)$ stays in this region. Along it we have
\[
 |Z|\le\frac{20(R+1)+\delta}{1-2\alpha},\qquad
 H\le20(R+1)+2\delta
\]
by the two scalar bounds and the estimate for $\Psi$. Both
bounds are strictly below $L$. This confines every minimizing
geodesic between points of $\bb_{R+1}^{d_r}(p)$ to the box
$|Z|,H\le L$, since prepending a geodesic from $p$ gives
total length at most $3(R+1)$.

\emph{Comparison of distances.}
The outer cut does not remove any part of the coordinate box.
Indeed, there $t\le\tfrac12+2Lr/s_i\le\tfrac12+2LKB_i=O(T)$
since $B_i\asymp T$, while the cut is at $t=6Te^{i/\lambda_+}$.
Put $w=4\delta+2\eps_i L=O(E_i)$. Every coordinate point in
the box with $H\ge w$ is available in the exterior, above all
fillings and holes. On the box define
\[
 \Pi(Z,H,\xi)=\big(\Psi(Z),(H-w)_+,\xi\big)\in Y_{0,i}.
\]
At zero output height ignore the angle $\xi\in S^3$. This
defines $\Pi$ on the fillings and remaining subtrees as well.
It is continuous by the matching traces and the collapse of the
angular factor at height zero, and $\Pi p=o$.

Above $w$ this map is nonexpanding for the exterior model
metric. It contracts the axial and angular speeds and preserves
the radial speed. The low region $\{H\le w\}$ is the closed
sublevel set $\{(H-2\delta)_+\le w-2\delta\}$. If a minimizing
geodesic meets it, use the high region estimate before the first
and after the last contact. The two contact images lie on the
axis, so their distance is the absolute change in $\Psi$,
controlled by the length of the intervening segment with a
single factor $1+CE_i$. This includes endpoints in the low
region and arbitrary repeated visits to the holes. Thus for
$x,x'\in\bb_{R+1}^{d_r}(p)$,
\[
 d_*(\Pi x,\Pi x')\le(1+CE_i)d_r(x,x').
\]

Conversely, join the images by a product geodesic with round
angular variation at most $\pi$. For positive endpoint heights,
take a shortest round arc of length $\vartheta\le\pi$ and develop
the sector of angle $a_i\vartheta<\pi$. Its straight chord is
minimizing by the cone distance formula and traverses the angle
monotonically. With an endpoint on the axis take constant angle.
Raise this geodesic by sending $(U,h,\xi)$ to the exterior
coordinates $(Z,H,\xi)=(U,h+w,\xi)$. This gives a continuous
comparison path. Its axial coordinate
in absolute value and its height before raising are at most
$2(R+1)$, by the forward bound for the endpoints and convexity
of the norm along the chord. Hence it stays in the box after
raising. By the triangle inequality for the speed vector, the
increase in model length is at most
\[
 a_i w\int |\dot\xi|_{g_3}\le \pi a_i w .
\]

At a high endpoint ($H>w$) we need only move horizontally by
$|Z-\Psi(Z)|$. At a low endpoint first reach height $w$ at
the assigned $Z$. In a filling, go to the interface along
the fibre at cost $O(\eps_i L)$, also on a boundary cap since
the cut radius is constant along each fibre. From inside a
remaining subtree go to its equator at the assigned centre and
$H=\delta/\sqrt{1+\mu_i}$ at cost $O(\delta)$ by Section~\ref{sub:distances}.
In the exterior increase $H$ at fixed $Z$ and angle. This
cannot enter a hole since the squared coordinate distance to
each centre is nondecreasing. At height $w$ adjust the angle
at cost $O(w)$ and move horizontally by $|Z-\Psi(Z)|$.
These two endpoint connections cost $O(E_i)$ in total. Applying
the exterior length comparison to the raised path gives
\[
 d_r(x,x')\le(1+CE_i)d_*(\Pi x,\Pi x')+CE_i .
\]
Together the two inequalities yield, for a common $\zeta_i=CE_i$,
\[
 |d_r(x,x')-d_*(\Pi x,\Pi x')|\le\zeta_i
 \qquad (x,x'\in\bb_{R+1}^{d_r}(p)).
\]

\emph{A pointwise right inverse and closed balls.}
For $y=(U,h,\xi)\in\bb_R^{d_*}(o)$ choose $Z_U$ with
$\Psi(Z_U)=U$. Indeed $\Psi$ is continuous and its values at
$\pm L$ bracket $[-R,R]$. The axial estimate gives
\[
 |Z_U|\le\frac{R+\delta}{1-2\alpha},\qquad
 |Z_U-U|\le\frac{\delta+2\alpha R}{1-2\alpha}=O(E_i).
\]
Then $S y=(Z_U,h+w,\xi)$ lies in the exterior box and
$\Pi S y=y$, with any fixed angle chosen on the axis. The
selection may jump across flat intervals of $\Psi$. We use
$S$ only on individual points.

To locate $S y$ directly, go from $p$ to the equator of the
selected hole at $Z=0$ with the desired angle, rise to $w$,
then follow $(tZ_U,w+th,\xi)$ for $0\le t\le1$. This gives
\[
 d_r(p,S y)\le C\delta+(1+CE_i)
       \big(w+\sqrt{Z_U^2+h^2}\big)\le R+CE_i<R+1 .
\]
Thus the pairs
\[
 (x,\Pi x)\quad(x\in\bb_R^{d_r}(p)),\qquad
 (S y,y)\quad(y\in\bb_R^{d_*}(o))
\]
all belong to the graph of $\Pi$ on the enlarged ball. Their
distortion is at most $\zeta_i$. Comparison with the pair $(p,o)$
shows that at most one entry of each pair needs shortening to
radius $R$, by at most $\zeta_i$ along an ambient minimizing
geodesic. The prescribed $x$ and $y$ entries remain fixed, so
both closed balls are covered. The resulting pointed
correspondence has distortion at most $3\zeta_i$, a bound
preserved on taking its closure.

Finally, $Y_{0,i}$ and $Y_0$ have the same origin-centred
balls in these coordinates, since the radius is $\sqrt{U^2+h^2}$.
Their angular length coefficients differ by the factor
$a_i/a_\infty$, bounded away from zero. Hence the identity
correspondence on the $R$-balls has distortion at most
$C_R|a_i-a_\infty|$. Combining the comparisons proves the claim.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:family}]
By the product convergence of Section~\ref{sub:dimension} it
suffices first to classify the limits in dimension five.
To classify a given tangent, start with a sequence of radii
decreasing to zero that realizes it. If for some fixed $K$ a
subsequence lies in the enlarged intervals $[h_i/K,KU_i]$,
Lemma~\ref{lem:rowcompare} identifies the tangent. Otherwise the
radii eventually lie in the gaps $(U_{i+1},h_i)$. Boundedness
of either $h_i/r$ or $r/U_{i+1}$ on a subsequence would put us
in an enlarged interval of generation $i$ or $i+1$. Thus
\[
 \frac r{\gamma_i d_i}\to0,\qquad
 \frac r{B_{i+1}s_{i+1}}\to\infty .
\]
Use the neck coordinate $y$ of Section~\ref{sub:distances} starting at
$a=U_{i+1}$. For these necks $Q_0/Q_1\to1$ by the choice of reference
widths and convergence of the end volumes. Equations
\eqref{eq:radiuscompare}--\eqref{eq:logradius} give
$\mathcal R(y)/y=1+o(1)$ uniformly and $y_+/h_i\to1$ even if
$P_i$ grows arbitrarily fast. Also $B/y=B'\mathcal R/y=1+o(1)$ in each
normalization, since all slopes tend uniformly to one by
Remark~\ref{rem:limits}.
For fixed $0<c<1<C$ the interval $[cr,Cr]$ lies inside this
neck for all large $i$.

Use the junction isometries, independent of the radial variable,
to identify the cross-sections over this interval. For the slice
metric $g_y$ consider $K_i(y)=y^{-2}g_y$. This tensor agrees
across a junction even when the normalization of $B$ changes.
On a slow part the local radial variable $\tilde r$ in physical
units satisfies $B/\tilde r\asymp1$ by construction, hence
$\tilde r\asymp y$. On the portion under consideration,
$\log(\tilde r_{\rm end}/\tilde r_{\rm start})\le
\log(C/c)+O(1)$, with constants independent of the generation.
Integrating the relative derivative estimate in
Remark~\ref{rem:limits} and using $B/y=1+o(1)$ gives distortion
$1+o(1)$ between any two such $K_i(y)$ on the piece. On a width
change compare both angular metrics with the same unsmoothed
link in its fixed charts, uniformly for all widths up to the
reference width. The other pieces have constant angular metric.
To spell out the uniformity, take $\delta_i$ to bound
$|\log(B/y)|$, the logarithms of all the angular smoothing
distortions at this generation, and the relative speeds on
both slow parts. By Remark~\ref{rem:limits} these bounds can
be taken to tend to zero. Each slow part contributes at most
$C_0\delta_i(1+\log(C/c))$ to the logarithm of the distortion
on the chosen interval. On each width change comparing the
squared norms first to the unsmoothed link and then back costs
at most $4\delta_i$ in the logarithm, in addition to the
$O(\delta_i)$ from the factors $(B/y)^2$. There are at
most a fixed number of pieces, regardless of the two final
widths and $P_i$. Extending each junction isometry constantly
in the radial variable gives a single trivialization without
radial cross terms. In that trivialization we obtain
\[
 e^{-C_{c,C}\delta_i}\big(dy^2+y^2K_i(r)\big)
   \ \le\ dy^2+g_y\ \le\
 e^{C_{c,C}\delta_i}\big(dy^2+y^2K_i(r)\big)
 \quad(cr\le y\le Cr).
\]
The comparison includes moving junctions and a centre $r$ on
a junction.

After a subsequence the angle of the frozen link tends to
$\theta\in[0,\theta_*]$. We use the angle of the underlying
unsmoothed link, with the end angle throughout a width change.
At a junction the two descriptions give the same angle.
By \eqref{eq:volume}, the unscaled volumes along each unsmoothed
path lie between $V_0/\lambda_0^4$ and $V_1/\lambda_1^4$.
Both endpoint values tend to $V_\infty$, so convergence is
uniform along the path. The smoothing changes
these volumes by $o(1)$ uniformly, by the distortion bound. The
normalizing factors tend to one, and the smoothing distortions
tend to one. Thus $K_i(r)$ converges in GH distance to the
suspension at $\theta=0$ by the cap comparison, and otherwise
to $L(a(\theta),\theta)$ with the parameter defined above.
Indeed all underlying parameters $a$ stay in a fixed compact
interval. Any accumulation value solves the same volume equation
at $\theta$, and strict increase of $\mathcal V$ in $a$ gives
uniqueness. The pullbacks used to fix volume forms do not affect
this comparison of individual slices.
At $cr$ the whole inner region has diameter at most $C_0 cr$,
and reaching $Cr$ from the address costs at least $Cr-a$, with
$a=o(r)$. For each fixed ball radius $L$ use $C>10(L+1)$.
Section~\ref{sub:metric} gives error at most $C_L c+o(1)$ on rescaled
balls for fixed $c,C$. Letting $c$ decrease to zero gives the
corresponding pointed cone. For $\theta>0$ the vertex is the
unique nonmanifold point, which excludes a line factor.

This proves the inclusion from left to right in \eqref{eq:all}
in dimension five.
To see attainment, every fixed interior angle is crossed by the
slow part of every sufficiently late connection. At a section
where it is crossed use $y$ as the rescaling radius.
The two retained collars imply $y\ge e^{i+1}U_{i+1}$
and $y\le (1+o(1)) e^{-2i}h_i$ at these sections, by
the exact inner collar and $B/y=1+o(1)$ at the outer junction.
These bounds place the chosen radii in the deep gaps. The preceding
comparison gives the indicated cone. The two endpoints were
obtained already.
All comparison constants are independent of the address. For
each fixed $\theta$ the same sequence of rescalings thus converges
uniformly over the two copies of $F$ on every bounded ball.

The family is continuous by the cap comparison at zero.
Near a positive angle use the same charts across the seams as
in Proposition~\ref{prop:connection}. The two one-sided metrics
vary uniformly up to their common traces and are uniformly
positive definite there, giving bi-Lipschitz convergence. Its
members are pairwise nonisometric. A pointed cone isometry preserves
the intrinsic length metric on the unit sphere, which is the link
metric by the cone distance formula at small separations.
On a positive-angle link the open band has least Ricci eigenvalue
three everywhere. On the cap interiors this eigenvalue is strictly
larger, by the choice of the interval of small $a$. The image of
the band cannot meet a cap interior, since a local distance
isometry of smooth Riemannian open pieces is smooth in squared
distance coordinates and preserves Ricci eigenvalues. Nor can
the image meet a seam, since it is open and every neighbourhood
of a seam meets a cap interior. Applying this also to the inverse
shows that the bands correspond.
The supremum in the band of the distance to its complement is
$\pi/2-\theta$. This recovers the angle.

In dimension $n$ the product with $\R^{n-5}$ gives exactly
\eqref{eq:all}. For a positive angle the nonmanifold locus is
exactly the copy of $\R^{n-5}$ through the vertex, and the fibre
of nearest-point projection onto it recovers the five-dimensional
cone. For $Y_0\times\R^{n-5}$ the locus of points without a Euclidean
tangent is precisely the axis $\R^{n-4}$, since $a_\infty<1$.
At each axis point translations and dilations identify every
blow-up with the same product, of unit volume ratio $a_\infty^3$
by the polar volume element. Off the axis the product is smooth.
Translations of a point in either invariant locus by a Euclidean
splitting factor stay in that locus and embed the factor isometrically.
Hence the splitting ranks are exactly $n-5$ for positive angles and
$n-4$ at zero. In particular $\ell=q$ on $E(X)$.
The scale sequences are common to all addresses because the
row data, link paths and radial lengths are the same at every
site of a given generation. For fixed positive angle the
volume equation forces the same limit along every subsequence.
The torus contributes a Euclidean factor uniformly in its base
point, which proves the last assertion in dimension $n$.
\end{proof}

\section{Frequency profiles and critical gauges for rows}\label{sec:rowfreq}
Here $q=n-4$. We use the tests in
Definition~\ref{def:rank} and Section~\ref{sub:reference}.
The following results specify which frequencies can be
realized on the family of Proposition~\ref{prop:family}.

\subsection{Statements and consequences}\label{sub:statements-and-consequences}
\begin{theorem}\label{thm:frequency}
For each $n\ge5$ there is a $b>0$ such that for every $0\le u\le1$
there is a compact noncollapsed limit of closed connected
$n$-manifolds with $\Ric_{g_i}\ge0$ satisfying
\[
 E(X)\subset B_{q,b}(u)\cap\{\ell=q\},\qquad
 \dH E(X)=q-u.
\]
The two topological types in Theorem~\ref{thm:main} occur at every
point of $E(X)$. In fact $\freq_x(t)=u$ for every $0<t\le b$
and every $x\in E(X)$.
\end{theorem}

All the exceptional points have the same full family of
tangents, described in Proposition~\ref{prop:family}.
Hu, Huang and Liu \cite[Proposition 4.2]{HHL} obtain a common
interpolating family at all addresses in their three-dimensional
construction. We determine all subsequential limits, including
those obtained by scales crossing a junction, and identify the
unique parameter at which the homeomorphism type changes.

For $u>0$ the dimension in Theorem~\ref{thm:frequency} attains
the upper bound of \cite[Theorem C, (1.9)]{HHL} with $p=n-2$,
test rank $q=n-4$ and maximum rank $\ell=q$. Their hypothesis
(1.1) holds with $\Lambda=n-1$. Their sharpness assertion
concerns the unrestricted estimate (1.10). For $0\le u<1$ even
the numerical equality $q-u$ on the rank-$q$ stratum can be
deduced from their examples by a product construction. We
prove in Proposition~\ref{prop:comparison} that these products
have only topologically Euclidean tangents, using the
three-dimensional case of \cite[Theorem 1.6]{BPS}. Theorem~\ref{thm:frequency}
realizes equality on the entire set $E(X)$, with both topological
types at each of its points. For $u=0$ the upper bound follows
from classical stratification.

\paragraph{Hausdorff gauges.}
Hu, Huang and Liu \cite[Section 7]{HHL} ask for the optimal
Hausdorff gauge on $M_q\cap\{\ell(x)=\ell\}$ for
$q\le\ell<n-2$. We treat the case $q=\ell=n-4$.
Recall $M_q$ from Definition~\ref{def:rank}. For a nondecreasing
gauge $g$ tending to zero at zero, $\HH^g$ uses the cost
$g(\diam U)$ for a covering set $U$ (Definition~\ref{def:measures}).

\begin{theorem}\label{thm:gauge}
Let $n\ge5$ and $q=n-4$. The following are equivalent.
\begin{enumerate}
\item $\liminf_{t\downarrow0}g(t)/t^q<\infty$.
\item For every $X\in\mathcal X_n$,
$\HH^g(M_q\cap\{\ell=q\})=0$.
\item In every such limit, $\HH^g(E(X)\cap\{\ell=q\})=0$.
\end{enumerate}
For any prescribed countable family of gauges failing the first
condition, one example from Theorem~\ref{thm:main} has
$E(X)\subset\{\ell=q\}$ and $E(X)$ is not $\sigma$-finite for
any of the corresponding Hausdorff measures.
\end{theorem}

The upper implication uses Theorem~\ref{thm:cjn} and the local
covers in Section~\ref{sub:local}. The converse uses the freedom to choose the
row size after all geometric losses have been specified.

\paragraph{Prescribing a frequency profile.}
The same family of tangent cones occurs for every $u$ in
Theorem~\ref{thm:frequency}. The scales spent near each cone can
vary independently of which cones occur. We make this distinction
precise by prescribing the function $b\mapsto\freq_x(b)$, including
its values at discontinuities.

\begin{theorem}\label{thm:profile}
For each $n\ge5$ use the constant $b_*>0$ fixed at the start of
Section~\ref{sub:frequency}. Let $f:(0,b_*]\to[0,1]$ be any
nonincreasing function, and put $s=\lim_{b\downarrow0}f(b)$.
For every $u\in[s,1]$ there is a compact noncollapsed limit
of closed connected $n$-manifolds with $\Ric_{g_i}\ge0$ and
nonempty exceptional set such that
\[
 \dH E(X)=q-u,\qquad
 \ell(x)=q,\quad \freq_x(b)=f(b)
 \quad (x\in E(X),\ 0<b\le b_*) .
\]
Every point of $E(X)$ has the family of tangent cones described
in Section~\ref{sub:all}, independent of $f$ and $u$.
\end{theorem}

Thus $q-s$ is the largest possible dimension of a set of
exceptional points of maximum rank $q$ with this prescribed
function. For $s>0$ apply
\mbox{Lemma~\ref{lem:frequpper}} with $k=q$ and any $0<v<s$ at
a threshold where $f(b)>v$, then let $v\uparrow s$. For $s=0$ use the
classical stratum bound \cite[Theorem 1.12]{CJN}.
The construction attains the bound by taking $u=s$.

\begin{corollary}\label{cor:criterion}
Fix $n\ge5$ and $b_*$ as in Theorem~\ref{thm:profile}.
Let $\mathcal F$ be any collection of nonincreasing maps
$(0,b_*]\to[0,1]$. The following are equivalent.
\begin{enumerate}
\item For every $X\in\mathcal X_n$, if
$\freq_x|_{(0,b_*]}\in\mathcal F$ for every $x\in E(X)$,
then the bound $\dH E(X)\le n-5$ holds.
\item Every $f\in\mathcal F$ satisfies $\lim_{b\downarrow0}f(b)=1$.
\end{enumerate}
\end{corollary}
\begin{proof}
Assume the second condition and fix $0<v<1$. For each $x\in E(X)$
there is an $m=m(x,v)$ with $\freq_x(b_*/m)>v$. Thus
\[
 E(X)\subset\bigcup_{m\ge1} B_{q,b_*/m}(v).
\]
Lemma~\ref{lem:frequpper} with $k=n$ bounds the dimension of
this countable union by $n-5v$. Letting $v\uparrow1$ gives
$n-5$. One can also use the sharper estimate
$n-2-3v$ of \cite[Theorem C, (1.10)]{HHL}.
Conversely, suppose that even one $f\in\mathcal F$ has limit
$s<1$. Apply Theorem~\ref{thm:profile} with $u=s$. Every
exceptional point of the resulting space has this very function,
so the hypothesis in the first condition holds throughout $E(X)$.
But $\dH E(X)=q-s>n-5$.
\end{proof}

Thus among hypotheses of this form the largest admissible
collection consists of all functions with limit one at zero.
No closure assumption on $\mathcal F$ is needed. Equivalently,
the weakest sufficient condition in this class is
$\lim_{b\downarrow0}\freq_x(b)=1$ at every exceptional point.
It is strictly weaker than requiring, for each $x\in E(X)$,
some $b_x>0$ with $\freq_x(b_x)=1$. Indeed take
$f(b)=1-b/(2b_*)$ in Theorem~\ref{thm:profile}. Even at thresholds
above $b_*$ the frequency is then at most $f(b_*)=1/2$.
The limit condition is not necessary for an individual space.
For example, $f\equiv0$ gives dimension $q$ with $u=0$ and
$q-1$ with $u=1$, with the same family of tangent cones in both
examples. The unrestricted upper bound $n-2$ is attained in
Theorem~\ref{main} by a different construction.

\paragraph{Packing measure at the same rank.}
For the packing measure $\mathcal P^g$ we charge $g(2r)$ for an
open ball of radius $r$ and use the countable-cover construction
in Definition~\ref{def:measures}. In a Hausdorff cover we could
choose a favorable scale. A packing bound must control all
sufficiently small scales.

\begin{theorem}\label{thm:packing}
For $n\ge5$ and $q=n-4$ the following are equivalent.
\begin{enumerate}
\item $\limsup_{r\downarrow0}g(r)/r^q<\infty$.
\item For every $X\in\mathcal X_n$,
$\mathcal P^g(M_q\cap\{\ell=q\})=0$.
\item For every $X\in\mathcal X_n$,
$\mathcal P^g(E(X)\cap\{\ell=q\})=0$.
\end{enumerate}
For any $f,u$ as in Theorem~\ref{thm:profile} and any countable
family of gauges failing~\textup{(1)}, the example in that theorem
can be chosen so that $E(X)$ is not $\sigma$-finite for any of
the corresponding packing measures. In particular one can arrange
simultaneously that
\[
 \dH E(X)=q-u,\qquad \dim_{\mathrm P} E(X)=q,\qquad
 \mathcal P^q(E(X))=0 .
\]
When $u=0$ (hence $f\equiv0$), the same example can also
satisfy the non-$\sigma$-finiteness conclusion of
Theorem~\ref{thm:gauge} for any prescribed countable family
of Hausdorff gauges failing its first condition.
\end{theorem}

\paragraph{A test for a change of topology.}
Return to the rules in Section~\ref{sub:reference}.
In the next theorem $k$ denotes a variable bound on the rank.

\begin{theorem}\label{thm:toptest}
For $n\ge5$ and $X\in\mathcal X_n$ one has
\[
 s_x^{\mathsf{P}}\le s_x,\qquad
 \{x:s_x^{\mathsf{P}}>0\}\subset E(X).
\]
For $0<v\le1$ and integers $q\le k\le n$,
\[
 \dH\{x:\ell(x)\le k,\ s_x^{\mathsf{P}}\ge v\}
       \le (1-v)k+v(q-1).
\]
At $\ell(x)\ge q$ the smallest rule maximizes
$\freq_x^{\mathsf{P}}(b)$ at every threshold among all such rules.

For the sharpness assertions assume also that whenever the
tangent family at a point is exactly the family
$C_\theta=Y(\theta)\times\R^{n-5}$ of
Proposition~\ref{prop:family}, only $C_0$ is selected.
All three rules above satisfy this condition. Then the bound
at $k=q$ is attained. Theorems~\ref{thm:frequency}
and~\ref{thm:profile}, Corollary~\ref{cor:criterion}, and the
existence assertions of Theorem~\ref{thm:packing} hold with
$\freq_x^{\mathsf{P}}$ in place of $\freq_x$, using the same
$b_*$. In Theorem~\ref{thm:frequency} use the corresponding
level sets. In Corollary~\ref{cor:criterion} one may impose the
profile hypothesis only on $E(X)\cap\{\ell\ge q\}$ and still
obtain the same equivalence for the dimension of all of $E(X)$.
If the rule selects only $C_0$ on the family in
Proposition~\ref{prop:family}, then at each exceptional point
of the row examples
$\freq_x(b)\le\freq_x^{\mathsf{P}}(b)$ for every $b>0$ and
$s_x=s_x^{\mathsf{P}}$.
\end{theorem}

In particular the local homology test detects a difference of
topology whenever it has positive frequency. A topological change
can still occur at zero frequency. Nor do we prescribe two
independent profiles on one example. Section~\ref{sub:reference}
explains why a distance test sees only the complement of the
closure. For the grid examples \eqref{blind} makes every such
test vanish at small scales at each fixed positive threshold.

\paragraph{Hausdorff gauges at positive frequency.}
We use $G_{g,1}$ and $\lambda_{g,1}$ from Section~\ref{sub:word}
with rank bound $q$. For a gauge specified only near zero we
use its constant extension as above.
The two ranges $r\ge t$ and $r<t$ account respectively for
covering at an earlier scale and for further subdivision.

\begin{theorem}\label{thm:positivegauge}
Fix $n\ge5$, $q=n-4$, $0<v\le1$, a gauge $g$ and a rule
$\mathsf{P}$ as defined above which selects only $C_0$ whenever
the tangent family is exactly that of Proposition~\ref{prop:family}.
The following conditions are equivalent.
\begin{enumerate}
\item $\lambda_{g,1}>1-v$.
\item For every $X\in\mathcal X_n$,
$\HH^g(\{x:\ell(x)\le q,\ s_x\ge v\})=0$.
\item For every $X\in\mathcal X_n$,
$\HH^g(\{x\in E(X):\ell(x)=q,\ s_x^{\mathsf{P}}\ge v\})=0$.
\end{enumerate}
If the first condition fails, for either frequency and for every
profile $f$ of Theorem~\ref{thm:profile} with $f(0+)=v$, there
is an example realizing $f$ on $E(X)$ with $\ell=q$ there,
$\dH E(X)=q-v$ and $E(X)$ not $\sigma$-finite for $\HH^g$.
\end{theorem}

For $g(r)=r^a$ with $q-1\le a<q$ and $a>0$, one has $\lambda_{g,1}=a-q+1$.
In particular the strict inequality matters at the critical
power $a=q-v$ whenever $q-v>0$. For $q=v=1$, the constant
power is not a gauge. Here $g(r)=1/\log(e/r)$ satisfies
$G_{g,1}(t)=g(t)$ since $g(r)/r$ is decreasing. Thus $\lambda_{g,1}=0$
and the example has $\dH E(X)=0$ with non-$\sigma$-finite
$\HH^g$. At $v=0$ the statement about $E(X)\cap\{\ell=q\}$ is governed
by Theorem~\ref{thm:gauge}.

The row examples in this section use $P_\star\times\TS^{n-5}$ for fixed $n$,
as shown in Section~\ref{sub:finite}. Thus the characterizations in
Theorems~\ref{thm:gauge}, \ref{thm:packing}
and~\ref{thm:positivegauge} and Corollary~\ref{cor:criterion}
(including its version in Theorem~\ref{thm:toptest}) remain
valid if we test only limits of metrics of nonnegative Ricci
curvature on this manifold. The general bounds apply to this
subclass and the examples proving necessity already belong to it.

\subsection{Frequency}
\label{sub:frequency}
By Proposition~\ref{prop:family} the cone $Y_1\times\R^{n-5}$
has rank $q-1$. The cone-ball criterion
\eqref{eq:conetest} therefore gives a strictly positive
distance from its marked unit ball to the unit product balls
with an $\R^q$ factor.

For $0\le\theta\le\theta_*$ let $\Delta(\theta)$ denote the
distance of the pointed unit ball of the corresponding cone in
dimension $n$ from the product balls in the definition of $d_q$.
It is continuous by Section~\ref{sub:all} and the distance
inequality for a fixed family. We have $\Delta(0)=0$ and
$\Delta(\theta_*)>0$. Fix $0<b_*<\Delta(\theta_*)/4$ and use
$b=b_*$ in Theorem~\ref{thm:frequency}. We prove the general
profile first and then take the constant profile.

\subsubsection*{Prescribing all small thresholds}

\begin{proof}[Proof of Theorem~\ref{thm:profile}]
We keep the total extra logarithmic length $P_i$ from
\eqref{eq:choice}, but distribute it between two annuli.
We also allow the middle angle of the ordinary connection at
level $i$ to be a number $\vartheta_i\in(0,\theta_*]$.
First fix only the unsmoothed row data and the end cutoffs as
in Section~\ref{sub:finite}. Proposition~\ref{prop:row} allows this before
the numbers of children are specified. We choose the reference
connections below. All ball estimates will apply simultaneously
at every address of the resulting construction.

\emph{Finite tests.}
Let $\mathcal D$ be a countable dense subset of $(0,b_*]$
containing $b_*$ and all discontinuities of $f$. Indeed the
nonempty open intervals between the two one-sided limits at
interior jumps are disjoint, so each can be assigned a different
rational. Exhaust $\mathcal D$ by increasing finite sets
$\mathcal D_m$, each containing $b_*$. At stage $m$ we will use
one new generation for each $\beta\in\mathcal D_m$, reserving
at least one unused generation between stages.

For each such pair $(m,\beta)$, before choosing its generation,
put
\[
 \beta^+=\min\big(\{t\in\mathcal D_m:t>\beta\}\cup\{2b_*\}\big),
 \qquad e_{m,\beta}=(\beta^+-\beta)/4 .
\]
Choose $\vartheta>0$ with $\Delta(\vartheta)=(\beta+\beta^+)/2$.
This uses continuity, $\Delta(0)=0$ and $\Delta(\theta_*)>4b_*$.
The choice depends only on the finite test and requires no
monotonicity in the angle.

\emph{Choosing a generation for a fixed test.}
Consider late candidate indices $i$ with the angle $\vartheta$
just chosen held fixed. For the pair $H_0=H_{i+1}^+$,
$H_1=H_i^-$ both end angles eventually fall below $\vartheta$.
Use the construction of Proposition~\ref{prop:connection}
through $\vartheta$ in place of $\theta_*$. The same enlarged
compact interval of $a$ works. Indeed, on $[0,\theta_*]$ the
volumes at its two endpoints bracket all the prescribed unscaled
volumes, by continuity in \eqref{eq:volume} and the original
smallness choice of $\theta_*$. The Ricci margin,
reference widths and slow times may depend on the candidate.
We require no uniform positive margin as the angles go to zero.

Here is the precise link tested on this annulus. In the notation
of that proposition let $\widetilde L_i$ be the smoothed middle
link before volume normalization. Before smoothing its volume
is the mean of $V_0/\lambda_0^4$ and $V_1/\lambda_1^4$. Here $b$ denotes
the slope parameter in Proposition~\ref{prop:connection}.
The two equal slope drops give middle slope
$p_*=(1+3b+Q_1(1+b))/2$. Up to isometry the true middle link is
\[
 H_i^{\mathrm{mid}}=p_*^2
       \left(\frac{V_1}{\vol\widetilde L_i}\right)^{1/2}
                  \widetilde L_i .
\]
The exponent uses the link dimension four. This link and the
five fixed radius factors are independent of the
eventual row widths and of the length inserted at the middle.
By Remark~\ref{rem:limits}, for this fixed $\vartheta$ we can
make $p_*\to1$ and $H_i^{\mathrm{mid}}\to L(a(\vartheta),\vartheta)$
in GH distance as the candidate index tends to infinity.

For a link $H$ let $\mathcal B(H)$ denote the pointed closed unit
ball about $(o,0)$ in $C(H)\times\R^{n-5}$. Choose
$i$ beyond every previously assigned index so that
\[
 d_{\mathrm{pGH}}\big(\mathcal B(H_i^{\mathrm{mid}}),
             \mathcal B(L(a(\vartheta),\vartheta))\big)
       + C e^{-i/2}<e_{m,\beta}.
\]
To justify this choice in advance, trim logarithmic length $i/2$
at each end of the middle annulus. At every remaining scale $r$,
the inner and outer true radii divided by $r$ are at most
$e^{-i/2}$ and at least $e^{i/2}$, respectively. The comparison
in Section~\ref{sub:metric} bounds the pointed unit ball error relative to
$\mathcal B(H_i^{\mathrm{mid}})$ by $C e^{-i/2}$ uniformly over all
addresses. The constants in Section~\ref{sub:distances} need only the common
slope bounds, normalization bounds, link diameter bounds and a
bounded number of pieces. These hold for all our candidates.
For large $i$ the flat torus is Euclidean on the required balls
since $r\le h_i\le 10^{-3i}$. Taking the product preserves
the error up to a fixed factor, by keeping the Euclidean
coordinate and shortening any excess radius as in Section~\ref{sub:dimension}.
Thus the estimate holds for all subsequent choices of row sizes
and lengths subject to \eqref{eq:scales} and with both annuli of
logarithmic length at least $2i$.

Also require the slope and normalization errors, angular
smoothing distortions minus one and slow derivative bound in
Remark~\ref{rem:limits} to be at most $1/m$. This tolerance too
is fixed before taking $i$ sufficiently large. We shrink the
reference widths first and then take the slow times sufficiently
large. A larger slow time can increase $\mathcal A_i$, which is
allowed since $L_i$ will be chosen later. Write
$\beta_i=\beta$ and $\vartheta_i=\vartheta$ for this generation.
Distance to the comparison family is $1$-Lipschitz. Thus on the
whole trimmed middle annulus the error in $d_q(x,r)$ relative
to $(\beta+\beta^+)/2$ is less than $e_{m,\beta}$. In particular
\[
 d_q(x,r)\ge t\quad\Longleftrightarrow\quad t\le\beta_i
         \qquad(t\in\mathcal D_m,\ x\in E(X)).
\]
The test at $\beta_i$ itself is passed with a strict margin.

Each stage is finite, so the errors controlled by $1/m$ vanish
along the selected generations. For all unused indices keep the
original angle $\theta_*$ and impose Remark~\ref{rem:limits}.
This fixes all reference connections, hence $\mathcal A_i$ and
$c_i$, before choosing any $m_i$.

\emph{Allocation of lengths.}
Put $D_0=0$. Choose the integers $m_i$ recursively with
\begin{equation}\label{eq:fastgrowth}
 L_i=\log(m_i-1)\ge i^2(1+D_{i-1}+|\log c_i|),
\end{equation}
using \eqref{eq:choice} for $P_i$ and \eqref{eq:scales} for the
scales. At a selected generation set
\[
 \rho_i=\min\{ f(\beta_i),P_i/(L_i+P_i)\},
 \qquad W_i=\rho_i(L_i+P_i).
\]
At all other generations put $\rho_i=W_i=0$. Increase the
logarithmic length of the child annulus from $2i$ to
$2i+P_i-W_i$, and take the middle annulus of length $2i+W_i$.
Since $0\le W_i\le P_i$, both lengths are at least $2i$.
The child extension uses the final smoothed $H_i^-$, whereas
the inserted annulus uses $H_i^{\mathrm{mid}}$. In true radii the
matching equation becomes
\[
 e^{i+1}U_{i+1}\,\mathcal A_i e^{2i+W_i}
                  =h_i e^{-2i-P_i+W_i}.
\]
Both sides of the equation in Section~\ref{sub:finite} have been multiplied
by $e^{W_i-P_i}$, so \eqref{eq:scales} still holds. The final
row widths are now chosen below the incident reference widths
and the row bounds of Section~\ref{sub:finite}. This changes neither the
equation nor the true middle links. For a closing connection
the new child length fixes its large radius. Its fixed radius
ratio then determines the closing scale before the closing
block is smoothed, as in Section~\ref{sub:finite}.

The estimates of Section~\ref{sub:distances} and the dimension calculation of
Section~\ref{sub:dimension} use only the scale recursion and the uniform bounds
above. In particular, the number of pieces of a neck has not
increased. The child annuli still give $Y_0$ and the infinitely
many unused generations give the original middle model, with
the Euclidean factor understood in dimension $n$. Thus the
addresses times the torus are exceptional. Off this set the
metric is locally smooth as before. Lemma~\ref{lem:rowcompare}
uses only the first $i$ units of logarithmic length of the child
collar. The freezing argument in the gaps applies since every
angle stays in $[0,\theta_*]$, the unscaled volumes before smoothing still
lie between the end values and smoothing changes them by
$o(1)$ uniformly. Every
interior angle is attained along the unused subsequence. Thus
both inclusions in \eqref{eq:all} and the common-scale assertion
of Proposition~\ref{prop:family} hold also for these connections.
This proves the dimension, rank and tangent family assertions.

\emph{A count valid for every cutoff.}
Fix $t\in\mathcal D$. Discard an initial finite number of
generations, so that every later selected generation tests $t$,
all row intervals are good, and the child annuli trimmed by
$i/2$ at both ends are good. Here good means $d_q(x,r)<t$,
uniformly over the addresses, by Lemma~\ref{lem:rowcompare}
on the rows and by convergence to the split cone on the trimmed
child annuli. Call a remaining generation active if it is
selected and
$\beta_i\ge t$. Put $W_i(t)=W_i$ at active generations and
$W_i(t)=0$ otherwise, including at the discarded generations.

In logarithmic time the $i$th gap is $[S_i,T_i]$, where
\[
 S_i=D_{i-1}+L_i+|\log\gamma_i|,\qquad
 T_i=S_i+P_i+\xi_i,\qquad
 \xi_i=\log(\gamma_i/\tau_i)\le|\log c_i|.
\]
The coordinate $\log(1/r)$ increases towards the next row, in
the reverse of the radial order used to build the connection.
Thus the child interval precedes the middle one. Define
\[
 H_t(T)=\sum_i \min\{W_i(t),(T-T_i+W_i(t))_+\}.
\]
This is the total length observed by time $T$ in the last
$W_i(t)$ units of the respective gaps. Those terminal intervals
need not coincide with the trimmed middle annuli.

Let $N_x(t,J)$ count bad shells among the first $J$, and set
$\lambda=\log 2$, $T=(J+1)\lambda$. We claim
\begin{equation}\label{eq:cutoff}
 \left|\lambda N_x(t,J)-H_t(T)\right|
 \le C_t+C\sum_{S_i\le T}(1+\xi_i).
\end{equation}
Since $\xi_i=5i+1+\log\mathcal A_i$, we have $\xi_i\ge 5i$. Within the gap $[S_i,T_i]$ the trimmed child interval precedes
the trimmed middle interval. Their lengths are $i+P_i-W_i$
and $i+W_i$, respectively. Their complement consists of at
most three intervals of total length $\xi_i-2i$.
At an active generation the middle interval is bad and ends
within $\xi_i-2i$ of $T_i$. Its symmetric difference from
$[T_i-W_i,T_i]$ has length at most $i+2(\xi_i-2i)$.
At an inactive selected generation both trimmed intervals are
good. At an unused generation the middle interval has length
$i$ and may be discarded. Thus in each gap the bad times
differ from the prescribed terminal interval of length $W_i(t)$
by a subset of a bounded number of intervals of total length
$O(\xi_i)$. This remains true after truncation at $T$.
An interval of length $a$ meets at most $a/\lambda+2$ shells
and contains at least $a/\lambda-2$ complete shells. Counting
the terminal intervals and allowing for the error intervals
gives \eqref{eq:cutoff}, including endpoint contacts. Empty
terminal intervals contribute zero. The initial segment and
the finitely many discarded generations cost at most $C_t$.

For $k=\max\{i:S_i\le T\}$ and large $T$ we have
\[
 \sum_{i\le k}\xi_i\le D_{k-1}+|\log c_k|
       \le L_k/k^2\le T/k^2,\qquad k=o(T),
\]
since $L_k\ge k^2$. Thus the error in \eqref{eq:cutoff} is $o(T)$
and $J\lambda/T\to1$. In particular a gap not yet reached incurs
no error, however large its future $\xi_i$. As $H_t$ is
$1$-Lipschitz and $0\le H_t(T)\le T$, sampling at the times
$(J+1)\lambda$ does not change the upper limit of $H_t(T)/T$.
Between $T_{i-1}$ and $T_i$ this ratio is nonincreasing before
the terminal interval and nondecreasing on it, since $H_t$ has
slope zero and one there, respectively. Taking $T_0=0$ and
ignoring the initial block, we conclude that
\[
 \freq_x(t)=\limsup_{T\to\infty}\frac{H_t(T)}T
           =\limsup_{i\to\infty}\frac{H_t(T_i)}{T_i}
           =\limsup_{i\to\infty}\frac{W_i(t)}{L_i+P_i}.
\]
For the last step, $0\le H_t(T_i)-W_i(t)\le T_{i-1}\le D_{i-1}$
for $i>1$, and
$0\le T_i-L_i-P_i\le D_{i-1}+|\log c_i|\le L_i/i^2$.

\emph{Values at jumps.}
Every term in the final limsup is at most $f(t)$ since
$f(\beta_i)\le f(t)$ on active generations. Infinitely many
generations have $\beta_i=t$. Along them the quotient is exactly
\[
 \min\{f(t),P_i/(L_i+P_i)\}\longrightarrow f(t),
\]
because the second entry equals $u$ for $u<1$ and $i/(i+1)$
for $u=1$, and $u\ge s\ge f(t)$. Thus equality holds at every
test, including the actual value at each jump and at $b_*$.
For any remaining $b$ take tests $t_j\uparrow b$ and
$t'_j\downarrow b$ from opposite sides. Then
$f(t'_j)\le\freq_x(b)\le f(t_j)$, and $f$ is continuous at $b$.
No continuity of $\freq_x$ has been assumed.
\end{proof}

Taking $f\equiv u$ in Theorem~\ref{thm:profile} gives
Theorem~\ref{thm:frequency} with $b=b_*$. The two topological
types follow from Proposition~\ref{prop:family}.

\begin{proof}[Sharpness in Theorem~\ref{thm:bridge}]
For the endpoint $p$ use the grid of Theorem~\ref{frequency}.
It has $\omega(x)=v$ throughout $E(X)$. By Theorem~\ref{closure}
some tangent splits $\R^p$, and the unique tangent of
non-Euclidean topology has rank $q-1$. Consequently
$A_x=K_x^{\rm eucl}$ and \eqref{blind} gives $\smin=0$.
This also attains the bound for the difference of the two tests.

For the endpoint $q$ take the rows of Theorem~\ref{thm:frequency}
with $u=v$. By Proposition~\ref{prop:family}, the only tangent
splitting $\R^q$ is $C_0=Y(0)\times\R^{n-5}$, also the only
manifold tangent. Thus $T_x=A_x=\{\bb_1^{C_0}\}$ and
\eqref{eq:masschain} gives $\smin=\omega(x)=s_x=v$.
\end{proof}

\subsection{Hausdorff gauges at maximum rank}
\label{sub:gauges}

We prove Theorem~\ref{thm:gauge}. By Section~\ref{sub:strata},
$\HH^q(M_q\cap\mathcal S^q)=0$.
 Use the local estimate in
Section~\ref{sub:local} with $a=q$ on each piece $A$ of
$\mathcal S^q$.

If the liminf is finite, let $K$ exceed it. Cover
$M_q\cap A$ by arbitrarily small balls centred in the piece
with $\sum R_j^q$ arbitrarily small. This is possible by the
$\HH^q$-nullity above, recentering and enlarging by a fixed
factor only at the power-cost stage. In each choose $0<t_j<R_j$ with
$g(t_j)\le K t_j^q$. Refining using the local covering estimate
costs at most $C_A K\sum R_j^q$. This proves the second
assertion by countable union, without a doubling assumption on
$g$. For the implication from (2) to (3), use the inclusion
$E(X)\cap\{\ell=q\}\subset M_q\cap\{\ell=q\}$ deduced from
Theorem~\ref{thm:bps} in Section~\ref{sub:strata}.

Conversely, failure of the finite liminf condition means
$g_k(t)/t^q\to\infty$, without any monotonicity of this ratio.
Take a nonempty countable list of such gauges, working inside
each gauge's domain once it enters the finite list below. In the construction with $u=0$ we have
\[
 N_i s_{i+1}=N_{i-1}s_i c_i\,\frac{m_i}{m_i-1}
 \ge A_i,\qquad A_i=N_{i-1}s_i c_i>0,\qquad N_0=1 .
\]
The number $A_i$ is determined before choosing $m_i$. Thus in
addition to \eqref{eq:choice} we may require
\[
 A_i\min_{1\le k\le i}\inf_{0<t\le d_i}\frac{g_k(t)}{t^q}\ge i
\]
by increasing $m_i$. Indeed the minimum is over only finitely
many indices, $d_i=s_i/(m_i-1)$ can be arbitrarily small and
each tail infimum tends to infinity. A finite list may be repeated. Let $\mu$ be
the address probability on one side times normalized torus volume.
For $d_{i+1}\le r\le d_i$ and $k\le i$, \eqref{eq:mass} gives
\[
 \mu(\bb_r(x))\le \frac{C r^q}{N_i s_{i+1}}\le\frac C i g_k(r).
\]
Thus $M_{g_k}(r)\to0$ for each $k$. Section~\ref{sub:measures}
excludes $\sigma$-finiteness on $E(X)$ for every such gauge.

\begin{remark}\label{rem:quantifiers}
The order of the quantifiers matters. No single example in
Theorem~\ref{thm:gauge} works for all gauges with
$g(t)/t^q\to\infty$. Indeed, for a fixed
space put $S=M_q\cap\{\ell=q\}$. Since $\HH^q(S)=0$, choose
countable covers $\mathcal U_j$ of $S$ with diameters at most
$2^{-j}$ and $\sum_{U\in\mathcal U_j}(\diam U)^q<2^{-j}$.
For each $k\ge1$ take $0<r_k\le2^{-k}$ so small that
\[
 \sum_{U\in\mathcal U_j}\min(\diam U,r_k)^q\le2^{-k-j}
                      \qquad(1\le j\le k).
\]
This follows by dominated convergence for finitely many covers.
The continuous gauge $g(t)=\sum_{k\ge1}\min(t,r_k)^q$ has
$g(t)/t^q\to\infty$ by considering any finite initial sum.
But the $g$-cost of $\mathcal U_j$ is at most
$(j-1)2^{-j}+\sum_{k\ge j}2^{-k-j}\to0$. Hence $\HH^g(S)=0$.
\end{remark}

\subsection{Packing gauges and the dimension of the exceptional set}
\label{sub:pack}

\begin{proof}[Proof of Theorem~\ref{thm:packing}]
Since $\HH^q(M_q\cap\mathcal S^q)=0$,
Section~\ref{sub:local} with $a=q$ gives
$\mathcal P^g(M_q\cap\mathcal S^q)=0$ if $g(t)=O(t^q)$.
The inclusion in Section~\ref{sub:strata} gives
\textup{(1)}$\Rightarrow$\textup{(2)}$\Rightarrow$\textup{(3)}.

For the converse, fix $f,u$ and the reference connections from
the proof of Theorem~\ref{thm:profile}. Given a nonempty
countable list of gauges $g_k$ with
$\limsup_{t\downarrow0}g_k(t)/t^q=\infty$, choose a sequence
$k(i)$ in which every index occurs infinitely often. At step
$i\ge2$ the numbers $N_{i-1},s_i$ are fixed. Choose
\begin{equation}\label{eq:packchoice}
 0<r_i<s_i,\qquad
 N_{i-1}s_i\,g_{k(i)}(r_i)/r_i^q\ge i .
\end{equation}
Choose $m_i$ sufficiently large for \eqref{eq:fastgrowth}
and $d_i\le r_i$. This leaves all preceding choices unchanged.
Use the product probability $\mu$ from the Hausdorff argument.
Since $d_i\le r_i<s_i<d_{i-1}$, the preceding level of
\eqref{eq:mass} and the torus bound give
\[
 \mu(\bb_{r_i}(x))\le
 \frac{C r_i^q}{N_{i-1}s_i}\le\frac C i g_{k(i)}(r_i).
\]
For each fixed $k$, Section~\ref{sub:measures} applied on
the subsequence $k(i)=k$ rules out $\sigma$-finiteness for
$\mathcal P^{g_k}$. Taking one failing gauge proves the converse.

Finally, adjoin the countable list of gauges $r\mapsto r^{q-1/j}$,
$j\ge2$, to the prescribed gauges. These powers force packing
dimension at least $q$, while the first part applied to $r^q$ gives
the upper bound and the asserted nullity. The Hausdorff dimension
and the frequency profile are unchanged.

For the final assertion take $u=0$, so $P_i=W_i=0$ and
$f\equiv0$. Let $(h_k)$ be the additional list of Hausdorff
gauges, with $h_k(t)/t^q\to\infty$. At step $i$ the number
$A_i=N_{i-1}s_i c_i>0$ is already fixed. Choose $\delta_i>0$
so that
\[
 A_i h_k(t)\ge i t^q\qquad(0<t\le\delta_i,\ k\le i)
\]
for the finitely many gauges under consideration. Impose
$d_i\le\delta_i$ as well as $d_i\le r_i$ from
\eqref{eq:packchoice} when increasing $m_i$. Then
$N_i s_{i+1}\ge A_i$, so the
Hausdorff argument in Section~\ref{sub:gauges} applies to the
very same probability measure. Finite lists may be repeated
and empty lists impose no condition. This proves the
simultaneous assertion.
\end{proof}

\begin{remark}\label{rem:gaugecontrast}
To see the difference between the two criteria, fix $0<t_1<1$,
let $t_{j+1}=t_j^2$ and set $g(r)=t_j^q$ on $[t_{j+1},t_j)$,
with $g(0)=0$ and $g(t_1)=t_1^q$. The ratio $g(r)/r^q$ approaches one from above
as $r$ approaches the right end of each interval and equals
$t_j^{-q}$ at its left end. Thus the lower limit is one and the
upper limit is infinite. For this same gauge every exceptional
set at maximum rank $q$ is Hausdorff null, yet one can prescribe
the frequency profile while keeping the exceptional set
non-$\sigma$-finite for packing measure.
\end{remark}

\subsection{Frequencies defined by topology}\label{sub:toptest}

\begin{proof}[Proof of Theorem~\ref{thm:toptest}]
We first check the rules. The smallest rule is well defined
by taking all types represented by split tangents. At $\ell(x)\ge q$
it has a nonempty reference family contained in every other one,
so its distance and all its frequencies are maximal. On the
family in Proposition~\ref{prop:family} it selects only $C_0$
since $C_0$ is the only manifold and the only tangent splitting
$\R^q$ there. The product rule selects every tangent splitting $\R^q$. A topological product
$\R^q\times Z$ with a nonmanifold point has a copy of $\R^q$
in its nonmanifold locus, by translation. For $C_\theta$ with
$\theta>0$ that locus is $\R^{q-1}$ by
Proposition~\ref{prop:family}. Such an embedding is impossible
by invariance of domain, composing with the inclusion of a
hyperplane in $\R^q$. This uses topological invariance, since
the putative homeomorphism need not be Lipschitz.

For the homology property, a tangent splitting $\R^q$ has
the form $\R^q\times C(Z^3)$ by Section~\ref{sub:strata}.
By \cite[Theorem 1.4(i)]{BPS}, $Z$ is a topological three-manifold
with universal cover $S^3$. The covering is finite by compactness,
so $H_1(Z;\mathbb Q)=0$. This is the local rational group in
degree $n-2$ on the axis, by the cone and product formulas.
The group vanishes off the axis as well, since these are manifold
points. For $\theta>0$ the same local group at the vertex of
$C_\theta$ is $\mathbb Q^2$.

By \eqref{eq:masschain}, $s_x^{\mathsf P}\le\omega(x)\le s_x$,
so $s_x^{\mathsf P}>0$ forces $x\in E(X)$. Apply
Theorem~\ref{thm:bridge} with $h=\min(k,p)$, since
$E(X)\subseteq\mathcal S^p$. At every exceptional point of the row examples
$K_x^{\mathsf P}=A_x=T_x=\{\bb_1^{C_0}\}$, giving equality
in \eqref{eq:masschain}. As $C_0$ splits $\R^q$, we also have
$d_q(x,r)\le D_x^{\mathsf P}(r)$ at every radius.
Taking shell maxima gives $\freq_x(b)\le\freq_x^{\mathsf P}(b)$ at each threshold.
To prescribe the topological profile, replace
$\Delta(\theta)$ in Section~\ref{sub:frequency} by
\[
 \Delta_{\mathsf{P}}(\theta)=
 d_{\mathrm{pGH}}(\bb_1^{C_\theta},\bb_1^{C_0})
\]
at the vertices. This function is continuous, vanishes at zero,
and is at least $\Delta(\theta)$ since $C_0$ splits $\R^q$.
Hence the same $b_*$ works. On rows and trimmed child annuli
the balls converge uniformly to the reference ball. For each
finite test choose its angle using $\Delta_{\mathsf{P}}$.
The prediction of the middle link and the strict error margin
are unchanged because distance to the singleton is $1$-Lipschitz.
The infinitely many unused generations ensure the full family
of tangents, so the predicted reference set is indeed the one
obtained. Now \eqref{eq:cutoff} counts exactly the same active
intervals for the new tests. The argument at discontinuities
therefore applies without modifying the allocation of lengths.
This proves the realization assertions, including the packing
choices of Section~\ref{sub:pack}. The constant profile $v$
with $u=v$ gives equality for $k=q$. The upper estimate with
$k=n$ and the realization with $u=f(0+)$ give the two directions
of the asserted version of Corollary~\ref{cor:criterion}.
More precisely, if the profiles on $E(X)\cap\{\ell\ge q\}$
all tend to one at zero, the bound just proved with $v=1$
gives dimension at most $q-1$ there. The rest lies in
$\mathcal S^{q-1}$ and has the same upper bound by
Theorem~\ref{thm:cjn}. Conversely, the examples with $u=f(0+)<1$
have $\ell=q$ throughout $E(X)$, so the obstruction applies
with either domain for the profile hypothesis.
\end{proof}

The restriction on the rule in Theorem~\ref{thm:positivegauge}
is essential. Selecting every tangent would give
$s_x^{\mathsf P}=0$ everywhere, so the third assertion would
hold for every gauge. In the products in
Proposition~\ref{prop:comparison} the topological frequency
vanishes even where the splitting frequency is positive.

\subsection{The gauge at positive frequency}\label{sub:positivegauge}

\begin{proof}[Proof of Theorem~\ref{thm:positivegauge}]
The implication from (1) to (2) is Lemma~\ref{lem:common}
with $a=q$. Theorem~\ref{thm:toptest} gives (2) implies (3).

Suppose now that $\lambda_{g,1}\le\alpha=1-v$.
Fix the desired profile and choose either test. Prepare the
reference connections as in the respective realization proof,
so all $c_i$ are fixed. Choose $0<e_i<v/4$ tending to zero.
At step $i$, choose $D_i$ arbitrarily large subject to
\[
 G_{g,1}(e^{-D_i})\ge e^{-(\alpha+e_i)D_i}.
\]
This is possible by the lower limit, since the denominator
$\log t$ is negative. Put
\[
 m_i-1=\left\lceil e^{(\alpha+2e_i)D_i}\right\rceil,\qquad
 L_i=\log(m_i-1),\qquad
 P_i=D_i-D_{i-1}-|\log c_i|-L_i .
\]
Take $D_i$ large enough to have $e_iD_i\ge i$,
\eqref{eq:fastgrowth} and $P_i\ge0$. Indeed $0<\alpha+2e_i<1$
and the previous data are fixed. The recursion
\eqref{eq:scales} gives exactly $s_{i+1}=e^{-D_i}$ and
\[
 \frac{\log N_i}{D_i}\longrightarrow\alpha,\qquad
 \frac{P_i}{L_i+P_i}\longrightarrow v,\qquad
 N_iG_{g,1}(s_{i+1})\ge e^{e_iD_i}.
\]
Here $\log N_{i-1}\le D_{i-1}+O(i)$ and
$D_{i-1}+|\log c_i|=o(L_i)$. These limits also hold at $v=1$.

Use the original allocation
$W_i=(L_i+P_i)\min\{f(\beta_i),P_i/(L_i+P_i)\}$ at selected
indices, and zero otherwise. The count \eqref{eq:cutoff} only
uses \eqref{eq:fastgrowth}, the length recursion and this
allocation. At each repeated threshold $t$ the active ratio
along $\beta_i=t$ tends to $\min\{f(t),v\}=f(t)$.
All other active ratios are bounded by $f(t)$. This proves the
full profile, and the first limit gives dimension $q-v$ by
Section~\ref{sub:dimension}. Finally for $d_{i+1}\le r\le d_i$
small enough, \eqref{eq:mass} and the torus estimate give
\[
 \mu(\bb_r(x))\le
 C\frac{r^{q-1}\min(1,r/s_{i+1})}{N_i}
 \le \frac{C g(r)}{N_iG_{g,1}(s_{i+1})}
 \le Ce^{-i} g(r).
\]
The uniform bound and Section~\ref{sub:measures} give
non-$\sigma$-finiteness. Since both small-threshold limits
equal $v$ on this example by Theorem~\ref{thm:toptest}, it
disproves both (2) and (3), including at equality in the exponent.
\end{proof}

\subsection{A product comparison with the examples of Hu, Huang and Liu}
\label{sub:comparison}

We isolate the part of Theorem~\ref{thm:frequency} that one can
recover from the sharpness argument of Hu, Huang and Liu.
The following deduction uses their construction in dimension
$n-2$. It concerns a subset of the mixed-rank set. None of the
preceding proofs uses this deduction.

\begin{proposition}\label{prop:comparison}
Fix $n\ge5$ and $q=n-4$. There is $b_0>0$ such that
for each $0\le u<1$ one can form a product $X'\in\mathcal X_n$
from the examples of \cite[Sections 4 and 5]{HHL} with the following
properties. Every tangent at every point of $X'$ is homeomorphic
to $\R^n$, so $E(X')=\varnothing$. There is a set
$A'\subset M_q(X')\cap\{\ell=q\}$ satisfying
\[
 \dH A'=q-u,\qquad
 \freq_x(b)=u\quad (x\in A',\ 0<b\le b_0).
\]
\end{proposition}
\begin{proof}
\emph{The input in two fewer dimensions.}
First suppose $0<u<1$ and put $m=n-2=q+2$. In dimension $m$ the top test rank of
\cite{HHL} is $m-2=q$. Use the proof of sharpness of (1.10)
at the end of \cite[Section 5]{HHL}, with their parameters
$\theta=u$, $k=q-1$ and $d_0=1$. In particular it is the
three-dimensional construction with extended round collars,
times $\TS^{q-1}$. Denote the resulting limit by $V$ and
the product of its address set with the torus by $A$.

We use two features of that proof. First, the same product
probability $\nu$ on $A$ satisfies
$\nu(B_r)\le C_s r^{q-1+s}$ for every $0<s<1-u$ and all
sufficiently small $r$. Second, for a collection of complete
dyadic shells of upper frequency at least $u$, the normalized
balls at points of $A$ converge uniformly, throughout those
shells, to the unit ball at the origin of
\[
 D=\R^{q-1}\times C(S^2_\sigma),\qquad 0<\sigma<1 ,
\]
where $S^2_\sigma$ is round of radius $\sigma$ independent of
$u$. More precisely, in the notation of that proof, take shells
contained in $[e^{\sqrt{W_i}}t_i,h_i/8]$ with
$W_i=u\log m_i/(1-u)$. The estimate there is
$C(e^{-\sqrt{W_i}}+|\sigma_i-\sigma|)$, and the count is
taken up to $\lfloor\log_2(1/t_i)\rfloor$. These intervals and the uniform error estimate let us
retain the same shells after taking a product.

Let $r_i$ be the geometric mean of the endpoints of the
indicated interval. Its logarithmic length is
$W_i-\sqrt{W_i}+128\log i-\log 8\to\infty$ by
\cite[Section 5]{HHL}. For each fixed $R>0$, $Rr_i$ is in
the interval for all large $i$. The unit-ball comparison at
$Rr_i$ and dilation of $D$ give convergence of the closed
$R$-balls at scale $r_i$. Thus $D$ is a tangent at each point of $A$ and is not isometric to Euclidean space.
By the volume convergence and codimension-two theorems
of Cheeger and Colding \cite[Theorems 5.9 and 6.1]{CCI}, as used in
\cite[proof of Proposition 3.3]{HHL}, the maximum rank is at
most $m-2=q$. Indeed, volume convergence identifies the density
with the normalized unit-ball volume in every tangent. For $D$
this ratio is $\sigma^2<1$, so there is no Euclidean tangent.
The singular set is $\mathcal S^{m-2}$.
The part of $A$ in $\mathcal S^{q-1}$ is $\nu$-null by the
classical dimension bound and the ball estimate with $s>0$.
Remove it to obtain a set $A_0$ of full $\nu$-measure and
maximum rank exactly $q$.

\emph{Preserving the rank.}
Fix $0<\beta<1$ and let $C_\beta$ be the flat cone of angle
$2\pi\beta$ with vertex $o$. Then $X'=V\times C_\beta$
belongs to $\mathcal X_n$. Indeed, smooth the cone by using
the metric $dr^2+w_\epsilon(r)^2d\phi^2$, with $w_\epsilon(0)=0$
and a smooth nonincreasing derivative equal to $1$ near zero
and $\beta$ from $\epsilon$ onwards. These complete surfaces
have nonnegative curvature, $0\le w_\epsilon(r)-\beta r\le
\epsilon$ and a uniform unit-ball area lower bound. They
converge to the cone by comparison outside a small tip ball
and then shrinking that ball. Take products with the smooth
approximants of $V$ and use the product of the half-balls
for noncollapse.

Every tangent at $(x,o)$ is $T\times C_\beta$ with $T$ a
tangent at $x$, and every such product occurs, by dilation
and pointed compactness. Its rank equals that of $T$.
Indeed any orbit line of an $\R^j$-splitting through
$T\times\{o\}$ projects to a constant in $C_\beta$. A
nonconstant projection would be a line through $o$, impossible
since the link has diameter less than $\pi$. Thus the entire
slice is invariant under the $\R^j$ translations. In splitting
coordinates it is $\R^j$ times a closed factor, geodesic since
the slice is geodesic. This gives the splitting of $T$.
The converse follows by taking the product.

\emph{The frequency on a common subset.}
The cone $D$ has rank $q-1$ since its transverse link has
diameter less than $\pi$ and hence its transverse cone has
no line through the vertex. The rank identity and
\eqref{eq:conetest} give $d_q(\bb_1^{D\times C_\beta})>0$.

Choose $b_0$ less than half this positive distance. Taking the
product with the fixed cone preserves the uniform ball
approximations above, by keeping the cone coordinate and
shortening any excess radius. Thus $\freq_{(x,o)}(b_0)\ge u$
for every $x\in A_0$. These points have maximum rank $q$ and
admit the rank-$(q-1)$ tangent $D\times C_\beta$. On this
slice remove, for all rational $b\in(0,b_0)$ and rational
$v\in(u,1]$, the points of $B_{q,b}(v)$. Each removed set
has dimension at most $q-v$ by Lemma~\ref{lem:frequpper}
with $k=q$ (see also \cite[Theorem C, (1.9)]{HHL}),
so has zero outer measure for the transported probability,
using some $s$ with $1-v<s<1-u$. The remainder $A'$ has
dimension at least $q-u$ by the same ball estimates. The
upper bound follows from the same lemma at $b_0$. For any $0<b\le b_0$
a frequency strictly greater than $u$ would also occur at a
smaller rational threshold and exceed some rational $v>u$.
This proves the asserted equality simultaneously.

\emph{Zero frequency.}
For $u=0$ start with the original three-dimensional address
set $F_0$ of \cite{HHL3}. By \cite[Section 4, (4.7) and the
subsequent shell count]{HHL}, at every address the upper
frequency for test rank one vanishes at every positive
threshold. Take $V$ to be this three-dimensional limit times
$\TS^{q-1}$ and $X'=V\times C_\beta$. On $F_0\times\TS^{q-1}$
the round tangent times $\R^{q-1}$ has rank $q-1$ and excludes
a Euclidean tangent by density. The split tangent times
$\R^{q-1}$ has rank at least $q$. The same codimension-two
bound in dimension $m=q+2$ gives maximum rank $q$. The vertex
slice $A'=F_0\times\TS^{q-1}\times\{o\}$ retains both ranks.

A pointed comparison in the three-dimensional factor with a
unit ball splitting a line gives a $q$-product comparison after
adjoining the two factors. At small radii the torus contributes
a Euclidean ball, and keeping the added coordinates and
shortening at the boundary increases distortion by at most a
factor of three. Thus a bad shell at threshold $b$ on $A'$
requires a bad shell at threshold $b/3$ in the first factor.
This proves zero frequency. Finally $\dH F_0=1$ and the product
inequalities of \cite{Howroyd} give $\dH A'=q$.

\emph{Topology at every point of the product.}
In both constructions $X'=V_3\times\TS^{q-1}\times C_\beta$,
where $V_3$ is a three-dimensional noncollapsed limit of
manifolds with nonnegative Ricci curvature. At an arbitrary
$(x,z,c)$ every tangent of $X'$ has the form
\[
 T\times\R^{q-1}\times T_c C_\beta,\qquad
 T\in\operatorname{Tan}(V_3,x).
\]
The last factor is $C_\beta$ at the vertex and $\R^2$ elsewhere,
so it is always homeomorphic to $\R^2$. By
Theorem~\ref{thm:cc}, $T$ is a metric cone. It is itself
a noncollapsed Ricci limit in dimension three. Indeed, for
a sequence $r_j\downarrow0$ realizing $T$, choose a smooth
approximant to $V_3$ with centre approximating $x$ so that
after rescaling by $r_j^{-1}$ its pointed $j$-ball is within
$1/j$ of the corresponding rescaled ball in $V_3$.
The Ricci lower bound stays nonnegative and the rescaled unit
balls have a common positive volume lower bound by the
recentering estimate in Section~\ref{sub:metric}.
By \cite[Theorem 1.6]{BPS} in dimension three the link of
$T$ is homeomorphic to $S^2$, so $T$ is homeomorphic to
$\R^3$. Every tangent in the display is therefore homeomorphic
to $\R^{3+q-1+2}=\R^n$, also when $q=1$.
This proves $E(X')=\varnothing$.
\end{proof}

At $u=1$ the sharpness example
for (1.10) in \cite{HHL} uses a unique tangent at the designated
points. Theorem~\ref{thm:profile} includes this
endpoint with both topological types and prescribes all the
values of a nonconstant profile as well.

There is a further distinction at the level of gauges. For
$g(r)=r^q\sqrt{\log(1/r)}$ near zero, the integral in
\cite[Proposition 3.12]{HHL} converges in dimension $m=q+2$,
since $\int_1^\infty t^{-3/2}\,dt<\infty$. Thus $M_q(V)$
is $\HH^g$-null and remains so on the isometric vertex slice
of $X'$. The rank calculation gives $A'\subset M_q(V)\times
\{o\}$. In dimension $n$ Theorem~\ref{thm:gauge} gives a
different example with $E(X)\subset M_q(X)\cap\{\ell=q\}$
non-$\sigma$-finite for that same gauge. The single-scale
packing counts of \cite[Theorem D]{HHL} and the curvature
mass estimates on unions of nonsplitting balls in
\cite[Section 12.2]{HHLscalar} concern different quantities
from the packing measure in Theorem~\ref{thm:packing}.

\section*{Acknowledgements}
The authors used OpenAI tools to develop and check mathematical
arguments, simulate referee reviews, check references and priority,
and draft and revise the manuscript. The authors take full responsibility
for the proofs, exposition, citations and claims of originality.

\bigskip
\noindent\begin{minipage}{\linewidth}
\small
\textsc{Wei Ji}\\
School of Mathematics and Statistics, Guilin University of Technology,
Guilin 541004, China\\
\href{mailto:javeey@163.com}{\nolinkurl{javeey@163.com}}\par\medskip
\textsc{Jiang Yang} \emph{(corresponding author)}\\
School of Mathematical Sciences, Guangxi Minzu University,
Nanning 530006, China\\
\href{mailto:yangjiangdy@126.com}{\nolinkurl{yangjiangdy@126.com}}
\end{minipage}
\end{document}